\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={Hall's problem and the geometry of Fourier windows},
  pdfauthor={Kerem Kat},
  pdfsubject={Fourier coefficients of monotone circle maps},
  pdfkeywords={Fourier coefficients, monotone circle maps, harmonic mappings, spectral gaps}}
\newcommand{\R}{\mathbb R}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}

\title{Hall's problem and the geometry of Fourier windows}
\author{Kerem Kat\\[2pt] \small Independent Researcher\\ \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $W_k(q)$ be the infimum of the sum of squared Fourier
coefficients at frequencies $1-q,\ldots,k$ over circle maps
with strictly increasing continuous lift of degree $k$. We prove
$W_k(q)\sim C(q/k)/k$ uniformly for $1\le q\le k$. The function
$C$ is strictly increasing and locally Lipschitz on $(0,1]$.
For $q=o(k)$ a Toeplitz variational problem gives
$W_k(q)\sim C_1q^2/k^3$ with $C_1\approx7.0607$.
Thus the order changes from $k^{-3}$ at $q=1$ to $k^{-1}$
at Hall's endpoint $q=k$.
When $q/k$ has a positive limit we compare degrees by inserting
a recurrent segment into a near-minimizing period. Tracking a
real argument at the cuts preserves the winding.
We certify $0.93433<C(1)<1.2531545$.
Even the full matrix of Fourier products with a first moment
bound underestimates this endpoint. Positivity of all shifted
moment matrices recovers the monotone problem.
For $q=o(k)$ we also move the upper endpoint to $\lfloor Ak\rfloor$,
$1<A\le2$. The leading constant changes formula at $A=3/2$.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 42A16, 42A05, 47B35.\par
\noindent\textit{Keywords.} Fourier windows, winding number, Hankel matrices, extremal problems.\par}

\section{Introduction}\label{sec:introduction}
Hall's window contains the $2k$ consecutive frequencies
$1-k,\ldots,k$. For a circle map winding $k$ times in the
positive direction, how much of its Fourier mass must lie
in this window? Moving the left endpoint from $1-k$ to zero
lowers the order of the minimum by a factor of $k^2$.
We determine the leading asymptotic throughout this transition.

Let $\mathcal A_k$ consist of the maps $f(e^{it})=e^{i\phi(t)}$
with a continuous strictly increasing lift satisfying
$\phi(t+2\pi)=\phi(t)+2\pi k$. Write $z=e^{it}$,
$dm=dt/(2\pi)$ and $c_j(f)=\int_{\mathbb T} f(z)z^{-j}\,dm$.
For integers $1\le q\le k$ put
\[
 E_{k,q}(f)=\sum_{j=1-q}^k|c_j(f)|^2,\qquad
 W_k(q)=\inf_{f\in\mathcal A_k} E_{k,q}(f).
\]
Thus $q$ counts the nonpositive frequencies and $l=q-1$ counts
the negative ones. Set $\delta_k=W_k(1)$ and
$E_k(f)=E_{k,1}(f)$. On the circle $f(t)$
abbreviates $f(e^{it})$.

\paragraph{The one-sided question.}
How fast does $\delta_k$ tend to zero? This is the circle case
of Sheil-Small's question about convex curves
\cite[p.~514, (1.7)]{sheilsmall1985}. The order follows already from
Theorem~\ref{thm:long-bounds} with $q=1$. At every degree,
\[
 \frac{27}{64(k+1)^3+27}\le\delta_k\le
 \frac4{k+2}\sin^2\frac{\pi}{k+2}\le\frac{4\pi^2}{(k+2)^3}.
\]
The lower bound uses the derivative of a harmonic extension.
For the upper bound we change just one cell of a staircase to
remove an extra turn. To determine the sharp constant and track
its change as the window grows, we need two different limiting
problems.

\begin{theorem}[Uniform window law]\label{thm:window-law}
There is a strictly increasing function $C:(0,1]\to(0,\infty)$,
Lipschitz on each $[a,1]$ with $0<a<1$, such that
\[
 \lim_{k\to\infty}
 \max_{1\le q\le k}\left|\frac{k\,W_k(q)}{C(q/k)}-1\right|=0 .
\]
As $t\downarrow0$, $C(t)=C_1t^2+O(t^3)$, where $C_1$ is the
autocorrelation constant of Section~\ref{sec:sublinear}.
\end{theorem}

Taking $q=1$ gives $k^3\delta_k\to C_1$. The decimal
$C_1\approx7.0607$ is rounded from the enclosure in
\cite[Appendix~C]{katmass}. The proof here uses only the
variational definition of $C_1$. At the opposite end the
constant is $C_{\rm H}=C(1)$. Table~\ref{tab:window-regimes}
indicates where each limit is proved.

\paragraph{What happens above the degree?}
Let $D_{k,L}(q)$ denote the same infimum with upper endpoint
$L\ge k$. For $q=o(k)$ and $1<A\le2$,
Theorem~\ref{thm:two-ends} gives
\[
 \lim_{k\to\infty}\frac{k^2 D_{k,\lfloor Ak\rfloor}(q)}{q^2}
 =\begin{cases}
  27(A-1)/(4A^3),&1<A\le3/2,\\
  1,&3/2\le A\le2 .
 \end{cases}
\]
The two formulas meet with equal first derivatives. On the first
interval a block of longer cells attains the bound. On the second
a regular grid suffices, up to a change at the endpoint.
Proposition~\ref{prop:sidebands} shows why simple harmonic counting
fails beyond the second cutoff.

\begin{table}[htbp]
\centering
\caption{Window notation, leading terms and proof locations.
The parameter $q$ counts nonpositive frequencies, so that
$l=q-1$ counts negative ones. The last row gives a separate
proof at Hall's endpoint.}
\label{tab:window-regimes}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Regime & Least mass & Main step & Proof\\
\midrule
$q=1$ & $\delta_k\sim C_1/k^3$ & Toeplitz comparison & Theorem~\ref{thm:sublinear}\\
$q=o(k)$ & $W_k(q)\sim C_1q^2/k^3$ & Weighted correlations & Theorem~\ref{thm:sublinear}\\
$q/k\to\alpha>0$ & $W_k(q)\sim C(\alpha)/k$ & Unequal edges & Theorem~\ref{thm:hall-proportion}\\
$q=k$ & $W_k(k)\sim C_{\rm H}/k$ & Recurrent insertion & Theorem~\ref{thm:insertion}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Hall's endpoint.}
The window at $q=k$ is centered at $1/2$. Removing this half turn
makes it symmetric. Restricting the remaining factor to a sign
with at most $2k-1$ flips per period gives a limiting constant $I$
described by a real bandlimited problem in
Theorem~\ref{thm:real-limit}. The unrestricted constant
$C_{\rm H}=C(1)$ satisfies
\[
 0.93433<C_{\rm H}<1.2531545<\frac{81}{64}\le I .
\]
The two bounds on $C_{\rm H}$ use integer and interval calculations
(Proposition~\ref{prop:hall-split} and Theorem~\ref{thm:two-bounds}).
The lower bound for $I$ is analytical
(Theorem~\ref{thm:separation}). Thus complex phases yield a strict
improvement. How much of a square wave must a trial change?
To come within $10^{-6}$ of $C_{\rm H}$ a compact defect must
change more than $108\,000$ unit cells (Theorem~\ref{thm:joint-cells}).
Changing the phases alone on the original half-period grid costs
more than $1.49$ (Proposition~\ref{prop:hall-fixed-grid}).

\paragraph{Where winding enters.}
An analytic factor converts angular speed into a first moment
of its Fourier coefficients. This gives a lower bound using
only products of the coefficients. Does taking every product
recover the endpoint? Theorem~\ref{thm:hall-hierarchy} shows
that the answer is no. To recover monotonicity we must also
test the speed locally. Positivity of the shifted moment matrices
does this, and suffices even for discontinuous lifts.

\paragraph{How to read the proof.}
Theorem~\ref{thm:long-bounds} gives elementary bounds of the right
order in all three regimes of Table~\ref{tab:window-regimes}.
The main difficulty for a positive limiting ratio is to compare
different degrees. Section~\ref{sec:insertion} first does this at
Hall's endpoint. A limiting projection decays quadratically on the
scale of one wavelength. Far from its maximum the map approaches
patterns with a spectral gap. Inserting a long segment of a recurrent
pattern preserves the gap to the required accuracy, provided the
winding can be matched. We track a real argument of a filtered part
of the omitted spectrum to fix this winding.
Section~\ref{sec:hall-proportion} treats unequal band edges.
Corollary~\ref{cor:all-window-ratios} combines the two limiting
problems to prove the uniform estimate in Theorem~\ref{thm:window-law}.
Window inclusion gives only weak monotonicity. To prove strict
increase, Theorem~\ref{thm:proportion-strict} bounds from below
the mass of a limiting profile in short strips at the negative edge.

The sublinear argument in Section~\ref{sec:sublinear} uses only
the relaxation in Section~\ref{sec:relax} and can be read separately.
Section~\ref{sec:weights} extends the Toeplitz method to one-sided
costs, including periodic costs whose harmonic mean determines the
leading multiplier.

\subsection{Prior work}\label{sec:prior-work}
Shapiro asked whether $\delta_k>0$ for every $k$
\cite[Problem~5.41]{andersonbarthbrannan1977}. See also
\cite[Problem and Update~5.41]{haymanlingham2019}.
The normalization $\phi(0)=0$ leaves the infimum unchanged by
target rotation. Hall \cite[Theorems~1--3]{hall1982shapiro}
gave positive bounds in degrees one and two, and a bound for
frequencies $2-k,\ldots,k$ in higher degrees.
Sheil-Small \cite{sheilsmall1985} proved positivity in every
degree, even for maps onto convex curves. He asked how fast the
best lower bound decays when one divides the mass by the squared
distance from the origin to the curve and allows the curve to vary
\cite[p.~514, (1.7)]{sheilsmall1985}. His lower bound was
exponential in $k$, while Hall's circle examples gave
$\delta_k<1/k^2$. Iwaniec, Kovalev and Onninen
\cite[Section~4.1, (4.4)]{iwanieckovalevonninen2011} explicitly
recorded the decay rate for the unit circle as open.

For degree one Weitsman \cite[Theorem~1]{weitsman1998} proved
$|c_0|+|c_1|\ge2/\pi$ even in the monotone relaxation, sharpening
Hall's estimate. See also Kovalev and Yang \cite{kovalevyang2019}
for the history of the first coefficient. This bound concerns
the sum of moduli, whereas $\delta_k$ uses the sum of squares.

Hall \cite[Theorem~1]{hall1986hurwitz} proved a lower bound of
$d^2/(600k^3)$ for the mass in frequencies $1-k,\ldots,k$ when
the modulus is allowed to vary subject to $R\ge d>0$. In that
setting he showed that no coefficient in the window can be
omitted. He also observed on p.~366 that a positive lower bound
independent of $k$ would have consequences for the one-sided
problem under his Conjecture~B. The upper bound below forces
Hall's infimum over $R\ge1$ to tend to zero since it includes
the case $R=1$. Our matching lower estimate uses unit modulus.

\clearpage
\tableofcontents

\section{Relaxation and uniform bounds}\label{sec:relax}
We allow nondecreasing right-continuous lifts with the same
periodic increment, counting a jump across the cut once. Normalize
the lift at zero modulo $2\pi$. At fixed degree these lifts have
bounded variation on each bounded interval. Helly selection on
expanding intervals and taking right limits give a lift of the
same increment. The exponentials converge almost everywhere,
so every finite list of Fourier coefficients converges by dominated
convergence. Conversely convolve the extended lift with a smooth
nonnegative approximate identity and mix the result with $kt$,
giving the latter weight $\epsilon>0$. This gives smooth lifts
of strictly positive speed. As the smoothing radius and $\epsilon$
tend to zero the exponentials converge at every continuity point.
Thus each infimum is attained in the relaxation and agrees with
the infimum for smooth positive speeds. One can also approximate
by finite staircases with every nonzero jump in $(0,2\pi)$ by
sampling each smoothed lift on a sufficiently fine uniform grid.

\subsection{Detection by a compressed derivative}\label{sec:stationary}
Use the harmonic extension $H+\bar G$ with
$H(z)=\sum_{j\ge0}c_j z^j$ and
$G(z)=\sum_{j\ge1}\bar c_{-j}z^j$. On polynomials of degree
below $k$ let $T_k(A)$ denote multiplication by an analytic
function $A$ followed by orthogonal projection back to that space
in $L^2(dm)$. These lower triangular Toeplitz compressions
multiply, and $\|T_k(A)\|\le\sup_{\mathbb D}|A|$.
The zero count and factorization below follow Sheil-Small's
proof of Shapiro's conjecture \cite[Section~1]{sheilsmall1985}.

For $p=\sum_{j=0}^k c_j z^j$ we have
\begin{equation}\label{eq:detection}
 k\|p\|_\infty\ge\|T_k(p')\|\ge(1-|c_0|)/4 .
 \tag{D1}
\end{equation}
First take a smooth lift with strictly positive derivative.
Differentiating its Poisson extension radially gives
\[
 N_f(t)=\Rea\big(\bar f(t)\partial_r(H+\bar G)(e^{it})\big)
 =\int \frac{1-\Rea(\bar f(t)f(s))}{1-\cos(s-t)}\,dm(s)
 \ge(1-|c_0|)/2 .
\]
The numerator vanishes to second order at the diagonal.
On the boundary $2zH'=\partial_r(H+\bar G)+\phi'f$ by the
tangential equation. Therefore $zH'/f$ has strictly positive
real part. The argument principle gives exactly $k-1$ disk
zeros for $H'$, counted with multiplicity. Its boundary minimum
modulus $\mu$ is at least $(1-|c_0|)/4$.
Factor $H'=\mathcal B\mathcal A$ with $\mathcal B=U/V$ the
Blaschke product of these zeros. Then $\deg U,\deg V<k$,
$|U|=|V|$ on the circle and $\|1/\mathcal A\|_\infty\le1/\mu$.
Since $T_k(\mathcal B)V=U$ and
$T_k(\mathcal B)=T_k(1/\mathcal A)T_k(H')$, we get
$\|T_k(p')\|=\|T_k(H')\|\ge\mu$.
For $N_0=\operatorname{diag}(0,\ldots,k)$ the rows $1,\ldots,k$
and columns $0,\ldots,k-1$ of $[N_0,T_{k+1}(p)]$ give $T_k(p')$.
Subtracting $(k/2)I$ from $N_0$ proves the upper inequality
in \eqref{eq:detection}. Approximation gives both for all relaxed
lifts.

\subsection{Extending the window to negative frequencies}
\begin{theorem}[Uniform two-sided estimates]\label{thm:long-bounds}
For $1\le q\le k$ put $n=k+q+1$. Then
\[
 \frac{27(2q-1)^2}{64(k+q)^3+27}
 \le W_k(q)
 \le \frac4n\sin^2\frac{\pi q}{n}.
\]
Thus $W_k(q)\asymp q^2/k^3$ uniformly, and in particular
$W_k(k)\asymp k^{-1}$.
\end{theorem}
\begin{proof}
Set $l=q-1$, $g(e^{it})=e^{ilt}f(e^{it})$ and $m=k+l$. The sum equals
$E_m(g)$ and the new speed is at least $l$ for smooth positive
speeds of the original lift. With $x=|c_0(g)|$ the preceding
boundary estimate gives $2|H_g'|\ge l+(1-x)/2$. Thus
\[
 \left(\frac{2l+1-x}{4}\right)^2
 \le \|T_m(H_g')\|_{\rm HS}^2
 =\sum_{j=1}^m(m+1-j)j^2|c_j(g)|^2
 \le\frac{4(m+1)^3}{27}\big(E_m(g)-x^2\big).
\]
Minimize the resulting lower bound for $E_m(g)$ over real
$x$ and use approximation.

For the upper bound put $u_m=\exp(-2\pi iqm/n)$ on the $n$ equal
successive cells, $0\le m<n$. Its frequencies are congruent to
$-q$ modulo $n$, hence miss $[1-q,k]$. The lift with forward increments
$2\pi(1-q/n)$ winds $n-q=k+1$ times. Replace $u_1$ by $u_0$.
The two adjacent increments become zero and $2\pi(1-2q/n)>0$,
losing precisely one turn. The projection of the new staircase is
the projection of the change on just one cell, giving the bound
$|u_1-u_0|^2/n$ by Parseval. Here $2q<n$ follows from $l\le k-1$.
The order follows from $k<n\le 2k+1$, $q\le 2l+1$ and
$\sin x\le x$ for $x\ge0$.
\end{proof}
Figure~\ref{fig:window-bounds} compares the two extreme choices of $q$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.93\linewidth]{output/figures/window_bounds.png}
\caption{Extending the window from $0,\ldots,k$ to $1-k,\ldots,k$
changes the order of the least Fourier mass from $k^{-3}$ to $k^{-1}$.
At each marked degree the dots give the bounds of
Theorem~\ref{thm:long-bounds} for $q=1$ and $q=k$.
The shaded bands connect these bounds on logarithmic axes.
Panel B shows $k^3 E_{k,q}/q^2$, where $E_{k,q}$ is the measured mass of $k+q$-cell trials obtained
by local optimization from the merged grid. The dashed line marks
$C_1$ and the blue strip encloses $C_{\rm H}$. The archived
rational widths and turns give upper bounds at each degree.
They do not certify optimality or a limit.}
\label{fig:window-bounds}
\end{figure}

\section{Hall's two-sided window}\label{sec:hall-endpoint}

Theorem~\ref{thm:long-bounds} determines the order of the infimum
when the window extends to negative frequencies. At the endpoint
$q=k$ the midpoint of the window is $1/2$. Removing this half turn
makes the window symmetric. This observation gives an exact limiting
problem for a class of sign functions. Before proving convergence
for the unrestricted problem, we show that the two classes already
separate at the level of upper and lower limits,
\[
 \frac9{16}<\liminf_{k\to\infty}k W_k(k)
 \le\limsup_{k\to\infty}k W_k(k)
 <\frac{63}{50}<\frac{81}{64}\le I\le \left(\frac{2\operatorname{Si}(\pi)}{\pi}\right)^2.
\]
Here $\operatorname{Si}(u)=\int_0^u(\sin t)/t\,dt$ and $I$ is the sharp squared norm ratio in
Theorem~\ref{thm:real-limit}. The lower bound uses the winding of the
original map, so it remains valid without the sign restriction.
\subsection{An analytic phase factor}
\begin{proposition}[Bound from an analytic phase factor]\label{prop:phase-bound}
For $1\le q\le k$, put $M=k+q$. Then
\[
 W_k(q)\ge
 \frac{q^2}{\left(\sum_{a=1}^M\sqrt{\min(a,M+1-a)}\right)^2}.
\]
Thus if $q/k\to\alpha\in(0,1]$ then
$\liminf k W_k(q)\ge 9\alpha^2/(2(1+\alpha)^3)$.
\end{proposition}
\begin{proof}
Start with a smooth lift $\phi$ of $f$. Choose an analytic zero-free
$\Phi$ smooth on the closed disk with boundary phase $(kt-\phi(t))/2$
and $\|\Phi\|_2=1$. Indeed the phase is smooth and periodic, so take its
Poisson extension as the imaginary part of a holomorphic logarithm,
then exponentiate and normalize. With $z=e^{it}$,
\[
 f\Phi=z^k\overline\Phi,\qquad
 \sum_{j\ge0}j|\Phi_j|^2
 =\int\Im(\overline\Phi\dot\Phi)\,dm
 =\tfrac12\int |\Phi|^2(k-\phi')\,dm\le k/2 .
\]
Let $p_a=\sum_{j<a}|\Phi_j|^2$ for $a\ge1$ and
$X_a=\Phi_{<a}/\sqrt{p_a}$, which exists since $\Phi_0\ne0$.
The symmetric bilinear form $T(u,v)=\int z^{-k}fuv\,dm$ is
contractive and $T(\Phi,v)=\int\overline\Phi v\,dm$. Splitting
$X_a=\sqrt{p_a}\Phi+Y_a$ with $Y_a\perp\Phi$ gives
\[
 \Re T(X_a,X_b)\ge
 \sqrt{p_a p_b}-\sqrt{(1-p_a)(1-p_b)} .
\]
If $p_a+p_b\ge1$, the right side is at least $p_a+p_b-1$ by
multiplying by the sum of the two radicals, which is at most one.
If $p_a+p_b<1$ simply use $|T|\ge0$.
For $a+b=M+1$ all indices of $f$ tested by $X_a X_b$ lie in
$[-l,k]$. Hence for $E=\sum_{j=-l}^k|c_j(f)|^2$,
\[
 p_a+p_b-1\le |T(X_a,X_b)|
 \le\sqrt E\|X_a X_b\|_2\le\sqrt{E\min(a,b)}
\]
by the pointwise bound on the shorter polynomial.
Sum over $a=1,\ldots,M$ and use
$\sum_{a=1}^M(1-p_a)=\sum_j\min(j,M)|\Phi_j|^2\le k/2$.
This leaves $M-k=q$ on the left. Approximation gives the general
claim. The denominator before squaring is asymptotic to
$M^{3/2}\int_0^1\sqrt{\min(t,1-t)}\,dt=\sqrt2 M^{3/2}/3$.
\end{proof}

\subsection{A real restriction with an exact limit}
Write $\operatorname{sinc} x=\sin(x)/x$ with the continuous value at zero.
Integrating over the changed cell of the proof of Theorem~\ref{thm:long-bounds}
gives the exact coefficient modulus
$2\sin(\pi q/n)|\operatorname{sinc}(\pi j/n)|/n$.
Thus for every window we obtain
\[
 W_k(q)\le \frac4{n^2}\sin^2(\pi q/n)
 \sum_{j=-l}^k\operatorname{sinc}^2(\pi j/n),\qquad n=k+q+1.
\]
At the endpoint a different trial gives more.

Let $V_k$ be the real space of real-valued trigonometric polynomials
with frequencies in $(\mathbb Z+1/2)\cap[-k+1/2,k-1/2]$. All circle
norms use $dm$. Restrict the relaxed problem to $e^{it/2}\sigma(t)$,
where $\sigma$ is an antiperiodic piecewise constant sign with at most
$2k-1$ flips per $2\pi$ (count boundary flips once).
The number $m$ of flips is odd. The lift with slope $1/2$ and forward
jumps $\pi$ winds $(m+1)/2$ times, and whole turns may be added at
a point to reach $k$. Denote the restricted infimum by $h_k$.
\begin{theorem}[The sign restriction]\label{thm:real-limit}
With $\widehat Q(s)=\int_{\R}Q(x)e^{-2\pi isx}\,dx$,
\[
 W_k(k)\le h_k=\min_{0\ne Q\in V_k}\frac{\|Q\|_1^2}{\|Q\|_2^2},
 \qquad
 \lim_{k\to\infty} k h_k=I:=
 \inf_{\substack{0\ne Q\in L^1(\R;\R)\\
                  \operatorname{supp}\widehat Q\subset[-1,1]}}
 \frac{\|Q\|_1^2}{\|Q\|_2^2}.
\]
\end{theorem}
\begin{proof}
Removing the half-frequency shift makes the energy
$\|\Pi_{V_k}\sigma\|_2^2$. The product of $\sin((t-t_j)/2)$ over
the flips $t_j$ belongs to $V_k$ and has sign $\sigma$ after a possible
negation. Testing against it gives the lower inequality for $h_k$.
Conversely take a unit $L^2$ minimizer $Q$ by compactness.
Its zeros are finite, at most $2k-1$ per period by clearing the lowest
frequency. Differentiating the $L^1$ norm on the unit sphere by dominated
convergence gives $\Pi_{V_k}\operatorname{sign}Q=\|Q\|_1 Q$.
This sign is admissible and realizes the minimum.

Put $x=kt/(2\pi)$. Then $k h_k$ is the minimum ratio in Lebesgue
measure on a period of length $k$, with frequencies $(j+1/2)/k$ of
modulus below one. For the upper limit take a real Schwartz function
$Q$ of bandwidth strictly below one. Its antiperiodization
$\sum_{j\in\mathbb Z}(-1)^jQ(x+jk)$ belongs to this space by
integration against the half-integer modes. On the central period
the tails go to zero in both norms. Such trials suffice by slightly
dilating a general trial to reduce bandwidth, then multiplying by
$\chi(\epsilon x)$ for a real Schwartz function with compact Fourier
support and $\chi(0)=1$. Indeed the original trial and all its
derivatives are bounded by Fourier inversion, and both norms converge.

For the converse let $Q$ be any such antiperiodic polynomial in $x$.
Take $N\to\infty$, $N=o(k)$ and
$w_N=\mathbf 1_{[-1/2,1/2]}*(N\operatorname{sinc}^2(\pi N\,\cdot))$.
It is nonnegative of bandwidth $N$, its integer translates sum to
one, and $\|w_N\|_2^2\to1$ by the approximate identity property.
The line trial $Q(x)w_N((x-y)/k)$ has exactly the one-period $L^1$
norm of $Q$. Its squared $L^2$ norm averaged in $y$ over a period
equals $\|w_N\|_2^2$ times the one-period squared norm by periodicity
of $|Q|$. Choose $y$ attaining at least that average. Its bandwidth
is at most $1+N/k$, so dilation to bandwidth one gives
$k h_k\ge I\|w_N\|_2^2/(1+N/k)$ on taking the minimum.
\end{proof}

For the explicit upper bound take
$\widehat Q(s)=\cos(\pi s/2)\mathbf1_{[-1,1]}(s)$.
Then $\|Q\|_2^2=1$ and inversion gives
$Q(x)=4\cos(2\pi x)/(\pi(1-16x^2))$ with removable singularities.
The periodization of $Q$ over unit shifts is constant since its
nonzero integer Fourier samples vanish. Thus
$\int Q(x)\operatorname{sign}(\cos(2\pi x))\,dx=0$.
The signs agree on $|x|<1/4$ and are opposite outside, almost
everywhere. Hence $\|Q\|_1=2\int_{-1/4}^{1/4}Q(x)\,dx
=2\operatorname{Si}(\pi)/\pi$ by integrating the inverse transform.

\subsection{Why complex phases improve the bound}\label{sec:separation}

Can the sign restriction be imposed without changing the leading
term? The next result rules this out. The lower bound uses two
different signed sums of the samples of a real function. The upper
bound comes from a single complex modification of a square wave.
\begin{theorem}[Separation of the sign restriction]
\label{thm:separation}
With $h_k,I$ from Theorem~\ref{thm:real-limit},
\[
 \limsup_{k\to\infty} k W_k(k)
 <\frac{63}{50}<\frac{81}{64}\le I=\lim_{k\to\infty}k h_k.
\]
\end{theorem}
\begin{proof}
We first prove the lower bound for $I$. Only the final evaluation
of the complex trial uses interval arithmetic.

\paragraph{Two lattice sums for the real class.}
Let $Q$ be a real trial for $I$ with $\|Q\|_2=1$.
For almost every $y$ put
\[
\begin{aligned}
 S(y)&=\sum_{j\in\mathbb Z}|Q(y+j)|,&
 P(y)&=\sum_j Q(y+j)^2,\\
 \mu(y)&=\sum_j Q(y+j),&
 \nu(y)&=\sum_j(-1)^jQ(y+j).
\end{aligned}
\]
Here $S$ denotes the sample sum only. Its mean is $\|Q\|_1$. Computing Fourier coefficients of the
integrable periodizations of $Q,Q^2$ and $e^{-\pi ix}Q(x)$ gives
\[
 P(y)=1+\Re(R e^{2\pi iy}),\quad |R|\le1,\quad
 \mu(y)^2=a,\quad \nu(y)^2=p(1+\cos(2\pi y)),
\]
for $a,p\ge0$ after translating. Indeed the transforms of $Q,Q^2$
vanish at the endpoints of their respective bands $[-1,1],[-2,2]$
by continuity. Thus $\mu$ is constant, $\nu$ has only the two
half-frequencies, and positivity bounds the amplitude of $P$.
For either signed sum $v=\mu,\nu$,
\[
 S^2\ge v^2,\qquad S^2\ge2P-v^2.
\]
For the latter, the sums of the positive and negative magnitudes
are $(S\pm v)/2$ and their squares together dominate $P$.

If $a\le1/8$, then $\sqrt{2P}-S\le(\sqrt2-1)\sqrt a$.
Use $S\ge\sqrt a$ for $P\le a$ and $S\ge\sqrt{2P-a}$ otherwise.
By concavity the mean of $\sqrt{2P}$ is minimized at $|R|=1$,
where it is $4/\pi$. Thus $\|Q\|_1\ge4/\pi-(\sqrt2-1)/\sqrt8>9/8$.

Suppose $a\ge1/8$. Pair $y$ and $y+1/2$, and write
$c=|\cos(2\pi y)|$, $s=a+p$ and
$B_\pm=\max(a,p(1\pm c))$, with matching labels on $S_\pm$.
Then $S_\pm^2\ge B_\pm$ and
\[
 S_+^2+S_-^2\ge B_++B_-+4-2s
\]
by subtracting the smaller of the two squared signed sums at each
point from twice the corresponding $P$. For $s\le2$ this gives
\[
 S_++S_-\ge\sqrt{B_-}+\sqrt{B_++4-2s}.
\]
Indeed for fixed total square the smallest sum is achieved by
putting all excess into the larger square. At fixed ratio $a:p$
the right side is concave in $s$. It suffices to check its mean at
$a=1/8$ and at $s=2$ whenever this interval is nonempty. For $s>2$
just scale $a,p$ down to sum two in $\sqrt{B_+}+\sqrt{B_-}$.

At $a=1/8$ put $r=p(1-c)\in[0,2-a]$. The pair bound is at least
$\sqrt{\max(a,r)}+\sqrt{4-2a-r}$. The minimum is at $r=a$ or
$r=2-a$ by monotonicity on the first piece and concavity on the
second. Both values exceed $9/4$.
At $s=2$ we need the mean of
$\max(\sqrt a,\sqrt{2p}|\cos(\pi y)|)$. For $a\ge 2p$ this is
at least $\sqrt{4/3}$. Otherwise set $v=\sqrt{a/(2p)}$. Integration
gives
\[
 \frac{2\sqrt2}{\pi}
 \frac{v\arcsin v+\sqrt{1-v^2}}{\sqrt{v^2+1/2}} .
\]
The derivative has the sign of
$\arcsin v-2v\sqrt{1-v^2}$, whose derivative is
$(4v^2-1)/\sqrt{1-v^2}$. The interior minimum is at its unique
positive zero $v_*\in(1/2,407/500)$. Indeed at $v=407/500$
one has $2v\sqrt{1-v^2}<19/20$ and $\sin(19/20)<407/500$
by the alternating Taylor bound through degree five.
The squared minimum is
\[
 \frac{32}{\pi^2}(v_*^2+1/2)(1-v_*^2)>\frac{81}{64}
\]
by monotonicity beyond $1/2$, substitution of $407/500$ and
$\pi<22/7$. This proves the claimed lower bound.

\paragraph{One missing turn with complex phases.}
Put $L=k+1/2$, $x=Lt/(2\pi)$ on $-\pi<t<\pi$ and
$v(x)=-i\operatorname{sign}(\sin 2\pi x)$. The map
$e^{it/2}v(x)$ has integer frequencies $1/2+(2j+1)L$,
all outside $[1-k,k]$. Forward jumps of $\pi$ give degree $k+1$.
Fix a positive integer $m$ and put $A=(m+1)/2$. For $L>2A$ replace
$v$ on $(-A,A)$ by $g$ as follows, taking one-sided values at jumps.
On the right use value one until $b_1$, then $e^{i\pi\theta_j}$
on $[b_j,b_{j+1})$ where
\[
 b_j=\frac j2+\frac{6j}{25j^2+5},\qquad
 \theta_j=j-\frac12+\frac{8j}{25j^2+12}\quad(1\le j\le m),
 \qquad b_{m+1}=A .
\]
Use conjugate reflection on the left and keep $g=v$ outside.
Each $b_j$ lies between $j/2$ and $(j+1)/2$, and
$j-1/2<\theta_j<j$. From just before $-A$ to just after $A$ the
lift runs increasingly from $-(m+1/2)\pi$ to $(m+1/2)\pi$.
The original lift made $2m+3$ jumps of $\pi$ there. Exactly one
turn has been lost, so $e^{it/2}g(x)$ belongs to the relaxed class
of degree $k$.

For $h=g-v$ the measured coefficients are exactly
$L^{-1}\widehat h((j-1/2)/L)$. By continuity and Riemann sums,
\[
 \limsup k W_k(k)\le E_m=\int_{-1}^1|\widehat h(s)|^2\,ds .
\]
Write $D_r$ for the jumps of $h$ at distinct locations $x_r$.
The even kernel
\[
 K(x)=\frac{2\pi x\operatorname{Si}(2\pi x)+\cos(2\pi x)-1}{2\pi^2}
\]
has $K''(x)=\sin(2\pi x)/(\pi x)$ by continuous extension.
Two integrations by parts in the Fourier energy give
\[
 E_m=-\sum_{r,s}\Re(D_r\overline{D_s})K(x_r-x_s).
\]
The sign comes from one derivative in each variable of the difference
kernel. At zero the jump is $2i$. On the right, with $U_0=1$,
$U_j=e^{i\pi\theta_j}$, the jumps at $j/2,b_j$ are
$2i(-1)^j,U_j-U_{j-1}$ respectively. The jump at $A$ is
$-i(-1)^m-U_m$. Left jumps are negative conjugates of right jumps.

\paragraph{Evaluation of the trial.}
For reproducibility, let $x_1<\cdots<x_{2m+1}$ be the positive
locations above, including $A$, and write $D_0=2i$. Pairing the
reflected jumps and using $K(0)=0$ reduces the calculation to
\[
\begin{aligned}
 E_m={}&2\sum_{r>0}\Re(D_r^2)K(2x_r)
       -4\sum_{r>0}\Re(D_r\overline{D_0})K(x_r)\\
 &+4\sum_{r>s>0}\big[
 \Re(D_rD_s)K(x_r+x_s)
 -\Re(D_r\overline{D_s})K(x_r-x_s)\big].
\end{aligned}
\]
Take $m=256$. Form each location and each $\theta_j$ from its
rational expression above. Evaluate $U_j$ by the complex exponential
and $K$ by the displayed sine integral formula, keeping $\pi$ and all
transcendental values in outward-rounded balls. Summing in increasing
$r$ and then increasing $s<r$ with 128-bit Arb arithmetic gives
\[
 1259832/10^6<E_{256}<1259833/10^6<63/50 .
\]
The script \path{certificates/verify_endpoint.py} checks this
enclosure. This finite comparison separates the two classes
without a limiting staircase or any estimate on an infinite tail.
\end{proof}

\section{Convergence at Hall's endpoint by recurrent insertion}\label{sec:insertion}

\begin{theorem}[Hall limit by recurrent insertion]\label{thm:insertion}
For unit modulus and the window $1-k,\ldots,k$ there exists
a constant $C_{\rm H}\in(0,\infty)$ such that
\[
 W_k(k)=\frac{C_{\rm H}+o(1)}{k}.
\]
\end{theorem}

Section~\ref{sec:hall-endpoint} gives $9/16\le C_{\rm H}<63/50$
once we know that the limit exists. For existence we need only
$W_k(k)\asymp k^{-1}$. Choose a sequence of degrees realizing
the lower limit of $nW_n(n)$. Given a small $\delta>0$, our aim
is to choose $n=n(k)\to\infty$ on this sequence so that for
every sufficiently large $k$,
\[
 \sqrt{k W_k(k)}\le (1+o(1))\sqrt{n W_n(n)}+C\delta+o(1).
\]
Here $C$ is independent of $\delta$. Taking the upper limit
and then letting $\delta\downarrow0$ proves the theorem.

\paragraph{Strategy.}
Keep a whole period of a minimizer of degree $n$.
Cut it once far from its concentration
center. Insert a long segment of a recurrent translated limit,
with both ends matching that cut. The target degree is $k$.
The segment will be slightly longer than $k-n$, giving room
to add a nonnegative integer to the winding of the second
analytic factor. The first winding is forced. To determine it,
we include a bounded real phase difference in the recurrence.
All $L^2$ norms on a period below use Lebesgue measure without
division by the period.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.90\linewidth]{output/figures/hall_insertion.png}
\caption{Recurrent insertion, schematically. Cut the old period $A$
away from the concentration center. The two ends of $B$ and the
cut have the same limiting local data (diamonds). The lift gains
$2\pi D+o(1)$ on $B$. With $S=k-n$, the two corrections
in \eqref{eq:splice-net} and \eqref{eq:splice-transport} change
the period $n+T$ and winding $n+D$ to $k$. Lengths are illustrative.}
\label{fig:hall-insertion}
\end{figure}

Throughout, $e(z)=\exp(2\pi iz)$ and $H^\#(z)=\overline{H(\bar z)}$.
Lemmas~\ref{lem:hall-stationary}--\ref{lem:hall-decay}
give the finite geometry, the limiting profile and its quadratic decay.
This decay controls the argument of a filtered part of the map
high in the upper half-plane, the phase needed for recurrence.
Lemmas~\ref{lem:hall-discrepancy} and~\ref{lem:hall-return}
produce the repeated segment in Figure~\ref{fig:hall-insertion}.
Finally Lemma~\ref{lem:hall-sewing} constructs the two phase
corrections, Lemma~\ref{lem:hall-transport} controls their
spectral cost after the change of variable, and
Lemma~\ref{lem:hall-repair} restores monotonicity.

\begin{samepage}
\subsection{Finite stationarity and passage to the line}\label{sec:hall-profile}
We begin with a fact that will also apply when the two sides
of the window have unequal limiting lengths.

\begin{lemma}[Finite stationarity]\label{lem:hall-stationary}
For all sufficiently large $k$, let $f=e^{i\phi}$ minimize
$W_k(l+1)$ in the relaxation of Section~\ref{sec:relax},
$0\le l\le k-1$, and put $P=\sum_{j=-l}^k c_jz^j$.
Then $f$ is a finite staircase with jumps strictly below a turn.
At each jump with $P\ne0$, $P/|P|$ is the midpoint of the
forward arc. The polynomial $z^lP$ has degree $k+l$ with all
roots in the closed disk. Boundary roots are simple and occur
at jumps. The argument of $P$ has speed at least $(k-l)/2$
off its zeros and admits a lift within $\pi$ of $\phi$,
jumping by $\pi$ at boundary roots. On each plateau of value
$u$ one has $\int\Im(\bar uP)\,dt=0$ and exactly one point
with $P/|P|=u$.
\end{lemma}
\end{samepage}
\begin{proof}
By \eqref{eq:detection} some
$c_j$ with $1\le j\le k$ is nonzero for large $k$, since
Theorem~\ref{thm:long-bounds} gives a uniform $O(1/k)$ energy bound.
Varying the source by $t\mapsto t+\epsilon h(t)$ for smooth real periodic $h$ gives
\[
 c'_j(0)=-(2\pi)^{-1}\int h z^{-j}\,df,
 \qquad \Re(\bar P\,df)=0 .
\]
This follows by inverse change of variables and BV integration by parts. No atom of the lift has size at least $2\pi$. Otherwise remove one full turn at such an atom and reinsert it on a short interval $[t,t+\ell)$ at a distinct continuity point with $\Re(f(t)\bar P(t))>0$. Such points exist by positivity of the mean pairing. Choose there the constant phase with exponential $-P(t)/|P(t)|$ reached between the old left lift and that lift plus $2\pi$, adding $2\pi$ to the subsequent lift. This is nondecreasing of the same winding. The first variation is strictly negative of order $\ell$ while the quadratic change is $O_k(\ell^2)$. At every remaining jump of size $\Delta\in(0,2\pi)$ let $m$ be its unwrapped midpoint. The chord $J=2i\sin(\Delta/2)e^{im}$ and stationarity give $P=\rho e^{im}$ with $\rho$ real. If $\rho<0$, insertion of the midpoint phase immediately to the right of the jump changes the objective by $\ell\rho(1-\cos(\Delta/2))/\pi+o(\ell)<0$. Thus $\rho>0$ whenever $P\ne0$ at a jump.

With $U=zH'$, $V=zG'$, $\widetilde P(z)=\overline{P(1/\bar z)}$,
\[
 \widetilde P U+P V=R=R_++R_-,\qquad
 R_\pm(e^{it})=\sum_{r=1}^{m_\pm}
 \left|\sum_{j=r}^{m_\pm} c_{\pm j}e^{\pm ijt}\right|^2,\quad
 m_+=k,\quad m_-=l .
\]
Indeed the left side has real boundary distribution by stationarity,
since $df=i(U-\bar V)\,dt$ in boundary distributions. Its coefficient
at $-r$ for $r\ge0$ is the sum of
$\sum_{j=1}^{k-r}j c_j\bar c_{j+r}$ and
$\sum_{j=1}^{l-r}j\bar c_{-j}c_{-j-r}$, giving the identity
by reality and Laurent expansion. Thus $R>0$.
Here $H+\bar G$ is the harmonic extension. We extend $R$ as a
Laurent polynomial.

\paragraph{Closed disk roots, the lift at a boundary zero, and the source Hessian.}
For a finite step function Sheil-Small
\cite[pp.~460--461, (1.2)--(1.5)]{sheilsmall1989} expresses the
analytic derivatives as rational functions with simple poles at
the jumps. We need the identities before reducing to step functions.
The BV Cauchy identities $U(z)=(2\pi i)^{-1}\int z/(\zeta-z)\,df(\zeta)$ and $V(z)=(2\pi i)^{-1}\int z/(\zeta-z)\,d\bar f(\zeta)$ follow by geometric expansion. At $\zeta_0=e^{it_0}$ dominated convergence gives
$(1-r)(U,V)(r\zeta_0)\to(J,\bar J)/(2\pi i)$ with $J=df\{\zeta_0\}$. At a continuity point this is zero, so replacing the Laurent factors at radius $r$ by their boundary values in the stress costs $o(1)$. Taking real parts yields
$\Re(\bar P(t)\partial_r(H+\bar G)(re^{it}))\to R(t)>0$. A zero of $P$ there is impossible. An antipodal value $f=-P/|P|$ is also impossible. Integrate this limit radially, using $|H+\bar G|\le1$ and the continuous boundary value. At a boundary root both Laurent factors vanish, so the same Abel identities force a simple root at a jump. Taylor expansion in $1-r$ gives
\[
 \Re(J\overline{\dot P(t_0)})=\pi R(t_0)>0 ,
\]
where the dot denotes the angular derivative. Indeed the two factors have expansions $i(1-r)\overline{\dot P(t_0)}$ and $i(1-r)\dot P(t_0)$ respectively to first order.

On zero-free arcs set $\eta=\operatorname{Arg}(f|P|/P)\in(-\pi,\pi)$ and $\gamma=\phi-\eta$. At an ordinary jump $\eta_\pm=\pm\Delta/2$, so $\gamma$ is continuous. On each compact zero-free arc the one-sided values of the regulated quotient are uniformly separated from $-1$ by compactness. Hence $\eta$ is BV, and $\gamma$ agrees there with a smooth argument branch of $P$. At a boundary zero put $x=m-\arg\dot P$ modulo $2\pi$. The orientation just proved gives its representative in $(-\pi,0)$. Now $\eta_+=x+\Delta/2$, $\eta_-=x-\Delta/2+\pi$ are both principal arguments. The jump of $\gamma$ is exactly $+\pi$. The smooth branches extend with one-sided limits because a simple boundary factor has angular speed $1/2$ away from its zero. Write $Q=z^lP$, of degree at most $k+l$. Counting its interior roots with multiplicity and its simple boundary roots gives
\[
 2\pi k=\Delta_{\rm period}\gamma
 =2\pi(\#\{\text{interior roots of }Q\}+\#\{\text{boundary roots of }Q\}-l).
\]
Here interior factors contribute $2\pi$, exterior factors zero, and each boundary factor contributes $\pi$ continuously in addition to the $\pi$ jump. Thus $\deg Q=k+l$ and every root is in the closed disk. Since
$\Re[z/(z-v)]=1/2+(1-|v|^2)/(2|z-v|^2)$ on $|z|=1$, the argument speed of $P$ is at least $(k-l)/2$ off its zeros.

The real measure $d\Lambda=(2\pi)^{-1}\Re(\overline{\dot P}\,df)$ is positive and equivalent to $d\phi$. At ordinary jumps its mass is $|P|\sin(\Delta/2)(\arg P)'/\pi>0$. At boundary roots the mass is $R/2$. For the diffuse part the BV chain rule is $df_c=if\,d\phi_c$. Stationarity and antipode exclusion give $f=P/|P|$ at $d\phi_c$-almost every point, hence $d\Lambda_c=(2\pi)^{-1}|P|(\arg P)'d\phi_c$. For a source variation write $D(h)=(c'_j(0))_j$. The second derivative of the objective divided by two is $\sum_{j=-l}^k|c'_j(0)|^2$ minus $\int h^2d\Lambda$. In fact $c_j(\epsilon)=(2\pi)^{-1}\int f(t)e^{-ij(t+\epsilon h(t))}(1+\epsilon h'(t))\,dt$, so
$c_j''(0)=(2\pi)^{-1}\int f\cdot(-ij)\big(h^2e^{-ijt}\big)'dt=(ij/2\pi)\int h^2z^{-j}df$. In particular $c_0''=0$. Summing against $\bar c_j$ gives $2\Re\sum_j\bar c_jc_j''(0)=-2\int h^2d\Lambda$, since $\sum_j\bar c_j\,ij\,z^{-j}=-\overline{\dot P}$ on the circle. If $d\Lambda$ had more support points than the finite real rank of $D$, disjoint smooth bumps of positive $L^2(d\Lambda)$ norm there would have a nonzero linear combination in $\ker D$. This contradicts the nonnegative second derivative. Consequently $d\phi$ is finite atomic, so $f$ is a finite staircase.
On a plateau with value $u$, phase variation gives
$\int\Im(\bar uP)\,dt=0$ over the plateau. The argument relative
to $u$ increases in $(-\pi,\pi)$, so there is exactly one alignment.

\end{proof}

We now take $l=k-1$. Center at a maximum $t_k$ of $|P|$ and put $t=t_k+2\pi x/k$,
$F_k(x)=f(e^{it})$, $P_k(x)=P(e^{it})$, $R_k(x)=R(e^{it})/k$.
The subscript distinguishes the scaled projection $P_k$ from
the Laurent polynomial $P$. The quantity $W_k(k)$ is the
minimum, while $W$ below denotes the limiting projection.

\begin{lemma}[The line profile]\label{lem:hall-profile}
On a subsequence realizing the lower limit of $kW_k(k)$,
$P_k$ converges locally uniformly in the plane to a nonzero
entire function $W$ with spectrum in $[-1,1]$ and
$\|W\|_2^2\le\liminf kW_k(k)$. After removing integer turns,
the lifts of $F_k$ converge locally in $L^1$ to a nondecreasing
lift of $F$. One has $\widehat F=\widehat W$ on $(-1,1)$,
and $dF=i(W/|W|)\,d|dF|$ away from the real zeros of $W$.
The local lift compactness and chord identity hold at any
translated centers where positive rescalings of the projections
have a nonzero locally uniform entire limit.
\end{lemma}
\begin{proof}
The norm of $P_k$ on a period is bounded since its square integrates
to $k W_k(k)$. Apply the compression and commutator bounds in
(D1) to $z^l f$. Its speed after smooth approximation is at least
$l$, so $2|H'|\ge l$ for its analytic part as in
Theorem~\ref{thm:long-bounds}. This gives
$\|P\|_\infty\ge l/(2(k+l))$. Also
$\|P\|_\infty\le\sqrt{2k W_k(k)}$ by Cauchy--Schwarz.

Along a sequence realizing the lower limit, the densities
$k c_j e^{ijt_k}$ on $[j/k,(j+1)/k)$ for $-l\le j\le k$, zero
elsewhere, have bounded $L^2$ norm and support in $[-1,2]$.
Extract a weak limit $\widehat W$, supported on $[-1,1]$.
Then $P_k\to W$ locally uniformly on complex compact sets, by
testing against the exponentials (the cell error is locally
$O(1/k)$). Thus $W(0)\ne0$ and $\|W\|_2^2\le\liminf k W_k(k)$.
Choose a unit $v$ for which $\Im(\bar v W)$ on the real axis is not
identically zero. Holomorphic convergence of its real entire
continuations bounds the number of zeros of $\Im(\bar v P_k)$ on
each fixed compact interval, by enclosing it in a disk free of limit
zeros on the circumference. The lifted argument $\gamma_k$ of $P$
increases off boundary roots and jumps by $\pi$ there. Each crossing
of $\arg v$ modulo $\pi$ occurs at one of these zeros, including
crossings by jumps. Thus its variation is locally bounded uniformly,
even when the lower speed bound in $x$ tends to zero. The lift of
$F_k$ differs by at most $\pi$ from $\gamma_k$ with consistent branches.
Normalize the lift at zero modulo $2\pi$ and apply Helly selection
on expanding intervals. Write $F=e^{i\phi}$ for the limiting map, with its limiting
nondecreasing lift. Then $\widehat F=\widehat W$ on $(-1,1)$ as
distributions. Indeed periodic Fourier series give equal pairings
for tests supported in frequency on compact subsets of this interval
for large $k$, and the functions are uniformly bounded on the line.

\paragraph{Stress and variation.}
On the period put
\[
 d\mu_k=|P_k|\,d|dF_k|=\Im(\overline{P_k}\,dF_k),\qquad
 dM_k=(|P_k|^2+R_k)\,dx+d\mu_k .
\]
All three terms of $M_k$ are nonnegative. From the tail formula and the chord orientation,
\[
 \int|P_k|^2=k W_k(k),\qquad
 \int R_k=\sum_j |j||c_j|^2,\qquad
 \int d\mu_k=2\pi\sum_j j|c_j|^2 ,
\]
where the sums range over the measured window. Thus the masses
are uniformly bounded. Also $\Re(\overline{P_k}\,dF_k)=0$.

For a line profile put $B=\widehat W$, and define
$A_{\pm,v}(z)=\int_v^1 B(\pm s)e^{\pm 2\pi isz}\,ds$ and
\[
 R_B(z)=\sum_\pm\int_0^1 A_{\pm,v}(z)A_{\pm,v}^\#(z)\,dv,\qquad
 H^\#(z)=\overline{H(\bar z)}.
\]
At the profile centers $R_k\to R_B$ locally uniformly on the complex
plane. Indeed truncate the step densities at each frequency $v$
on the positive side and $-v$ on the negative side. Weak convergence
gives convergence of the two tail transforms. Cutting one cell costs
$O(k^{-1/2})$ by Cauchy--Schwarz. Integrating their products with
their reflected conjugates gives the claim by dominated convergence,
locally uniformly by the uniform derivative bounds.
For $z=x+iy$, $y>0$, let $Y$ be the Poisson extension of $F$
with kernel $y/(\pi(x^2+y^2))$. Then
\[
 -4\pi R_B(z)=W^\#(z)(\partial_y+i\partial_x)Y(z)
             +W(z)(\partial_y+i\partial_x)\overline{Y(z)} .
\]
Indeed for the periodic extensions the disk variable is
$e^{it_k+2\pi iz/k}$ and $(\partial_y+i\partial_x)Y_k=-4\pi U/k$,
with the conjugate giving $-4\pi V/k$. The finite stress identity
passes to the limit by integrability of the differentiated kernels
and local convergence of the bounded boundary data.
In particular on a plateau of $F$,
$2\pi R_B=-\Re(\bar W\partial_yY)$ on the boundary.

The chord direction persists wherever the limiting projection does
not vanish. On such compact intervals $dF_k=i(P_k/|P_k|)\,d|dF_k|$.
The variations are locally bounded by the crossing count. Taking
weak limits gives $dF=i(W/|W|)\,d|dF|$, since the limiting multiplier
has modulus one. This argument also applies after positive rescaling
of the projections.
\end{proof}

\subsection{A local estimate by counting zeros}\label{sec:hall-count}
We need a bound on $\int_0^k|P_k|$ independent of the period.
The energy alone would give only $O(\sqrt k)$. Instead we control
the projection locally by the three measures just estimated.
Put $K(x)=(1+x^2)^{-2}$ and use ordinary line convolution with
periodically extended functions or measures.

\begin{lemma}[Uniform local mass bound]\label{lem:hall-mass}
For every $\epsilon>0$
there is $C_\epsilon$ such that for all large $k$
\begin{equation}\label{eq:local-mass}
 |P_k|\le\epsilon K*|P_k|+C_\epsilon K*M_k .
\end{equation}
Consequently $\int_0^k|P_k|\,dx=O(1)$ and $W\in L^1(\R)$.
\end{lemma}
\begin{proof}
For the proof by contradiction only, recenter the finite maps and
use $F$ for the limit in these new coordinates. If the estimate
fails, translate failing points to zero along $k\to\infty$
and set $a_k=|P_k(0)|>0$, $w_k=P_k/a_k$. Then
\[
 \int K|w_k|\le1/\epsilon,\qquad
 \int K\,dM_k=o(a_k).
\]
Here $a_k=O(1)$ by the coefficient bound. Consequently $P_k\to0$
locally uniformly by local $L^2$ convergence and the uniform derivative
bound. The $w_k$ have a locally uniform entire limit $w$ after
subselection, $|w(0)|=1$. Indeed convolution with the inverse transform
of a smooth cutoff equal to one on $[-1,1]$ and supported in
$[-1-\eta,1+\eta]$ reproduces $w_k$. Integration by parts in this
kernel gives for every $\eta>0$
\[
 |w_k(z)|\le C_{\epsilon,\eta}(1+|z|)^8
                 e^{2\pi(1+\eta)|\Im z|}.
\]
The same argument for $R_k/a_k$ gives local uniform convergence
to zero by nonnegativity, the weighted bound and bounded bandwidth.

Counting crossings using $w_k$ in place of $P_k$ in
the preceding argument again gives locally bounded variation of
the lifts. Thus $F_k\to F$ locally in $L^1$ along a subsequence,
and $\widehat F=0$ on $(-1,1)$ because $P_k\to0$. On compact sets
away from the real zeros of $w$ the variation of $F_k$ tends to
zero by $\int K |w_k|\,d|dF_k|=o(1)$. Hence $F$ is constant between
its locally finite jumps, all at zeros of $w$.

Every maximal plateau of $F$ has length less than $4/5$.
Indeed convolution with
$\kappa(x)=b\operatorname{sinc}^2(\pi b x)$, $b=99/100$, vanishes
by the spectral gap. To justify this test multiply by Schwartz
cutoffs tending to one with bandwidth tending to zero, then pass by
dominated convergence. This probability kernel has more than half
its mass on $[-2/5,2/5]$, since $\sin t/t\ge1-t^2/6$ there for
$t=\pi b x$. The value at the midpoint of a longer plateau could
not average to zero.

Each such plateau $(a,b')$ with value $u$ has a further zero of $w$
in its interior. In fact
$\int_a^{b'}\Im(\bar u w)\,dx=0$. Choose jump points of $F_k$ tending
to the two genuine endpoints, possible by local $L^1$ convergence.
Sum the exact plateau variation identities between them, divide by
$a_k$ and pass to the limit. The stress identity divided by $a_k$
now gives $\Re(\bar w\partial_yY)=0$ inside that interval.
But $\Re(\bar u\partial_yY)<0$ there by the Poisson integral and
nonconstancy of $F$. Thus an interior zero of $\Im(\bar u w)$ must
be a zero of $w$.

The disk of radius $r$ therefore contains at least $5r-O(1)$ zeros
of $w$, counting the genuine endpoints and one interior point per
plateau. Jensen's formula and the growth bound give an integrated
zero count at most $4(1+\eta)r+O_\eta(\log(2+r))$, since the angular
mean of $|\sin|$ is $2/\pi$. This contradicts the integrated lower
bound for $\eta<1/4$, proving \eqref{eq:local-mass}.
Choosing $\epsilon\|K\|_1<1/2$ and integrating over one period gives
the asserted uniform $L^1$ bound. Returning to the original centers
$t_k$, Fatou's lemma now gives $W\in L^1(\R)$.
\end{proof}

\subsection{The two edges of the omitted spectrum}\label{sec:hall-identities}
Set $E_k=e P_k^\#$ and $D_k=e P_k$ in this proof only, and use
$E=e W^\#$ and $D=e W$ for their limits.
Write $G_k=F_k-P_k$. For periodic data $b$ write $H_b$ for its
strictly positive Fourier modes continued to the upper half-plane,
$U_b=H_b'/(2\pi i)$. Define
\[
 A_k=e^{-2\pi iz}H_{G_k},\qquad B_k=e^{-2\pi iz}H_{\bar G_k},
 \qquad A_{k,1}=A_k+A_k'/(2\pi i)
\]
and similarly $B_{k,1}$. These are holomorphic with nonnegative
frequencies, since the positive modes of $G_k,\bar G_k$ start at
$1+1/k,1$ respectively in scaled units. In particular both
$E_k A_k$ and $D_k B_k$ have strictly positive frequencies.

All $A_k,B_k$ are uniformly bounded for $y\ge1$. For example
the multiplier before demodulation is $e^{-2\pi y(s-1)}$ on
$s\ge1$. Extend it as a smooth function of $y(s-1)$ vanishing
for $y(s-1)\le-1/2$. Its inverse transform has uniformly bounded
$L^1$ norm by scaling and the convolution acts on uniformly bounded
periodic data. For $0<y<1$ the same conclusion with polynomial
loss in $1/y$ follows using a fixed cutoff from $1/2$ to $1$ in
$s$ (bound the multiplier and its second derivative in $L^1$).
Consequently there are holomorphic limits $A,B$ after extraction,
with $A',B'=O(1/y)$ for $y\ge 2$ by Cauchy's estimate.
Also $E,D=o(1/y)$ uniformly in $x$ as $y\to\infty$ by their integral
formulas, since the continuous $\widehat W$ vanishes at both band
edges.

On each finite plateau let $L_k'=\Im(\overline{P_k}F_k)$ with
$L_k=0$ at the left endpoint. Alignment and integrated phase
variation give $L_k\ge0$ and zero terminal value. The plateau
lengths are uniformly bounded. Otherwise after centering on
intervals of lengths tending to infinity, $F_k$ tends locally
along a subsequence to a unimodular constant. Its convolution with
$\kappa$ from Section~\ref{sec:hall-count} equals $\kappa*P_k$,
whose squared integral per period is bounded. Local convergence to
a constant of modulus one contradicts that bound.
Thus $\int_{\rm period} L_k\le C\int_{\rm period}|P_k|$.
Take a locally uniform limit $L\ge0$ by the derivative bound.
It is in $L^1(\R)$ by Fatou.

For $g\in L^1(\R)$ put
$\mathcal P g(z)=(\pi i)^{-1}\int g(t)/(t-z)\,dt$.
Then in the upper half-plane
\begin{align}
 EA-DB&=i(\mathcal P L)',\label{eq:phase-L}\\
 EA_1+DB_1&=\frac{i}{4\pi}(\mathcal P |W|^2)' .
 \label{eq:phase-S}
\end{align}
Here $A_1=A+A'/(2\pi i)$ and likewise for $B_1$.
To verify both identities first work on the period, replacing
$\mathcal P$ by twice the strictly positive projection. The
imaginary boundary part in the first identity is
$\Im(\overline{P_k}G_k)=L_k'$ by splitting $G_k$ into its two
frequency halves. In the second the analytic left side equals
\[
 R_k-P_k^\# U_{P_k}-P_k U_{\bar P_k}
\]
by the finite stress identity. For a pair of modes $s,t$ of $P_k$
with coefficients $b_s,b_t$, the multiplier of
$b_s\bar b_t e^{2\pi i(s-t)x}$ in the real boundary part is
\[
 \frac{|s|+|t|-|s-t|}{2}-\frac{|s|+|t|}{2}
 =-\frac{|s-t|}{2}.
\]
The first term is the common tail length in $R_k$, zero for
opposite signs. The result is the real part of the stated right
side. Equality of one component suffices in both cases since the
analytic series have strictly positive frequencies. Finally the
differentiated kernel $(\pi i)^{-1}(t-z)^{-2}$ periodizes to
the derivative of twice the positive projection by Fourier
integration. Its tails vanish uniformly on compact subsets after
pairing with $L_k$ or $|P_k|^2$, by bounded mass per period.
This proves the two line identities.

\subsection{Quadratic decay of the projection}\label{sec:hall-decay}
\begin{lemma}[Quadratic decay]\label{lem:hall-decay}
For the projection of Lemma~\ref{lem:hall-profile} there is
a constant $C$ such that $|W(x)|\le C/(1+x^2)$ for every
real $x$.
\end{lemma}
\begin{proof}
The proof uses the stress
to rule out a slower decay. At the critical zero density the
stress alone leaves a square wave, for which we will need
\eqref{eq:phase-L}.
We use the spatial identity
\begin{equation}\label{eq:spatial-stress}
 R_B(x)=\frac{1}{4\pi^2}\int_\R
              \frac{|W(t)-W(x)|^2}{(t-x)^2}\,dt .
\end{equation}
Indeed insert the Fourier representation of $W$. The integrated
pair multiplier for frequencies $s,t$ is
$(|s|+|t|-|s-t|)/2$, by polarization and
$\int |(e^{2\pi isu}-1)/u|^2du=4\pi^2|s|$ by Parseval.
This is the common tail length in $R_B$.

Suppose the asserted decay fails. Let $M_n$ be the maximum of
$|W|$ on $2^n\le |x|\le2^{n+1}$ for $n\ge0$. There are indices
tending to infinity with $4^n M_n\to\infty$ and
$M_{n-1},M_{n+1}\le 4 M_n$. Indeed start at record highs of
$4^n M_n$, then move forward as long as $M_{n+1}>4 M_n$.
This stops by boundedness and preserves the record property.

Choose points $X$ of maximum at such indices and put $a=M_n$,
so $a\to0$, $X^2a\to\infty$ and $|W(X+t)|\le4a$ for
$|t|\le |X|/4$. Thus $|W(X+t)|/a\le C(1+t^2)$ globally.
As before, smooth Fourier reproduction gives compactness of the
normalized translates. We have $R_B(X+x)=o(a)$ uniformly for
bounded real $x$. In \eqref{eq:spatial-stress}, distances below
one cost $O(a^2)$ by the local derivative estimate. Up to distance
$|X|/8$ the same bound follows by integrating the inverse square.
Beyond that distance the contribution is $O(\|W\|_2^2/X^2+a^2/|X|)$.
For complex compactness note that $R_B(X+x)/a\le C(1+x^2)$
on the entire real line. Use the same argument for $|x|\le |X|/16$
(the derivative is $O(a)$ there by convolution with the derivative
of a reproducing kernel, splitting at $|X|/8$), and boundedness
of $R_B$ elsewhere. Apply smooth reproduction at bandwidth two.
Hence along a subsequence
\[
 W(X+z)/a\to w(z),\qquad R_B(X+z)/a\to0
\]
locally uniformly, with $|w(0)|=1$, $|w|\le4$ on the real axis
and bandwidth one.

Whenever the normalized projection converges to a nonzero $w$,
the lifts have locally bounded variation after translation.
Indeed take a diagonal sequence of the finite maps approximating
each translated pair to error $o(a)$ for the projection on
expanding complex disks and $o(1)$ in local $L^1$ for the maps.
Apply the crossing bound of Section~\ref{sec:hall-profile} to the normalized
projections, using one rotated imaginary part with nonzero limit.
The variation bound for lifts also passes to the line lifts
by Helly selection at each fixed translate.
Thus we obtain a local $L^1$ limit $v$ of $F(X+\cdot)$ with a
nondecreasing lift. It has gap $(-1,1)$ by translation of the
open band identity and decay of $W$. Write $Y_v$ for its Poisson
extension. The limiting stress equation is
\[
 w^\#(\partial_y+i\partial_x)Y_v+
 w(\partial_y+i\partial_x)\overline{Y_v}=0 .
\]
Moreover $dv=i(w/|w|)\,d|dv|$ off the real zeros by the weighted
variation equality of Section~\ref{sec:hall-profile}, passed to
the limit as there.

For every bounded maximal interval $I$ of constancy of $v$ with
value $u$ we have $\int_I\Im(\bar u w)=0$. Indeed the finite
approximants have jumps approaching both endpoints, since otherwise
a neighborhood of an endpoint would be constant in the limit.
Sum the exact plateau identities between these jumps, divide by
$a$ and pass to the limit by local uniform convergence of the
normalized projections and local $L^1$ convergence of the maps.
Also $|w(z)|\le|w^\#(z)|$ in the upper half-plane. For the finite
maps this follows by reflecting each root of $z^lP$ in the unit
circle. More explicitly, writing $\zeta=e^{it_k}e(z/k)$, the
quotient $P_k/P_k^\#$ is a unimodular constant times
$\zeta^{k-l}\prod_{\rho}(\zeta-\rho)/(1-\bar\rho\zeta)$.
The inequality passes to normalized translates.

\paragraph{The homogeneous equation forces plateaus.}
On an interval avoiding real zeros put $u=w/|w|$. If $x$ is
an accumulation point of the support of $|dv|$, take shrinking
intervals on one side with nonzero variation and continuity
endpoints. The increments divided by their variations tend to
$iu(x)$ by the measure direction. Since the endpoints approach
the same one-sided unimodular value, the chord direction forces
this value to be $\pm u(x)$. The real projections onto $u(x)$
coincide across a jump, so $v$ must be continuous at $x$.
For $v_0=v(x)$ integration of $dv$ gives
\[
 0\le 1-\Re(\bar v_0 v(x+t))
 \le C |t|\, |dv|([x-|t|,x+|t|])=o(|t|)
\]
by smoothness of $u$. Consequently
$\limsup_{y\downarrow0}\Re(\bar v_0\partial_yY_v(x+iy))<0$.
In the differentiated Poisson formula the part $|t|<y$ with
the wrong sign contributes $o(1)$ and a fixed distant region
contributes a strictly negative amount by nonconstancy.
This contradicts the real part of stress, since replacing the
analytic factors by their values at $x$ costs $o(1)$ by
$y|\nabla Y_v(x+iy)|\to0$ at continuity points.

Every plateau has length at most $1/2$. Indeed take
$Q(x)=4\cos(2\pi x)/(\pi(1-16x^2))$ from
Section~\ref{sec:hall-endpoint}. It pairs to zero with every translate of
$v$ by the bandwidth reduction and Schwartz approximation used for Theorem~\ref{thm:real-limit}.
It is positive on $[-1/4,1/4]$ with exactly half its absolute
integral there, since it annihilates $\operatorname{sign}\cos(2\pi x)$
and their signs disagree outside this interval. If a plateau
contains such an interval up to endpoints, equality in the
triangle inequality forces the global square wave.

Each maximal plateau contains an interior zero of $w$:
the relative imaginary part has zero integral, and the zero stress on this interval forces any zero
of the relative imaginary part to be a zero of $w$ by the strict
normal derivative. Thus infinitely many plateaus cannot accumulate
at a real zero either. Indeed on a punctured neighborhood the
support is locally discrete by the preceding argument. Infinitely
many successive gaps approaching the puncture would give distinct
zeros of the nonzero entire function $w$ accumulating there.
This proves local finiteness.

\paragraph{The critical zero count.}
Suppose some plateau is shorter than $1/2$. Center at an interior
point where $w\ne0$, with distances $p,q$ to the endpoints,
$p+q<1/2$. Select an interior zero on every plateau.
The selected zeros beyond the central one have distances at most
$p+(n+1)/2$ on the left and $q+(n+1)/2$ on the right, $n\ge0$.
Stirling's formula gives, for fixed $c>0$,
\[
 \sum_{n\ge0,\ n+c\le 2T}\log\frac{2T}{n+c}
       =2T+(1/2-c)\log T+O_c(1).
\]
Thus including the central zero gives an integrated zero count
at least $4T-2(p+q)\log T+O(1)$. The sharp bound
$|w(z)|\le \|w\|_\infty e^{2\pi|\Im z|}$ gives Jensen's upper
bound $4T+O(1)$. For the sharp bound one can first multiply by
$e^{2\pi i(1+\eta)z}$ above the line and use boundedness from
smooth Fourier reproduction with cutoff of width $1+\eta/2$
on either side of zero. Apply the bounded half-plane maximum
principle and send $\eta$ to zero, likewise below the line.
A single additional zero, including any multiplicity or nonreal
zero, would add $\log T+O(1)$, impossible.

All zeros are therefore real and simple. The singularities of
$w/w^\#$ at the common zeros are removable. The resulting zero-free
entire quotient is contractive above the line by the reflected-root
inequality proved before the plateau argument.
The nonnegative harmonic function $-\log|w/w^\#|$ extends
continuously with value zero across the boundary, so is $2\alpha y$
by positive harmonic representation. Hence
$w=e^{i\alpha z+i\beta}g$ with $g$ real on the line.
The two bounds for $w,w^\#$ give
$|g(z)|\le C e^{(2\pi-\alpha)|\Im z|}$.
The same Jensen lower bound forces $\alpha=0$.

No jump is a zero, so all chords are perpendicular to one fixed
direction. They lie on one diameter since the common projection
of $v$ on that direction must vanish by the gap. The plateau
mean condition now gives $\int_I w=0$ on every plateau $I$.
The primitive starting at a jump vanishes at every jump and
is bounded on the line since the plateau lengths are bounded.
It has the same exponential growth bound by integrating first
on the real line and then vertically. Repeat Jensen about a
nonzero value of this primitive inside the short plateau.
The endpoint distances are now bounded by $p+n/2,q+n/2$
with $p+q<1/2$ for the new center. The integrated lower bound
$4T+(1-2(p+q))\log T+O(1)$ contradicts the upper bound.
This proves that $v$ is a square wave.

\paragraph{The omitted frequencies rule out the last possibility.}
Translate by a fixed offset and rotate both maps to arrange
$v=\operatorname{sign}\sin(2\pi x)$. Its positive-frequency derivative
$U_v=H_v'/(2\pi i)$ is
$(-2i/\pi)\tau/(1-\tau^2)$, $\tau=e^{2\pi iz}$, by summing
the odd harmonics. Thus $(w+w^\#)U_v=0$, which gives
\[
 w(x)=\alpha\sin(2\pi x)-i\beta\cos(2\pi x),\qquad
 \alpha=0,\quad \beta\in\R .
\]
Indeed the real part follows from the equation. For the imaginary
part, its integral over each half-cell vanishes by the plateau
means. Its centered box average thus vanishes on $1/4+\mathbb Z/2$.
Dividing the average by $\cos(2\pi z)$ gives a bounded entire
function by the sharp growth bound off small disks around the
zeros and the maximum principle inside them. Liouville's theorem
and the nonvanishing box multiplier
$\sin(\pi s/2)/(\pi s)$ on $[-1,1]$ prove the formula.

Here $H_v$ denotes the analytic strictly positive modes of this periodic
$v$. Passing in the phase identity \eqref{eq:phase-L} at
$X+iy$, after division by $a$, gives for $y\ge1$
\[
 (w^\#(iy)-w(iy))H_v(iy)
      =O(1/y).
\]
Here the translated, rotated positive modes of $G=F-W$ and its
conjugate converge to $H_v$ at fixed height. Indeed their
frequencies outside the gap are selected by a smooth cutoff
times the Poisson multiplier, with integrable inverse transform,
as for $A,B$ in Section~\ref{sec:hall-identities}. The modulations
cancel in the products and the common rotation cancels against
its conjugate. On the right the exact kernel is
$1/(\pi a(t-X-iy)^2)$. In $|t-X|<|X|/8$ we have $L(t)=O(a)$
by the uniform plateau length bound and the primitive construction
in Section~\ref{sec:hall-identities}. Indeed each finite primitive
there is bounded at a point by the integral of $|P_k|$ in a
fixed neighbourhood, and this passes to the limit at every point.
The near contribution is therefore $O(1/y)$. On the complement
the absolute value of the kernel is at most $64/(\pi a X^2)$,
which tends to zero. Here it matters that $X^2a\to\infty$.
This proves the displayed estimate.

Since $H_v(iy)=(-2i/\pi)e^{-2\pi y}+O(e^{-6\pi y})$, sending
$y$ to infinity gives
\[
 \beta=0 .
\]
This contradicts $|w(0)|=1$ before translation. Hence the quadratic
decay holds.
\end{proof}

\subsection{A nonvanishing factor above the line}
Put $c_\pm=\|W\|_2^2/(8\pi^2)\pm(2\pi)^{-1}\int_\R L$,
so $c_+>0$. We now use $a,b$ for the following functions.
Choose a real even smooth frequency cutoff $\chi$ supported in $(-1/2,1/2)$
and equal to one near zero. Let $a,b$ be the results of applying
this multiplier to $e^{-2\pi ix}G,e^{-2\pi ix}\bar G$, respectively,
where $G=F-W$. These entire functions are bounded on the real axis,
have spectrum in $[0,1/2]$ and are bounded in the upper half-plane
by the maximum principle as in the sharp growth estimate above.
As $y=\Im z\to\infty$, uniformly in $\Re z$,
\begin{equation}\label{eq:uniform-edges}
 z^2 E(z)a(z)\longrightarrow c_+,\qquad
 z^2 D(z)b(z)\longrightarrow c_- .
\end{equation}
Indeed $(z+i)^2 E$ and $(z+i)^2 D$ are bounded in the upper
half-plane. Their boundary bounds follow from
the decay just proved. Divide by $(1-i\epsilon z)^2$,
apply the bounded maximum principle and let $\epsilon\downarrow0$.
Also $L(t)=O((1+t^2)^{-1})$ by the local primitive bound above. For $g=L,|W|^2$ we have
\[
 z^2 i(\mathcal P g)'(z)\longrightarrow \pi^{-1}\int_\R g .
\]
On $|t|\le |z|/2$ use dominated convergence. On the complement
$|z|^2 g(t)$ is bounded and $\int_\R |t-z|^{-2}\,dt=\pi/y$.
Now use \eqref{eq:phase-L} and \eqref{eq:phase-S}, since
$A',B'=O(1/y)$. Replacing $A,B$ by $a,b$ costs exponentially
little at these heights. The removed positive frequencies have
multiplier $(1-\chi(s))e^{-2\pi y s}$ for $s\ge0$, extended by
zero to the left, in the demodulated variable. Its inverse
transform has exponentially small $L^1$ norm by the bounds on
the multiplier and its second derivative in $L^1$. This proves
\eqref{eq:uniform-edges}.

\subsection{Returning with the real phase}
Fix $h$ large enough that on $\Im z\ge h/2$,
$z^2E(z)a(z)$ is within $c_+/2$ of $c_+$. In particular
$|a|$ is bounded below there since $z^2 E$ is bounded by
the proof of \eqref{eq:uniform-edges}. For a continuous argument along the line of height $h$ put
\[
 D_0(x)=\phi(x)-2\pi x-\arg a(x+ih).
\]
\begin{lemma}[Lift discrepancy]\label{lem:hall-discrepancy}
The real function $D_0$ is bounded. In particular
$|\phi(x+t)-\phi(x)-2\pi t|\le C\log(2+|t|)$ for real $x,t$.
\end{lemma}
\begin{proof}
By the root count in Section~\ref{sec:hall-profile} $E_n=e P_n^\#$ is zero-free above
the line, hence so is $E$ by Hurwitz. For the upper analytic
logarithm of $E_n$ the boundary argument satisfies
\[
 \arg E_n(x+i0)=2\pi x-\gamma_n(x)+\mathrm{const}
\]
off the real zeros, with a single constant. Indeed at each
simple real zero the left side jumps down by $\pi$ and
the lifted argument $\gamma_n$ of $P_n$ jumps up by $\pi$.
Since $|\phi_n-\gamma_n|\le\pi$, the oscillation of
$\phi(x)-2\pi x+\arg E(x+i0)$ is at most $2\pi$ on
continuity points off the real zeros. To pass to this limit
compare any two such points by a path above the line with
vertical ends. The logarithmic derivatives converge uniformly
along the path and the finite lifts converge at its ends.

The argument change of $E$ along each vertical from $x$ to
$x+ih$, $W(x)\ne0$, is uniformly bounded. Indeed the family
$(1+x^2)E(x+z)$ is locally bounded in $z$ by the real
decay estimate and smooth Fourier reproduction. Its values
at $ih$ are bounded away from zero by
\eqref{eq:uniform-edges} and boundedness of $a$.
Along a hypothetical sequence of unbounded argument changes
take a nonzero entire limit. In a disk of radius greater
than $h$ with zero-free limiting circumference, divide out
the finitely many converging zeros with multiplicity.
The remaining factors converge to a zero-free function on
smaller disks by the Cauchy formula, so their logarithmic
derivatives are bounded on the segment. Each linear factor
contributes at most $\pi$ in absolute argument change, a
contradiction. Since the argument of $Ea$ at height $h$ has
bounded oscillation by the disk estimate and the bounded
argument of $x+ih$, the claim follows, including one-sided
values by limits.

It follows also that
\begin{equation}\label{eq:splice-discrepancy}
 |\phi(x+t)-\phi(x)-2\pi t|\le C\log(2+|t|).
\end{equation}
Indeed $\log|a|$ is bounded above height $h/2$, so the
harmonic gradient estimate gives $|a'/a|\le C/y$ for
$y\ge h$. Compare the two points via height $h+|t|$.

\end{proof}

A return of the circle values alone would forget the integer in
the lift. We keep $D_0$ as a second coordinate.

\begin{lemma}[Recurrence with a real phase]\label{lem:hall-return}
There is a translated limit $(v,D_*)$ of $(F,D_0)$ in local
$L^1$, with $v=e^{i\psi}$, such that $\psi$ is nondecreasing,
continuous at zero and satisfies \eqref{eq:splice-discrepancy}.
The spectrum of $v$ avoids $(-1,1)$. Write $a_v,b_v$ for the
$\chi$-filters of $e(-t)v(t)$ and $e(-t)\bar v(t)$, respectively.
The function $a_v(z+ih)$ is bounded away from zero for $\Im z\ge0$.
Integer returns to any neighborhood of $(v,D_*)$ have bounded gaps.
Along increasingly accurate returns $T\to\infty$ the lift gain and
the argument change of $a_v$ satisfy \eqref{eq:return-index}
with the same integer $D$.
\end{lemma}
\begin{proof}
Take the set of joint limits of
\[
 (F(m+\cdot),D_0(m+\cdot)),\qquad m\to+\infty,\quad m\in\mathbb Z,
\]
in local $L^1$. It is nonempty, compact and invariant in
both directions under the unit shift. Indeed the variation
bounds of \eqref{eq:splice-discrepancy} and the derivative bound on the high-line
argument give local compactness. Each limiting first component
$v$ has the gap $(-1,1)$ by the open-band identity in Section~\ref{sec:hall-profile}
and decay of $W$. The two filters $a_v,b_v$ are
bounded analytic above the line, and $a_v(z+ih)$ is bounded
away from zero for $\Im z\ge0$. This follows by translation,
since $W$ tends locally to zero in the moving frames and the
smooth filters give convergence on compact complex sets.

Choose a minimal nonempty compact shift-invariant subset,
by nested intersection for chains. Every member returns to
each of its neighborhoods with bounded gaps in the integers.
Indeed the two-sided orbit is dense by minimality, and
finitely many shifts of the neighborhood cover the subset.
Fix a member $(v,D_*)$ and shift the origin by a fixed real
amount to a continuity point of its limiting lift. This
preserves the returns and the following increment formula,
since translation by $c$ multiplies both translated filters by
$e(c)$ and leaves their argument increments unchanged. Translation
also commutes with the integer return shifts. There is a nondecreasing lift $\psi$ of
$v$ satisfying \eqref{eq:splice-discrepancy} and
\begin{equation}\label{eq:return-real}
 D_*(t)-D_*(s)=\psi(t)-\psi(s)-2\pi(t-s)
       -\big[\arg a_v(x+ih)\big]_{x=s}^{x=t}.
\end{equation}
Indeed translate $\phi$ with integer multiples of $2\pi$ removed
and use local compactness of the lifts and convergence of the
analytic logarithmic derivatives. The formula holds at
continuity points and then with right limits. We use these
representatives throughout, and $D_*$ is continuous at zero.

For increasingly accurate integer returns $T$ both coordinates
converge in local $L^1$. We need their values at the cut.
By \eqref{eq:return-real} there is a fixed $M$ such that
$D_*(t)+Mt$ is nondecreasing. Thus for $0<r<1$,
\[
 \frac1r\int_{-r}^0 D_*(T+s)\,ds-Mr
 \le D_*(T-)\le D_*(T)
 \le\frac1r\int_0^r D_*(T+s)\,ds+Mr .
\]
First let $T$ tend to infinity through the returns, then let
$r\downarrow0$. Both middle values tend to $D_*(0)$.
The same bounds at continuity points $\pm r$ of $D_*$ give
$\lim_{r\downarrow0}\limsup_T[\psi(T+r)-\psi(T-r)]=0$
along these radii, since the smooth terms of \eqref{eq:return-real}
have bounded derivatives. In particular the jump at $T$ is
$o(1)$. Comparing $v(T-)$ with its average on $[T-r,T]$
now gives $e^{i\psi(T-)}\to e^{i\psi(0)}$. Consequently
for an integer $D$,
\begin{align}
 \psi(T-)-\psi(0)&=2\pi D+o(1),\qquad D=T+O(\log(2+T)),\notag\\
 \big[\arg a_v(t+ih)\big]_0^T&=2\pi(D-T)+o(1).\label{eq:return-index}
\end{align}
The second line records the actual argument change, including
the integer.
\end{proof}

\subsection{The two pieces and the order of choices}
From now on $n$ indexes the original degrees and $k$ the target degrees.
Pass to a further sequence of the finite minimizers, moving
the origin to a cut such that in its frame
\[
 F_n\longrightarrow v\quad\text{in local }L^1,\qquad
 P_n\longrightarrow0\quad\text{locally uniformly}.
\]
The real lifts converge locally after subtracting integer
turns, at continuity points of $\psi$. This is a diagonal
selection. First take the translates of the line profile
giving the chosen member and its lift, then take sufficiently
late finite approximants on each fixed translated window by
Section~\ref{sec:hall-profile}. We can move the cut by a vanishing amount to
a continuity point of the finite lift, whose value therefore
tends to $\psi(0)$ modulo $2\pi$.

For each required accuracy take a late such $n$, then for
\emph{every} sufficiently large integer $k$ choose an integer
return $T$ at that accuracy with
\[
 S=k-n,\qquad T=S+\log^4 k+O_{\rm acc}(1),\qquad \ell=n+T .
\]
Here is the choice for all $k$ at once. For a decreasing
neighborhood basis indexed by $j$, let $\tau_j$ bound the gaps
between returns and choose increasing source degrees $n_j$
from the cut sequence. Take increasing thresholds $K_j\to\infty$
such that, whenever $k\ge K_j$,
\[
 n_j\le k/(j+2),\qquad 1+\tau_j\le(\log k)^4/j .
\]
For $K_j\le k<K_{j+1}$ use $n=n_j$ and the first return
at or after $S+\log^4 k$ to the $j$th neighborhood.
Thus $T\ge n$, $n=o(k)$, $T-S\sim\log^4 k$ and the local
convergences at the cuts hold along the full target sequence.

We now use $A,B$ for intervals in the new period $\ell$. Take $A=[0,n]$ for the old period and $B=[n,\ell]$ for the
inserted interval in the coordinate $s=t-n$. Write $U$ for
the resulting $\ell$-periodic concatenation of $F_n$ and $v$.
In these coordinates put $G_n=F_n-P_n$ and denote by $\mathcal C$
the Fourier multiplier with symbol $\chi$. Define
\[
 a_n=\mathcal C(e(-\,\cdot)\,G_n),\qquad
 b_n=\mathcal C(e(-\,\cdot)\,\overline{G_n}).
\]
The first omitted indices are $n+1$ and $-n$, so the spectra of
$a_n,b_n$ start no lower than $1/n,0$, respectively. Put
\[
 a_A(z)=e(-z/n)a_n(z),\quad b_A=b_n,\qquad
 a_B=a_v,\quad b_B=b_v .
\]
Each pair is defined on the whole line in its own coordinate.
They are uniformly bounded analytic functions on the upper
half-plane. Indeed $P_n$ is bounded by the band and the
bounded period energy, and the smooth filters have integrable
kernels. Use the maximum principle for the finite polynomials
and passage to the limit. The functions in the cut frames
at the two ends of both intervals converge on complex compact
sets to the same pair $a_v,b_v$, using integer $n,T$ and
the real-line local matching. For $A$ the two frames agree
exactly by periodicity.

Let $\theta(t)=t/n$ on $A$ and $1$ on $B$, continued by
$\theta(t+\ell)=\theta(t)+1$. Denote piecewise evaluation by
a subscript $j$, meaning $j=A$ or $B$ with the appropriate
local coordinate. Let $J$ now denote the Fourier multiplier equal to one on
$[-1,1]$ and to $\chi(|s|-1)$ outside. Thus
\begin{equation}\label{eq:splice-filter}
 JU=\mathbf1_A P_n+e(t+\theta(t))a_j+
          \overline{e(t)b_j}+o_{L^2}(1)
\end{equation}
on the period. Away from the cuts the error is bounded by
a rapidly decreasing function of distance to the nearer cut
by the Schwartz kernel. On fixed cut neighborhoods it tends
uniformly to zero by the local matching of both extensions.
This proves the assertion since on each whole input the identity
is exact. In fact $J$ fixes the measured projection and on the
remaining spectrum it is precisely the sum of the two translated
cutoffs, including at the band edges of the limiting map.

\subsection{Analytic factors on the longer circle}
Fix a sufficiently small $\delta>0$ independently of the
accuracy stages. All little-oh estimates through the construction
are for this fixed $\delta$. We work separately on the two
pairs of functions
\[
 f_j^+(z)=a_j(z+ih),\qquad f_j^-(z)=b_j(z).
\]
The minus factor may vanish identically in the limiting coordinates
at the cut. We therefore perturb both factors before using their
logarithms.

The two signs have different roles. The plus turn is fixed by
the argument on the high line. For the minus turn we may insert
additional zeros at the disk center. We state the allowable size
of that correction explicitly to cover unequal windows as well.

\begin{lemma}[Analytic sewing with prescribed turns]\label{lem:hall-sewing}
Let $n,T\to\infty$ with $T\ge n$ and $\ell=n+T$. Assume the
following conditions on the two pairs of inputs.
\begin{enumerate}
\item They are uniformly bounded and analytic in the upper
half-plane and extend analytically across the real axis.
The first input $f_A^\pm$ is a polynomial in $e(z/n)$.
\item For each sign the four translates to the ends of the pieces
converge locally uniformly to the same analytic function
above the line and in a neighborhood of each real point.
\item For the plus sign, $|f_B^+|$ is uniformly bounded below by
a positive constant on the closed half-plane and
$[\arg f_B^+]_0^T=2\pi(D-T)+o(1)$ with $D-T$ an integer.
\end{enumerate}
Let $m_-$ be a positive integer depending on the stage, with
$\log^2(2+\ell)=o(m_-)$ and $m_-=o(\sqrt\ell)$.
For every sufficiently small fixed $\delta>0$ and all
sufficiently late stages there are uniformly bounded analytic
$\ell$-periodic functions $\widetilde g^\pm$ on the upper
half-plane and smooth real phases $P_\pm$ vanishing at zero,
with periodic derivatives tending to zero in both $L^2$ and
$L^\infty$. The phase increments in units of $2\pi$ are
$T-D$ and $m_-$, respectively. On the two pieces the boundary
values satisfy
$\|\widetilde g^\pm-\exp(iP_\pm)f_j^\pm\|_{L^2(0,\ell)}
\le C\delta+o(1)$ with $C$ independent of $\delta$.
\end{lemma}
\begin{proof}

We first make the boundary logarithms well defined and control
their local integrals. Matching the logarithms and most of the
zeros will then determine the winding up to a small correction.

\paragraph{Choosing perturbations.}
Suppress the sign. Perturb $f_A,f_B$ by adding respectively
\[
 \delta\xi\,\frac{-2\pi i/n}{1-e((z+i)/n)},\qquad
 \delta\xi\left(\frac1{z+i}+\frac1{z-T+i}\right),
 \qquad |\xi|\le1 .
\]
Call the results $g_A,g_B$. These additions are uniformly
$O(\delta)$ above the line and cost at most $C\delta$ in
the two boundary $L^2$ norms on their pieces. For the first
use the geometric series and Parseval. In all four cut frames
the added term approaches the same $\delta\xi/(z+i)$ on
compact sets above and near the line. In the plus case
$g_B$ remains bounded away from zero throughout the closed
upper half-plane.

For each sign the same $\xi$ must work on both pieces and
at every height. Choose it in a fixed compact subset of the unit disk
of area at least half the disk area, on which the perturbed
limiting cut function has no zeros on the real axis or on
the upward vertical through zero. Such a subset exists since
the excluded coefficients lie in countably many smooth
curve images, by solving for $\xi$. Require also that the
actual functions have no real zeros or zeros on the cut
verticals, excluding further sets of area zero. Indeed each
coefficient of $\delta\xi$ has strictly negative imaginary
part there. For $A$ this uses $\Re(1-w)^{-1}>0$ for $|w|<1$,
and for $B$ it holds separately for the two summands.

We may impose simultaneously, for a small fixed $c>0$,
\begin{align*}
 |g_j(p+iH)|&\ge c\delta H^{-3}
  &&(H=1,2,4,\ldots,\quad p\text{ either end of piece }j),\\
 |g_A(i\infty)|&\ge c\delta/n .
\end{align*}
Here $i\infty$ means the disk center in the finite periodic
variable. At either end of $A$ the modulus of the coefficient
of $\xi$ is
\[
 \frac{2\pi\delta/n}{1-\exp(-2\pi(H+1)/n)}
 \ge \frac{\delta}{H+1}.
\]
At either end of $B$ one term has imaginary part
$-\delta/(H+1)$ and the other has the same sign. At the disk
center for $A$ the modulus is $2\pi\delta/n$.
Indeed, for a value $a+b\xi$ with $b\ne0$, the bad set
$|a+b\xi|<\varepsilon$ is the disk centered at $-a/b$ of
radius $\varepsilon/|b|$. At height $H$ its radius is at most
$c(H+1)H^{-3}\le2cH^{-2}$, and at the center it is $c/(2\pi)$.
Summing the areas over the four ends at every dyadic height
and over the center excludes at most the following fraction of
the unit disk:
\[
 16c^2\sum_{d\ge0}2^{-4d}+(c/(2\pi))^2<1/2
\]
for small $c$. This leaves a choice in the fixed compact set
even after the null sets have been removed. Choices can depend
on the stage. In any subsequence we can extract convergent
coefficients with a common limiting cut function satisfying
the stated avoidance on both lines.

\paragraph{Local control of the logarithms and zeros.}
Write $u_j=\log|g_j|$ on the boundary and list zeros
$\zeta=x+iy$ in the upper half-plane with multiplicity.
At either cut $p$ we have, for $R\ge1$,
\begin{equation}\label{eq:splice-log}
 \int_{|t-p|\le R}|u_j(t)|\,dt+
 \sum_{|\zeta-p|\le R}y\le C_\delta R\log(2+R).
\end{equation}
Use the full periodic extension for $A$. Here is the argument for
both inputs. Divide out the upper half-plane Blaschke product
of the zeros. For completeness, mapping to the disk, Jensen's
formula gives the Blaschke sum, so the normalized factors converge
on compact sets. Division by each finite subproduct preserves the
supremum bound by the maximum principle, hence so does division
by the product. The logarithm of a fixed upper bound $M>1$
divided by the remaining modulus is positive harmonic. Its
half-plane representation is the Poisson integral of
$\log M-u_j$ plus a nonnegative multiple of height. Indeed the
input continues across each finite boundary interval and has
no real zeros. The product also continues there by the Blaschke
sum and absence of finite accumulation, excluding any singular
boundary measure. The dyadic lower bounds force the linear term
to vanish, since at $p+iH$ the total logarithmic loss is
at most $C_\delta\log(2+H)$ for all dyadic $H$.

Take $Z=p+iH$ with $2R\le H<4R$ dyadic. More explicitly,
\[
 \log\frac{M}{|g_j(Z)|}=
 \frac1\pi\int_\R\frac{H(\log M-u_j(t))}{(t-p)^2+H^2}\,dt
 +\frac12\sum_\zeta
       \log\left(1+\frac{4Hy}{|Z-\zeta|^2}\right).
\]
Both terms are nonnegative. On $|t-p|\le R$ the kernel is
at least a constant times $R^{-1}$ and $|u_j|\le
(\log M-u_j)+\log M$. For $|\zeta-p|\le R$ we have
$R\le|Z-\zeta|\le5R$ and $y\le R$, so each logarithm
dominates a constant times $y/R$. This proves
\eqref{eq:splice-log} and the factorization up to a constant phase.
For $A$ the corresponding disk factorization is
finite in its zeros, by continuation and the nonzero center
value. Jensen at the center gives in addition
\[
 \int_0^n |u_A|+\sum_{0\le x<n} y
       \le C_\delta n\log(2+n)
\]
with no height restriction, since the negative logarithm of
the disk radius of a zero is $2\pi y/n$.

\paragraph{Constructing the periodic factor.}
On the $\ell$-circle use the following data.
\begin{itemize}
\item Concatenate the two real logs, smoothing the joins
by a fixed smooth partition of unity in unit neighborhoods,
using the actual extensions. Denote the result by $u$.
The change there tends to zero in $C^2$ relative to either
side by the common limiting cut function and zero avoidance.
\item Retain every upper zero from one period of $A$.
From $B$ retain those with $0<x<T$ and $0<y\le T$,
translated horizontally by $n$. This list is finite.
\end{itemize}
Form a bounded analytic periodic function $\widetilde g$
using the exponential of the disk Schwarz integral of $u$
and the finite disk Blaschke product of the listed zeros,
in the variable $e(z/\ell)$. Its sup norm is uniformly bounded
by the boundary bound on the inputs. Its change of argument
in one period is $2\pi$ times the size of the list.

\paragraph{Controlling the change of argument.}
Let $\Delta$ be the argument of $\widetilde g/g_j$ on
each piece, choosing lifts successively with the small
jump at each join, including the join to the next period.
These jumps are $o(1)$ by matching and avoidance of zero.
The derivative on the open pieces satisfies
\begin{equation}\label{eq:splice-speed}
 \|\Delta'\|_2=o(1),\qquad
 \|\Delta'\|_1\le C_\delta\log^2(2+\ell).
\end{equation}
These estimates serve different purposes. The $L^2$ bound
controls the spectral cost of changing phase. The $L^1$ bound
limits the number of turns we may have to correct.

For either input or the sewn function $g$, with $u_g=\log|g|$,
the boundary derivative is
\[
 (\arg g)'(t)=
 \frac1\pi\operatorname{pv}\int_{\R}
       \frac{u_g(t)-u_g(s)}{(t-s)^2}\,ds+
 \sum_{\zeta=x+iy}\frac{2y}{|t-\zeta|^2}.
\]
The outer term is minus the inward normal derivative of
the Poisson integral by Cauchy--Riemann. For a period $l$
repeat the data on the line. In fact for each disk zero
$a=e(\zeta/l)$ the geometric series gives
\[
 \sum_{m\in\mathbb Z}\frac{2y}{|t-\zeta-ml|^2}
 =\frac{2\pi}l\frac{1-|a|^2}{|e(t/l)-a|^2}.
\]
The nonzero disk center values and the dyadic bound on the
line exclude any additional linear phase. Subtract the
formulas in each piece to obtain $\Delta'$.

The repeated absolute logs and zero heights still satisfy
\eqref{eq:splice-log} at every join, uniformly even if $T/n$
is unbounded. Split the horizontal projection of a disk of
radius $R$ at the joins. A full piece of length $l$ costs
at most $C_\delta l\log(2+l)$ by disk Jensen for $A$ and
\eqref{eq:splice-log} at radius $2T$ for $B$. Their lengths
sum to at most $2R$, so the total is $O_\delta(R\log(2+R))$.
For each of the at most two partial pieces use the old estimate
at the end inside the disk, with radius $2R$. The smoothing
affects only bounded strips with bounded data at each join.

\paragraph{Away from a join.}
For a point $t$ at distance $s\ge2$ from the nearer join,
the boundary logarithms agree at $t$, so the constant terms
in the two singular integrals cancel. All unmatched data are at
distance at least $s/2$, including the omitted zeros above height
$T$ for $B$. Write $\nu$ for the sum, over both the input and the
periodic factor, of the measures $|u_g|\,dt$ on the line and
$\sum_\zeta y\,\delta_\zeta$ in the half-plane. With $p$ the
nearer join and $r_d=2^ds/2$, the contribution from
$r_d\le |z-t|<2r_d$ is at most
\[
 C r_d^{-2}\nu\{|z-p|\le 2r_d+s\}
       \le C_\delta\frac{\log(2+r_d)}{r_d}.
\]
Since $\log(2+r_d)\le\log(2+s)+d\log 2$ for $d\ge0$,
summing the series in $2^{-d}$ and $d2^{-d}$ gives
\[
 |\Delta'(t)|\le C_\delta\log(2+s)/(1+s).
\]
The same summation bounds the contributions from beyond a
large radius $R$ on any fixed join neighborhood by
$O_\delta(\log(2+R)/R)$ for $R$ sufficiently large.

\paragraph{Near a join.}
On each fixed join neighborhood the derivative tends uniformly
to zero on both sides. To check this pass to convergent
perturbation coefficients. For either input the log difference
$b=u-u_j$ tends to zero in $C^2$ on every fixed window, including
across the smoothed join. The part of the outer difference
within distance one is bounded by
\[
 \frac1\pi\int_0^1
 \frac{|2b(t)-b(t+r)-b(t-r)|}{r^2}\,dr
 \le\pi^{-1}\sup_{|s-t|\le1}|b''(s)|.
\]
On a fixed annulus outside this interval use uniform convergence.
On a fixed upper half-disk with zero-free semicircle the zeros
of both inputs converge with multiplicity to the same list
by the argument principle. There are none in the limit on
the cut vertical or diameter, so taking the left part of
one list and the right part of the other reproduces the
limiting list exactly. The retained height cutoff eventually
exceeds the radius. The preceding far bound now gives the
uniform convergence by letting the radius grow. This
subsequence argument works for all the allowed coefficients.
In particular, for fixed $R\ge2$, splitting the two pieces at
distance $R$ from their ends gives
\[
 \limsup\|\Delta'\|_2^2
 \le 4 C_\delta^2\int_R^\infty
        \frac{\log^2(2+s)}{(1+s)^2}\,ds .
\]
Let $R\to\infty$. Integration of the unsquared bound up to
$\ell$ gives the other estimate in \eqref{eq:splice-speed}.

\paragraph{Counting turns.}
Reinstate the signs. Close each normalized ratio across each cut
by the short arc on the unit circle. The increments on the two
open pieces and the changes of argument along the two arcs sum
to the change of argument around a closed curve. Thus the net increases
$N_\pm$ of $\Delta_\pm$, including the jumps, belong to $2\pi\mathbb Z$.
We claim that for all large stages
\[
 N_+=2\pi(T-D).
\]
Indeed the entire winding of $g_A^+$ cancels against its
copied zeros. There are no $B$ zeros for this sign.
The change of argument of $g_B^+$ on $[0,T]$ is that of
$f_B^+(t)$ up to $o(1)$, since their ratio stays within
$1/2$ of one and has matching endpoint values up to $o(1)$.
Thus the minus sign from the denominator in the ratio defining
$\Delta_+$ gives $-2\pi(D-T)+o(1)$. Since $D-T$ is an integer,
the error is a multiple of $2\pi$ and must vanish.

For $N_-$ we need only the bound
$O_\delta(\log^2(2+\ell))$ from \eqref{eq:splice-speed}.
Multiply $\widetilde g^-$ by $e(mz/\ell)$ with
\[
 m=m_--N_-/(2\pi).
\]
This is a nonnegative integer for large stages by
$\log^2(2+\ell)=o(m_-)$. The multiplier is bounded by one
above the line and adds $2\pi m/\ell$ to the phase derivative.
Its contribution to the derivative norm is $2\pi m/\sqrt\ell=o(1)$.

\paragraph{Smoothing the phases.}
For either extended lift $\Delta$ let $v_\Delta$ be its derivative
on the open pieces and let $\sigma_0,\sigma_n$ be its jumps at the two
joins, including the jump across the period boundary at zero.
The lift need not be periodic, but its distributional derivative
is periodic. With a fixed smooth probability kernel $\eta$
supported in $[-1,1]$ we have
\[
 (\eta*\Delta)'=\eta*v_\Delta+
 \sum_{p\in\{0,n\}}\sigma_p\sum_{r\in\mathbb Z}\eta(\,\cdot-p-r\ell).
\]
The first term has $L^2$ and sup norms bounded by
$\|\eta\|_1\|v_\Delta\|_2$ and $\|\eta\|_2\|v_\Delta\|_2$, respectively.
The other terms tend to zero in both norms since the jumps
are $o(1)$ and the translated supports are eventually disjoint.
Moreover for $|h|\le1$, integration along each segment gives
\[
 \|\Delta(\cdot-h)-\Delta\|_{L^2(0,\ell)}
 \le |h|\|v_\Delta\|_2+\sqrt{|h|}(|\sigma_0|+|\sigma_n|).
\]
Indeed each join is crossed on a set of length $|h|$ per period.
Averaging proves $\|\eta*\Delta-\Delta\|_2=o(1)$.

Subtract the smoothed values at zero to obtain $P_\pm$ and
adjust the constants of $\widetilde g^\pm$ by the same
subtractions in argument. Convolution preserves the net increases
because $\Delta(t+\ell)-\Delta(t)$ is constant. Thus
\begin{equation}\label{eq:splice-match}
 \widetilde g^\pm=\exp(iP_\pm) f_j^\pm+
                    O_{L^2}(\delta)+o_{L^2}(1).
\end{equation}
Here the phase error is bounded using $|e^{ix}-e^{iy}|\le|x-y|$
and the uniform modulus bound. The modulus change relative to
$g_j$ is $o(1)$ on the unit strips and zero elsewhere. Removing
the perturbations costs $C\delta$ with $C$ independent of $\delta$.

\end{proof}

\subsection{Solving for the two real changes}
The two pairs $a_j(\cdot+ih),b_j$ satisfy the hypotheses by the
matching of the filters, the high-line bound on $a_v$ and
\eqref{eq:return-index}. To determine the free integer $m_-$,
count turns of the carrier phases in \eqref{eq:splice-filter}.
The positive carrier makes $\ell+1$ turns and must make $k+1$
after transport. The negative carrier, counted before conjugation,
makes $\ell$ and must make $k$. The lift correction contributes
$S-D$ turns to the first and $D-S$ to the second. The excesses are
\[
 (\ell+1)+(S-D)-(k+1)=T-D,\qquad
 \ell+(D-S)-k=T+D-2S .
\]
The first equals the prescribed plus increment in turns.
Choose $m_-=T+D-2S$ for the second. This integer is
asymptotic to $2\log^4 k$ since $T-S\sim\log^4 k$ and
$D-T=O(\log(2+T))$. Thus it satisfies both size conditions.
The phase increments are exactly
\begin{equation}\label{eq:splice-net}
 2\pi(T-D),\qquad 2\pi(T+D-2S).
\end{equation}
The increments in \eqref{eq:splice-net} will correct both the
length and the winding. Determine $X(t)=t+d(t)$ and $\gamma(t)$ by
\begin{align}
 \gamma-2\pi d-2\pi X/k+2\pi\theta&=P_+,\notag\\
 -\gamma-2\pi d&=P_- .\label{eq:splice-transport}
\end{align}
Adding the two rows eliminates the phase and gives
\[
 (2+1/k)d(t)=\theta(t)-t/k-\frac{P_+(t)+P_-(t)}{2\pi},
 \qquad \gamma(t)=-P_-(t)-2\pi d(t).
\]
Both $d,\gamma$
vanish at zero and their derivatives are $o(1)$ in $L^2$
and $L^\infty$ since $\|\theta'\|_2=1/\sqrt n$ and
$\sqrt \ell/k\to0$. In particular $X$ is increasing and
bi-Lipschitz. By \eqref{eq:splice-net} the exact increments
under $t\mapsto t+\ell$ are
\[
 X(t+\ell)-X(t)=k,\qquad
 \gamma(t+\ell)-\gamma(t)=2\pi(S-D).
\]
Indeed the right side of the equation for $d$ increases by
$1-\ell/k-2(T-S)=(2+1/k)(S-T)$. Thus $d$ increases by
$S-T$ and the changes of $X/k$ and $\theta$ cancel.
This cancellation uses the first
unmeasured positive mode $n+1$ on the old circle and $k+1$
on the new one. On the other side the first unmeasured
modes are $-n$ and $-k$.

\subsection{Controlling negative frequencies}
Write $\Pi_-$ for the projection onto strictly negative
frequencies. We work on the line,
initially testing against analytic Schwartz functions $h$
with Fourier support compact in $(0,\infty)$ by the bilinear
pairing $\int f h$. An $L^2$ bound on these tests gives
an $L^2$ representative on the open negative half-line.

\begin{lemma}[Negative frequencies on the line]\label{lem:hall-line-transport}
For bounded analytic $f$ in the upper half-plane and a real
smooth change $X(t)=t+d(t)$ with small $\|d'\|_\infty$,
$d$ bounded and $d'\in L^2$, we use
\begin{equation}\label{eq:negative-transport}
 \|\Pi_-(f\circ X^{-1})\|_2\le C\|f\|_\infty\|d'\|_2 .
\end{equation}
For a smooth compactly supported complex $m$ we also use
\begin{equation}\label{eq:negative-primitive}
 \|\Pi_-((mf)')\|_2\le C\|f\|_\infty\|m'\|_2 .
\end{equation}

\end{lemma}
\begin{proof}
For either real or complex data $d$ take
a real even smooth compactly supported probability kernel $k$
and write
\[
 d_y=k_y*d,\qquad k_y(t)=y^{-1}k(t/y),\qquad
 D(t+iy)=d_y(t)+iy\,\partial_t d_y(t).
\]
Then $|\nabla D|\le C\|d'\|_\infty$ and
\[
 \iint_{y>0}|\bar\partial D|^2\,\frac{dt\,dy}{y}
       \le C\|d'\|_2^2.
\]
Indeed in $2\bar\partial D$ the undifferentiated
$\partial_t d_y$ cancels. The remaining terms
$i\partial_y d_y+iy\partial_t^2 d_y-y\partial_y\partial_t d_y$
are convolutions of $d'$ with dilates of smooth compactly
supported kernels of mean zero, using evenness for the first.
Apply Plancherel and integrate the squared multipliers against
$dy/y$. For real $d$ the extension $\mathcal X(z)=z+D(z)$
is bi-Lipschitz onto the upper half-plane for small derivative
bound. Reflect across the line and invert by contraction.
Heights are comparable and the inverse has the same integral
bound on its antiholomorphic derivative by change of variables
and the inverse matrix formula.

Plancherel also gives $\iint y|h'|^2\le C\|h\|_2^2$ for
analytic Hardy $L^2$ data. For an interval $I$ of length $\ell$
and midpoint $t_0$, take $h=\ell/(z-t_0+i\ell)$ and apply this
estimate to $h,fh$. Since $|h|\gtrsim1$ on $I\times(0,\ell)$,
the measure $y|f'(z)|^2\,dt\,dy$ has mass at most
$C\|f\|_\infty^2 \ell$ there. The same box bound holds for
$y|f'(\mathcal X^{-1}(z))|^2\,dt\,dy$ by the geometric bounds.
Thus
\[
 \iint y|f'(\mathcal X^{-1}(z))|^2 |h(z)|^2\,dt\,dy
 \le C\|f\|_\infty^2\|h\|_2^2 .
\]
Indeed if $|h(t+iy)|>s$, every point of $(t-y,t+y)$ has
centered maximal average of $|h|$ above $c s$ by the Poisson
bound on dyadic shells. Cover by the boxes of the connected
components of this level set, integrate in $s$ with weight
$2s$, and apply the Hardy--Littlewood maximal inequality.

Apply the Cauchy--Green formula to $(f\circ\mathcal X^{-1})h$
and use Cauchy--Schwarz with the last estimate and the inverse
derivative bound. This proves \eqref{eq:negative-transport}.
For \eqref{eq:negative-primitive} integrate by parts on the
line and apply the formula to $D f h'$ with $d=m$. Use
$\iint y|h'|^2$ directly. These formulas follow first on
truncated half-planes and then by passage: the test and its
derivatives decay rapidly, $D$ is bounded, the area integrals
are absolutely convergent and the boundary approach for $f$
is nontangential almost everywhere. Equivalently one can
first shift $f$ up by a positive height and use bounded
convergence in the boundary pairings.
\end{proof}

\subsection{Two estimates on a period}
Write $\Pi_-^{(r)}$ for the strictly negative Fourier projection
on a circle of length $r$. The first estimate below controls a
change of variable over the entire circle. The second localizes
analytic inputs to the two pieces. In that estimate the derivative
of a product can be taken in distributions.

\begin{lemma}[Transport and localization on circles]\label{lem:hall-transport}
Let $X(t)=t+d(t)$ be increasing and bi-Lipschitz with
$X(t+\ell)=X(t)+k$, $k/\ell\to1$ and $\|d'\|_\infty$
sufficiently small.
For a bounded analytic $\ell$-periodic function $f$ we have
\begin{equation}\label{eq:circle-transport}
 \|\Pi_-^{(k)}(f\circ X^{-1})\|_{L^2(0,k)}
          \le C\|f\|_\infty\|d'\|_{L^2(0,\ell)} .
\end{equation}
For a compactly supported
Lipschitz $m$ on an interval of length at most $2\ell$, and
$f$ bounded analytic on the half-plane, periodize $(mf)'$
by summing translates of period $\ell$. Then
\[
 \left\|\Pi_-^{(\ell)}\operatorname{Per}_\ell((mf)')\right\|_2
       \le C\|f\|_\infty\|m'\|_{L^2(\R)} .
\]
Both constants are independent of the period.
\end{lemma}
\begin{proof}
We first normalize the target length.
Put $Y=(\ell/k)X$ and $\widetilde d=Y-\mathrm{id}$. Then
$\widetilde d$ is periodic and
\[
 \widetilde d'=\frac{\ell}{k}
 \left(d'-\frac1\ell\int_0^\ell d'(t)\,dt\right),\qquad
 (f\circ Y^{-1})(x)=(f\circ X^{-1})(kx/\ell).
\]
The first identity gives $\|\widetilde d'\|_2\le(\ell/k)\|d'\|_2$
and preserves smallness of the supremum norm. The second identity
preserves the Fourier indices and multiplies the $L^2$ norm by
$\sqrt{\ell/k}$. Thus it suffices to treat the equal lengths.

\paragraph{Transport on the cylinder.}
First assume smooth data. Extend $Y$ by the construction of
Lemma~\ref{lem:hall-line-transport} for $\widetilde d$, and denote
the extension by $\mathcal Y$. Both $\mathcal Y$ and its inverse
commute with translation by $\ell$. On
$\mathcal D=[0,\ell)\times(0,\infty)$ we have
\[
 \int_{\mathcal D}|\bar\partial\mathcal Y^{-1}|^2
             \frac{dt\,dy}{y}\le C\|\widetilde d'\|_2^2 .
\]
Indeed a kernel of mean zero in that construction multiplies
the $j$th coefficient of $\widetilde d'$ by
$\widehat K(yj/\ell)$. For $j\ne0$ changing variables to
$y|j|/\ell$ leaves the same two finite integrals of
$|\widehat K(\pm u)|^2\,du/u$ at every period. The constant
mode drops out. Apply Parseval and then the inverse matrix
formula, now changing variables on the cylinder.

The box bound on the lifted measure
$d\mu=y|f'(\mathcal Y^{-1}(z))|^2\,dt\,dy$ holds by the line estimate.
Its total mass per period is at most $C\ell\|f\|_\infty^2$
by bounded change of variables and the series estimate
$\iint y|f'|^2\le C\int_0^\ell|f|^2$ over a period.
The maximal function proof above therefore applies on the
circle, using component boxes for proper level sets and this
total bound for the full circle. The periodic maximal bound
follows by restricting the line estimate to three periods
for radii below $\ell$ and using the mean for larger radii.
Thus every trigonometric polynomial $h$ with strictly positive
indices satisfies $\int_{\mathcal D}|h|^2\,d\mu
\le C\|f\|_\infty^2\|h\|_2^2$.
Apply Cauchy--Green to $(f\circ\mathcal Y^{-1})h$.
The vertical sides cancel and the extension of $h$ decays
at the top. Hence
\[
 \left|\int_0^\ell(f\circ Y^{-1})h\,dt\right|
 \le 2\left(\int_{\mathcal D}|h|^2\,d\mu\right)^{1/2}
       \left(\int_{\mathcal D}|\bar\partial\mathcal Y^{-1}|^2
                        \frac{dt\,dy}{y}\right)^{1/2}.
\]
With the unnormalized norm, testing against such polynomials of
unit $L^2(0,\ell)$ norm gives exactly the norm of the strictly negative
projection by duality. No factor of $\sqrt \ell$ enters.
This proves \eqref{eq:circle-transport}, with the same boundary
passage as above. A Lipschitz displacement here is allowed
by periodic smoothing, first with the analytic input shifted
up and then by passage in $L^2$ using bounded Jacobians.

\paragraph{Localization from the line.}
For the second assertion unfold the periodization against the
same test $h$. Integration by parts gives
\[
 \int_0^\ell \operatorname{Per}_\ell((mf)')h\,dt
        =-\int_\R mf h'\,dt .
\]
As in \eqref{eq:negative-primitive}, extend $m$ to $D$ and apply
Cauchy--Green to $Dfh'$ on the line. At each height $y$ the
support of $D$ lies on an interval of length at most $2\ell+O(y)$.
This justifies the passage at the top by exponential decay of
$h'$, and at most $C(1+y/\ell)$ periods meet the support.
Consequently the factor from the test is bounded in square by
\[
 C\int_0^\infty y(1+y/\ell)\int_0^\ell|h'(t+iy)|^2\,dt\,dy
 \le C'\|h\|_2^2
\]
by Parseval. Indeed at index $j\ge1$, with $\omega=2\pi j/\ell$,
the factor on the squared norm is
$\omega^2\int_0^\infty y(1+y/\ell)e^{-2\omega y}\,dy
=1/4+1/(8\pi j)$. The other factor is bounded by
$C\|f\|_\infty\|m'\|_2$ by the estimate on $\bar\partial D$
on the line. Approximate a compactly supported Lipschitz $m$
by convolution, allowing support lengths up to $3\ell$ in
this argument. The integrals against $fh'$ converge, and
duality gives the assertion.
\end{proof}

\subsection{The cost of shifting the first filter}
Let $R_j=a_j-a_j(\cdot+ih)$. We show that
\begin{equation}\label{eq:splice-residual}
 \big\|\Pi_-^{(k)}
       ((\exp(iP_+)R_j)\circ X^{-1})\big\|_2=o(1)
\end{equation}
where the piecewise expression includes the periodic repetition.
The two inputs need only agree near the cuts. Neither has to
be small there.

Replace the sharp joins by a smooth partition over widths
$M\to\infty$ sufficiently slowly. More explicitly take on
the line the interval indicators of $A,B$ convolved with
a smooth probability kernel supported in $[-M,M]$ obtained
by dilation, and sum the resulting products with the local
extensions over translates by $\ell$. Take $M<n/4$.
The error costs $o(1)$ in $L^2$ because on both collars
the uniform differences of the two residuals can be made
$o(M^{-1/2})$ by local convergence and diagonal choice.
Include the periodic factor $\exp(iP_+)$ in each multiplier
$m$. Each has $\|m'\|_2=o(1)$ by the phase estimate and
the cutoff cost $O(M^{-1/2})$.

\paragraph{Why the vertical shift costs little.}
The difference defining $R_j$ has a bounded analytic primitive
$Q_j(z)=-i\int_0^h a_j(z+iy)\,dy$. Put
$V_j=\Pi_-^{(\ell)}\operatorname{Per}_\ell(mR_j)$.
The identity $mR_j=(mQ_j)'-m'Q_j$ lets us apply the localization
estimate of Lemma~\ref{lem:hall-transport} twice, first to $mQ_j$
and then to $mR_j$. We obtain
\[
 \|V_j\|_2\le C\|Q_j\|_\infty\|m'\|_2+
   \|\operatorname{Per}_\ell(m'Q_j)\|_2=o(1),\qquad
 \|V_j'\|_2\le C\|R_j\|_\infty\|m'\|_2=o(1).
\]
The translates in the first estimate have bounded overlap.
The Sobolev estimate on unit intervals now gives
$\|V_j\|_\infty=o(1)$. The remaining nonnegative parts
are therefore uniformly bounded analytic by Poisson extension,
since the original periodized products are uniformly bounded.
Apply \eqref{eq:circle-transport} to these parts and bounded
change of variables to the errors. This proves
\eqref{eq:splice-residual}.

\subsection{Projection, lift and limit}
We first isolate the final correction to the lift. The cost
depends only on local variations of the added phase and on
the two mismatches at the joins.

\begin{lemma}[Repair of a lift]\label{lem:hall-repair}
Let a right-continuous lift $\Psi$ be nondecreasing on each of
two pieces of a period, both of lengths tending to infinity,
with a constant increment under translation by that period.
The increment may depend on the period. Suppose the
two join errors are $o(1)$ and every interval of some fixed
length $b$ within either piece has gain at least one.
Let $\gamma$ be locally absolutely continuous with periodic
derivative tending to zero in $L^2$ and $L^\infty$.
The running supremum of $\Psi+\gamma$ is a nondecreasing lift
of the same increment as $\Psi+\gamma$ and differs from it
by $o(1)$ in period $L^2$.
\end{lemma}
\begin{proof}
Every interval of length $2b$ eventually crosses at most one
join and contains a full length $b$ in one piece. Its net gain
for $\Psi+\gamma$ is positive. Thus the supremum uses only the
preceding $2b$ units. The increase is bounded by the integral
of $|\gamma'|$ over that interval plus the absolute join errors
within it. The first term has period norm at most
$2b\|\gamma'\|_2$ and each join affects a bounded length.
Period translation preserves the supremum up to the prescribed
increment, and right continuity follows from that of the input.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:insertion}]
Set $V(X(t))=e^{i\gamma(t)}U(t)$, a function of period $k$.
The change of variables satisfies
\[
 (JV)\circ X=e^{i\gamma}JU+o_{L^2(0,\ell)}(1).
\]
Indeed write the convolution kernel as $K$. After substitution,
compare $K(X(t)-X(s))X'(s)$ with $K(t-s)$. The mean value theorem
and the uniform lower bound on $X'$ bound the difference by
$C_N(1+|t-s|)^{-N}(|d(t)-d(s)|+|d'(s)|)$ for any $N$.
Use $|e^{i\gamma(t)}-e^{i\gamma(s)}|\le|\gamma(t)-\gamma(s)|$
and apply Minkowski on one period. Differences at offset $u$
of either real change cost at most $|u|$ times its derivative
norm per period, also for the nonperiodic lifts.

Use \eqref{eq:splice-filter} in this formula. In the new
coordinate $x=X(t)$ the positive term is exactly, before
the approximation of the factors,
\[
 e((1+1/k)x)
 \left\{ \exp(iP_+(t))\big(f_j^+(t_{\rm loc})+
                                   R_j(t_{\rm loc})\big)\right\},
\]
where $t_{\rm loc}=t$ on $A$ and $t-n$ on $B$.
By \eqref{eq:splice-transport} the negative term is
$\overline{e(x)\exp(iP_-(t))f_j^-(t_{\rm loc})}$.
Thus by \eqref{eq:splice-match},
\eqref{eq:circle-transport} and \eqref{eq:splice-residual},
the measured projection of these two terms has norm at most
$C\delta+o(1)$. Indeed for $1-k\le j\le k$ the required
indices before modulation and conjugation are $j-(k+1)$
and $-j-k$, both ranging over $-2k,\ldots,-1$.
The remaining term
$(e^{i\gamma}\mathbf1_A P_n)\circ X^{-1}$ has squared norm
at most $(1+o(1))n W_n(n)$ by the Jacobian bound.
The multiplier $J$ is one on the measured band, so this
estimates the required projection of $V$ itself.

For the lift, start with the actual finite lift on $A$,
followed by $\psi$ on $B$ shifted by an integer multiple
of $2\pi$ to match the preceding endpoint within $o(1)$.
Extend with increment $2\pi(n+D)$, so the second join also
has mismatch $o(1)$ by \eqref{eq:return-index}. Call the
result $\Psi$. Every sufficiently long interval inside
either piece has lift gain at least one radian, with a
uniform length threshold. For $B$ this follows from
\eqref{eq:splice-discrepancy}.
For $A$, convolve with a nonnegative Schwartz probability
kernel of bandwidth below $1/2$, obtained by squaring a
real bandlimited Schwartz function and normalizing. On an
interval of gain at most one all values lie in an arc of
length one. The convolution has modulus bounded below on
the interval with fixed end strips removed, by projection
onto the middle direction and small kernel tails. But the
convolution is that of $P_n$ and has bounded period $L^2$
norm, bounding the length of the interval.

Now $\Psi+\gamma$ has the required increment $2\pi k$.
Apply Lemma~\ref{lem:hall-repair} to replace it by its running
supremum. The exponentials differ by $o(1)$ in period $L^2$
since the exponential on real phases is Lipschitz. Composing
with $X^{-1}$ gives an admissible relaxed lift with the same
projection estimate up to $o(1)$.

Finally Parseval on the $k$-period and Section~\ref{sec:relax} give
\[
 \sqrt{k W_k(k)}\le (1+o(1))\sqrt{n W_n(n)}
                                  +C\delta+o(1).
\]
The only $C\delta$ cost is the boundary perturbation with
uniform constant. The thresholds and little-oh terms may
depend on $\delta$. Take the upper limit over all $k$,
recalling the lower-limit choice of $n$, then send $\delta$
to zero. The upper limit of $kW_k(k)$ is at most its lower
limit, proving the theorem.
\end{proof}

\section{Certified bounds for the Hall constant}\label{sec:two-bounds}
The real and complex problems already separate by
Theorem~\ref{thm:separation}. How close can we come to the
unrestricted constant? We first bound it from both sides, then
ask how much of the lower estimate comes from the winding.

\begin{theorem}[Hall bounds]\label{thm:two-bounds}
With the normalization of Theorem~\ref{thm:insertion},
\[
 0.93433<\frac{7680000000}{8219722374}
 \le C_{\rm H}<1.2531544669449999<\frac{81}{64}\le I.
\]
The lower estimate for $C_{\rm H}$ uses integer arithmetic.
The upper estimate uses interval arithmetic.
\end{theorem}

\subsection{Which products does the window measure?}\label{sec:hall-lower}
In Proposition~\ref{prop:phase-bound}, the coefficient at $k-s$
appears in every entry of $T$ on the anti-diagonal $i+j=s$.
We distinguish three amounts of information about this matrix.
Let $\Phi\in\ell^2(\mathbb N_0)$ be a unit vector with
$\Phi_0\ne0$ and $\sum j|\Phi_j|^2\le k/2$. Let $T$ be a
symmetric complex bilinear contraction on that space with
$T(\Phi,v)=\langle v,\Phi\rangle$ for all $v$, the inner product
being linear in the first variable. For a measurable unimodular
circle function $g$ minimize
\[
 kE=k\sum_{s=0}^{2k-1}|\widehat g(k-s)|^2
 \quad\text{subject to}\quad
 T(e_i,e_j)=\widehat g(k-i-j)\quad ((i,j)\in\mathcal D),
\]
where $e_j$ are the coordinate vectors. Write $R^\triangle_k(\sigma)$
for the infimum when $\mathcal D$ is the triangle
$i+j<2\lceil\sigma k\rceil$, $\sigma\ge1$, and $R_k(B)$ when
it is the square $0\le i,j<Bk$, $B\ge2$ an integer.
The full product condition takes all $i,j\ge0$. The phase factor
of a smooth traversal supplies such data on the entire quadrant.
Consequently
\[
 R^\triangle_k(1)\le R_k(B)\le k W_k(k).
\]
Here and below $R_k(B)$ is a scalar infimum, separate from the
stress function in the insertion proof.

\begin{proposition}[Weighted diagonal estimate]\label{prop:hall-split}
For $\gamma=7680000000/8219722374$ one has
\[
 R^\triangle_k(1)\ge\gamma-O(k^{-1}),\qquad
 R^\triangle_{7680l}(1)\ge\gamma\quad(l\ge1).
\]
\end{proposition}

The idea is to sum the prefix inequalities before applying
Cauchy--Schwarz. This leaves a single fourth power. Its diagonal
weights can be changed by subtracting a square, with a gain
precisely on the expensive diagonals. Appendix~\ref{app:hall-common}
proves the proposition. Taking the limit proves the lower half
of Theorem~\ref{thm:two-bounds}.

\subsection{Moving the jumps of a complex trial}
The upper estimate starts from a square wave with one turn
removed. First move a finite list of jumps and prescribe rational
functions of the index for the remaining displacements and phase
changes. Appendix~\ref{app:hall-tail} computes the limiting energy
and shows that the two values at the band edges detect a direction
of decrease. Appendix~\ref{sec:hall-stationary} proves that there
is a unique stationary staircase in a small ball of square-summable
changes, even when the two sides vary independently.
Theorem~\ref{thm:hall-stationary} gives the upper estimate in
Theorem~\ref{thm:two-bounds}. The stationary point is a local
minimum for this choice of plateaus. Its global optimality is open.

\section{How many cells must a square-wave trial change?}\label{sec:cell-minima}
Write $P$ for the orthogonal projection onto the line band $(-1,1)$,
and
\[
 \psi_0(t)=\pi\lfloor 2t+1/2\rfloor,\qquad
 v_0=\exp(i\psi_0)=\operatorname{sign}\cos(2\pi t)\quad\text{a.e.}
\]
For a background $v=\exp(i\psi)$ with nondecreasing real lift,
a compact defect means a nondecreasing lift $\Phi$ equal to $\psi$
on a left ray and $\psi-2\pi$ on a right ray. Its difference
is $h=\exp(i\Phi)-v$. Use right limits throughout.
Take $\psi=\psi_0$, $v=v_0$.
Let $E(h)=\|Ph\|_2^2$. Charge cell $I_j=[j,j+1)$ if
$m_j=\int_{I_j}|h|>0$. This counts changes of the map,
irrespective of extra full turns in its lift. Write $\mathcal E_M$
for the infimum of $E$ with at most $M$ charged cells,
$M\ge1$. There is no bound on their separation or on the
number of internal jumps.

Every such defect satisfies $C_{\rm H}\le E(h)$. Indeed place it
inside $(-L/2,L/2)$, $L=k+1/2$, and multiply the modified map
by $\exp(it/2)$ in the angular coordinate $t=2\pi x/L$.
The square lift gains $(2k+1)\pi$ in $x$ over length $L$,
the defect removes $2\pi$ and the multiplier restores $\pi$.
The lift extends with degree $k$, including any seam jump.
The background has only the unmeasured frequencies
$1/2+(2j+1)L$. Thus the measured coefficients are
$L^{-1}\widehat h((j-1/2)/L)$ and the bound follows by Riemann
sums and Theorem~\ref{thm:insertion}.
Keeping the lift zero throughout $[0,1)$ and subtracting one
turn thereafter gives $\|h\|_2^2=2$ and $E(h)<2$, since a nonzero
compactly supported function cannot be bandlimited.

\begin{theorem}[Cost of a fixed number of cells]\label{thm:cell-price}
For every $M\ge1$,
\[
 \mathcal E_M-\mathcal E_{M+1}\ge\frac{32}{75\pi^4 M^2},
 \qquad
 \mathcal E_M-C_{\rm H}\ge\frac{32}{75\pi^4 M}.
\]
\end{theorem}

\begin{proof}
Take any admissible $h$ with $E(h)<2$ and set
\[
 g=\Rea h,\qquad
 w(t)=-g(t)\cos(2\pi t)=\tfrac12|h(t)|^2|\cos(2\pi t)|,\qquad
 T=\int_{\R}w.
\]
The missing turn gives $T\ge 2/\pi$. Indeed take integers $A<B$
far out on the two clean rays. From $A$ to $B$ the lift increases
from $2\pi A$ to $2\pi(B-1)$. The total variation of $\cos\Phi$
is at most $4(B-A-1)$, since skipping an arc cannot increase its
variation. Integrating by parts against $\sin(2\pi t)/(2\pi)$ gives
\[
 \int_A^B\cos\Phi(t)\cos(2\pi t)\,dt\le 2(B-A-1)/\pi .
\]
Subtract this from $\int_A^B|\cos(2\pi t)|\,dt=2(B-A)/\pi$.

At any square jump $a=1/4+r/2$ in a clean cell the projection kernel gives
\[
 (-1)^r Pg(a)=-\frac1\pi\int_{\R}\frac{w(t)}{a-t}\,dt .
\]
We locate a large sample without bounding the diameter of the defect.
Let $J$ be the charged indices and put
$b_j=\int_{I_j}w>0$, $H(x)=\sum_{j\in J}b_j/(x-j)$.
For $\lambda>0$ the set $H>\lambda$ has length $T/\lambda$.
Indeed $H$ decreases between poles and crosses $\lambda$ once
to the right of each pole before the next pole or infinity.
Clearing denominators in $H=\lambda$ shows that the sum of these
roots exceeds the sum of the poles by $T/\lambda$.

If $0<\lambda<4T/(5M)$, some $x$ with $H(x)>\lambda$ lies outside
all $[j,j+5/4]$, $j\in J$. Take the last square jump $a\le x$.
It lies in a clean cell. For each charged cell either $a<j$ or
$a\ge j+5/4$, so $a-t$ and $x-j$ have equal signs for $t\in I_j$.
Since $a-t\le x-j$, integration gives $|Pg(a)|>\lambda/\pi$.

Thus
$\|Pg\|_2\le\sqrt2$ and Fourier inversion gives
$\|Pg\|_\infty\le2$, $\|(Pg)'\|_\infty\le4\pi/\sqrt3<8$.
Move this single jump by $s=|Pg(a)|/12\le1/6$ in the favorable
direction. The change of the map is $\pm2$ on an interval of
length $s$ within its cell. Any extra whole turns in the cell
can be placed at its boundary, preserving the lift outside.
The energy change is at most
\[
 -4s|Pg(a)|+16s^2+8s^2=-|Pg(a)|^2/6 .
\]
Here the derivative bound controls the cross term and the squared
projection of the change is at most twice its squared $L^1$ norm.
Let $\lambda$ increase to $4T/(5M)$ and use $T\ge2/\pi$.
The new defect uses at most $M+1$ cells. Taking an infimum
over the initial defects proves the first inequality. Sum it
from $M$ onwards, using $\mathcal E_j\ge C_{\rm H}$ and
$\sum_{j\ge M}j^{-2}\ge 1/M$, to prove the second.
\end{proof}

\begin{proposition}[Localization at fixed cell budget]\label{prop:cell-diameter}
Put $c=32/(75\pi^4)$. If an admissible defect charges at most
$M$ cells and $E(h)\le\mathcal E_M+c/(2M^2)$, it charges exactly
$M$ cells, all contained in $O(M^2\log^2(2M))$ consecutive cells.
The implied constant is absolute. Each $\mathcal E_M$ is attained.
\end{proposition}

\begin{proof}
On a clean stretch the offset $(\Phi-\psi_0)/(2\pi)$ is integer
valued by right continuity and cannot decrease, since the square
lift jumps by only $\pi$. The loss of one turn therefore requires
at least one charge. Theorem~\ref{thm:cell-price} forces exactly
$M$ charges. For the diameter estimate suppose $M\ge2$.

\paragraph{A bound for each piece.}
For the restriction $f$ of $h$ to any $L\ge1$ charged cells, extended
by zero, write $T_f=\frac12\int |f(t)|^2|\cos(2\pi t)|\,dt$.
The sample argument above uses only the sign identity for
$\Rea f$ and the support of $f$. With $\lambda=2T_f/(5L)$
the set where the corresponding $H$ exceeds $\lambda$ has length
$5L/2$. Removing the $L$ intervals of length $5/4$ leaves at least
$5L/4$. Each last square jump accounts for at most $1/2$ of this
length. Thus at least $5L/2$ distinct samples of $P\Rea f$ have
modulus greater than $\lambda/\pi$. Parseval on $(-1,1)$ gives
\[
 \sum_{r\in\mathbb Z}|P\Rea f(1/4+r/2)|^2
 =2\|P\Rea f\|_2^2\le2E(f),\qquad T_f\le C\sqrt{L E(f)} .
\]
On each cell the set $|\cos(2\pi t)|\le1/M$ has length $O(1/M)$,
and the integral of $1/|\cos(2\pi t)|$ on its complement is
$O(\log(2M))$. Since $|f|\le2$, Cauchy--Schwarz gives
\begin{equation}\label{eq:piece-mass}
 \|f\|_1\le C\big(L/M+\sqrt{L T_f\log(2M)}\big).
\end{equation}

\paragraph{The cost of cutting.}
Cut at a common continuity point of the lifts in any clean cell
between the first and last charges. The losses of the integer
offset to the left and right of the cut sum to one. The side
losing $q\ge1$ turns gives an admissible difference $a$ on its
own. Indeed, enclose that side between the cut and a point on
the corresponding exterior ray. Subtract the initial offset in
whole turns, use $\psi_0$ before the interval, and add $q-1$
turns at its right endpoint to join $\psi_0-2\pi$.
This only adds an upward jump. Write $f=h-a$ for the discarded
side, with $L$ charged cells. By telescoping Theorem~\ref{thm:cell-price},
\[
 G:=E(a)+E(f)-E(h)
 \ge E(f)+\frac{cL}{2M^2},\qquad G\le\|h\|_2^2\le4M .
\]
When $G<c/2$, we have $E(a)\le E(h)+G<2$, since
$\mathcal E_M\le\mathcal E_1-c$ and $\mathcal E_1<2$.
Starting with $a$, move a square jump in a fresh clean cell
$L$ times as in Theorem~\ref{thm:cell-price}. Each move increases
the budget by one and leaves the previous charged cells unchanged.
Thus the weighted integral never decreases, and taking
$\lambda=2T_a/(5M)$ at each step saves at least
$\lambda^2/(6\pi^2)$ in energy. The final budget is $M$, so
\[
 \frac{2L T_a^2}{75\pi^2 M^2}
 \le E(a)-\mathcal E_M\le G+c/(2M^2)\le2G .
\]

\paragraph{Summing the clean gaps.}
Group cuts by the side discarded and by $g\le G<2g$ for dyadic
$g$. There are $O(\log(2M))$ classes. In one nonempty class
$D$ the discarded pieces are nested. Take the largest such
piece $F$, with $L$ charges, and put $a=h-F$. If $g<c/4$, then
\[
 L\le 4gM^2/c,\qquad T_F\le C\sqrt{Lg},\qquad
 T_a\le CM\sqrt{g/L}.
\]
By \eqref{eq:piece-mass} and $L\le M$,
\[
 \|F\|_1\le C L^{3/4}g^{1/4}\sqrt{\log(2M)},\qquad
 \|h\|_1\le C M(g/L)^{1/4}\sqrt{\log(2M)} .
\]
Hence $\|F\|_1\|h\|_1\le C M^2g\log(2M)$, which also holds for
$g\ge c/4$ by $\|h\|_1\le2M$.
For each cut $G$ is minus twice the real cross term of the
two projected pieces. The projection kernel has modulus at most
$1/(\pi|u-v|)$, and the cuts separating $u$ from $v$ have total
length at most $|u-v|$. Integrating over $D$, with the discarded
variable restricted to the support of $F$, gives
\[
 g|D|\le\int_D G\,dx\le (2/\pi)\|F\|_1\|h\|_1 .
\]
Summing bounds the total length of intervening clean cells.
Adding the $M$ charged cells proves the diameter estimate.

Finally translate a minimizing sequence by integers so its
charged cells lie in a fixed window $[0,B)$ with integer $B$,
discarding finitely many terms. Normalize the lifts by the
corresponding whole turns. On the clean exterior rays the offset
cannot decrease, so the lifts inside the window lie between
$0$ and $2\pi(B-1)$. We may take the prescribed exterior lifts
right up to the window. Pass to a subsequence with the same
charged cells and use Helly selection inside. The limiting
monotone lift, taken with right limits, gives an admissible map
with at most $M$ charges. Dominated convergence gives $L^2$
convergence of the differences and hence convergence of $E$.
\end{proof}

\subsection{Moving several jumps at once}
\label{sec:joint-cells}

Keep the square-wave defect notation of
Theorem~\ref{thm:cell-price}. Let $M$ be the number of charged
cells and $b$ the number of their maximal consecutive runs. Set
$g=\Rea h$, $w=-g\cos(2\pi t)$, $T=\int w\ge2/\pi$ and denote by
$P$ projection onto the open line band $(-1,1)$.

\begin{theorem}\label{thm:joint-cells}
For the infima over at most $M$ charged cells,
\[
 \liminf_{M\to\infty}M(\mathcal E_M-C_{\rm H})
 \ge \frac{32}{3\pi^4}.
\]
Every compact square defect with energy at most $C_{\rm H}+10^{-6}$
charges more than $108000$ cells. If they form one consecutive run
it charges at least $162000$ cells.
\end{theorem}
\begin{proof}
Assume $E=\|Ph\|_2^2<2$ as the other case follows immediately
from the upper bound in Theorem~\ref{thm:two-bounds}.
For any $D\ge2M+b$ let $a$ run over the square jumps
$1/4+r/2$, $r\in\mathbb Z$, in uncharged cells, and put
$p_a=|Pg(a)|$. We claim that for $s>0$,
\begin{equation}\label{eq:joint-layer}
 \#\{a:p_a>s\}\ge\frac{4T}{\pi s}-D .
\end{equation}
Approximate $w(t)\,dt$ weakly by positive atomic measures
supported on the closed charged runs with the same total mass.
For each such measure $\nu$, the set where
$|\int (x-t)^{-1}d\nu(t)|>\lambda$ has length $2T/\lambda$
by the root sum calculation in Theorem~\ref{thm:cell-price}
and its reflection. Remove each charged run extended by a quarter
on both sides. The discarded length is at most $M+b/2$.

At positive values round down to the preceding square jump, and
at negative values round up to the next one. These jumps are
clean by the quarter extensions. The transform decreases in each
gap, so the modulus cannot decrease and the sign persists.
A jump receives points from only one side since the two signs
cannot round to the same jump. Thus each accounts for length at
most $1/2$. This gives at least $4T/\lambda-D$ samples above
$\lambda$ in modulus. All possible such samples lie within a
bounded distance of the support for fixed $\lambda>0$, and the
atomic transforms converge at every clean jump. Use the sample
identity in Theorem~\ref{thm:cell-price} and let
$\lambda\downarrow\pi s$ from above to get \eqref{eq:joint-layer}.

Put $c=8/(\pi^2D)$, $v_a=\min(p_a,c)$ and
$A^2=\sum_a v_a^2$. The full half-grid sample sum is
$2\|Pg\|_2^2\le4$ by Parseval. By layer integration,
\[
 A^2\ge\int_0^c 2s\left(\frac8{\pi^2 s}-D\right)\,ds
      =\frac{64}{\pi^4D}.
\]
Assume $D\ge 4$. For a finite set of clean jumps move each
by $s_a=v_a/4$ in the direction giving a favorable real change.
Intervals stay disjoint within their cells. The lift exists by
moving the two ordinary half turns in each affected cell as
prescribed, keeping any integer excess at its boundary.
Write $A_0^2$ for the partial sum. Replacing the intervals by
signed point masses at the original jumps gives a projected
change with squared norm $8\sum s_a^2=A_0^2/2$, by orthogonality
of $e^{-2\pi ia\xi}$ on $-1<\xi<1$. Its cross term in the energy
is $-4\sum s_a p_a\le-A_0^2$.

The error in band norm from this replacement is at most
\[
 2\sqrt2\|s\|_2\sum_{j\ge1}
        \frac{(2\pi\|s\|_\infty)^j}{(j+1)!}
 \le A_0\,r_D,\qquad
 r_D=\frac{\sqrt2}{\pi D}\exp\left(\frac4{\pi D}\right).
\]
Indeed expand the interval transforms in powers of $\xi$,
apply orthogonality to each coefficient sum before multiplying
by $\xi^j$, and use $|\xi|\le1$. The trial with actual intervals
has energy at least $C_{\rm H}$ by the compact comparison in
Section~\ref{sec:cell-minima}. The trial with point masses has
norm at most $\sqrt2$. Exhausting the finite sets therefore gives
\[
 E-C_{\rm H}\ge A^2(1/2-r_D^2)-2\sqrt2 A r_D .
\]
The right side increases for $A\ge8/(\pi^2\sqrt D)$ when $D$
is large. Using $D=3M$ for a budget of at most $M$ cells gives
the stated lower limit. If $2M+b\le324000$ we may take
$D=324000$. Then $r_D<1/600000$ and $A>142/100000$
using $3<\pi<22/7$ and $e^x\le1/(1-x)$ for $0\le x<1$.
Substitution gives a strict lower bound greater than $10^{-6}$,
which proves both cell counts.
\end{proof}

\subsection{The cost of keeping the original grid}\label{sec:hall-fixed-grid}

Translate the square wave by a quarter period to $v(x)=\operatorname{sgn}\sin(2\pi x)$
and take its lift to be $\pi j$ on $[j/2,(j+1)/2)$. A compact
defect has a nondecreasing lift which agrees with this lift on
the left and is lower by one turn on the right. Let $P$ denote
projection onto the open frequency band $(-1,1)$ and write
$J(f)=\|P(f-v)\|_2^2$.

\begin{proposition}\label{prop:hall-fixed-grid}
If the lift of a compact defect $f$ is constant on each
half-open interval $[j/2,(j+1)/2)$,
then, with $d=2\log 2$ and $e=d-\pi^2/6$,
\[
 J(f)\ge \frac{2d}{d^2-e^2}>1.49 .
\]
Every compact defect $g$ of energy at most $1.253155$ has
$\|f-g\|_1>0.07$ for every such $f$. In particular, if $g$ is
obtained by moving finitely many of the jumps of $f$ in order
and retaining the levels, the sum of absolute displacements
exceeds $0.035$.
\end{proposition}
\begin{proof}
Write the lift on the cells as $\pi j-a_j$. Thus $a_j$ starts
at $0$, ends at $2\pi$, and $a_{j+1}-a_j\le\pi$. Put
$h_j=(-1)^j(e^{-ia_j}-1)$ and $w(s)=(\sin(\pi s)/(\pi s))^2$
with $w(0)=1$. Integration on cells gives
\[
 2J(f)=\int_{-1/2}^{1/2} w(s)
              \left|\sum_j h_j e^{-2\pi i j s}\right|^2\,ds .
\]
The two consecutive coefficient functionals in this weighted
space have Gram matrix with diagonal $d=\int 1/w$ and
off-diagonal $e=\int\cos(2\pi s)/w$. Indeed integration by parts
in $\int_0^{\pi/2}x^2\csc^2 x\,dx$ gives
$-2\int_0^{\pi/2}\log\sin x\,dx=\pi\log2$, the last identity
following by reflection and the double-angle formula.
Subtracting the two entries gives $2\pi^2\int_{-1/2}^{1/2}s^2ds$.

Take the first crossing $a=a_j\le\pi\le b=a_{j+1}\le a+\pi$.
Let $c=\cos((b-a)/2)$ and $r=-\cos((a+b)/2)$, so $r\ge c\ge0$.
Then
\[
 S=|h_j|^2+|h_{j+1}|^2=4+4rc,\qquad
 T=-\Rea(h_j\overline{h_{j+1}})=2c(c+r)\le S-4 .
\]
Projection onto the two representing vectors and inversion of
their Gram matrix give
\[
 2J(f)\ge\frac{d S-2|e|T}{d^2-e^2}
         \ge\frac{4d}{d^2-e^2},
\]
since $e<0$ and $d>2|e|$. For the numerical comparison one may
use $3.141<\pi<3.142$ and $0.6931<\log 2<0.6932$, the latter
from the series $2\sum_{j\ge0}3^{-2j-1}/(2j+1)$.

Finally $\sqrt{J(f)}-\sqrt{J(g)}\le\|P(f-g)\|_2\le
\sqrt2\|f-g\|_1$. Each moved jump contributes at most twice
its absolute displacement to the last $L^1$ distance.
\end{proof}

\section{The sharp law for sublinear windows}\label{sec:sublinear}

Write $q=l+1$, $N=k+q$, $n=N+1$ and $\eta=q/n$.
For $w\in L^2[0,1]$ extend by zero and put
\[
 a_w(s)=\int w(t+s)\overline{w(t)}\,dt,\qquad
 S=\sup_{\|w\|_2=1}\int_0^1s^2|a_w(s)|^2\,ds,\qquad
 C_1=(4S)^{-1}.
\]
The constant function gives $S\ge1/30$, and Cauchy--Schwarz
gives finiteness. The constant $C_1$ governs the whole regime
where the number of negative indices grows sublinearly.

\begin{theorem}[Sharp sublinear asymptotics]\label{thm:sublinear}
Uniformly for $1\le q\le k$ as $\eta\to0$,
\[
                 \frac{n^3}{q^2}W_k(q)=C_1+O(\eta).
\]
\end{theorem}

In particular $k^3\delta_k\to C_1$. Taking $q=1$ in
Proposition~\ref{prop:phase-bound}, the sum in the denominator
is asymptotic to $\sqrt2\,k^{3/2}/3$. Consequently
\[
              9/2\le C_1\le15/2,\qquad 1/30\le S\le1/18 .
\]

We give a proof including the discrete comparison, since a
pointwise Taylor estimate for a fixed winding need not be
uniform when $q$ grows. Throughout this section put $F=z^q f$,
$z=e^{it}$ and $A_r=\widehat F(r)$. The measured indices of
$F$ are exactly $1,\ldots,n-1$.

\subsection{Two finite tools}

The first assertion below is the singular case of the Vandermonde
decomposition of positive semidefinite Toeplitz matrices
\cite[Theorem~1]{yangxie2018}. See also Carath\'eodory's geometric
description of the boundary of the trigonometric moment body
\cite[pp.~203--204 and 210, \S\S12--13 and 17--18]{caratheodory1911}
and the Poisson kernel representation of Carath\'eodory and Fej\'er
\cite[p.~222, Satz~VI]{caratheodoryfejer1911}.

\begin{lemma}[Toeplitz moments and a phase bound]\label{lem:window-gram}
A singular positive semidefinite Toeplitz matrix $(t_{i-j})_{0\le i,j<n}$
with $t_0=1$ has a unique representing probability $\mu$ with
$\widehat\mu(r)=t_r$ for $|r|<n$. Its support size equals the rank.
For a real periodic mean-zero phase $\psi$ with $d\psi\ge-dt$,
\[
 (1-\pi/8)\|\psi\|_\infty\le 32/n+
                         2\sum_{r=1}^{n-1}|\widehat\psi(r)|.
\]
\end{lemma}
\begin{proof}
Realize the matrix as a Gram matrix in dimension equal to its
rank. The shift of the first $n-1$ vectors to the last $n-1$
preserves all inner products and extends to a unitary.
Its spectral decomposition on the first vector gives the
probability on at most the rank many points, choosing the sign
of the angles to give $t_r$. Fewer points would lower the rank.
The polynomial of any nonzero kernel vector has squared modulus
of integral zero for every representing probability. Its at
most $n-1$ circle zeros therefore contain every possible support,
and Vandermonde inversion fixes the masses.
For the phase use the Fej\'er kernel $n^{-1}|\sum_{j<n}z^j|^2$
with $0\le j<n$, of normalized mass one. Its mass outside
$|t|\le16/n$ is at most $\pi/16$ by $|\sin(t/2)|\ge|t|/\pi$
on $[-\pi,\pi]$. A near positive maximum persists up to a
loss $32/n$ on the following interval of length $32/n$, and
a near negative minimum on the preceding interval. Test the
convolution at the corresponding midpoint and use the Fourier
bound on its supremum.
\end{proof}

\begin{lemma}[Pressure identity]\label{lem:window-pressure}
Let $f$ be a staircase with jump fractions $0<d_j<1$ summing
to $k$ at $\zeta_j$. Normalize the analytic product
$P=c\prod_j(1-z/\zeta_j)^{d_j}$ to have unit Hardy norm and
$FP=z^N\bar P$ on the circle. Put
\[
 D_F(t)=\int\frac{|F(e^{it})-F(e^{is})|^2}{|e^{it}-e^{is}|^2}\,dm(s),
 \qquad \Pi=\int |P|^2D_F\,dm .
\]
Let $T$ compress multiplication by
$\sum_{r=1}^N (rA_r/q)z^r$ to the first $n$ coefficients,
acting by zero elsewhere. With inner product linear in the first
argument,
\begin{equation}\label{eq:window-pressure}
 1+\Pi/q=2\Re\langle TP,FP\rangle
         =2\Re\sum_{r=1}^N (rA_r/q)(P^2)_{N-r}.
\end{equation}
\end{lemma}
\begin{proof}
Choose analytic logarithms with $\log(1-z/\zeta_j)=0$ at $z=0$. Each unpowered
factor has argument $\big(((t-\arg\zeta_j)\bmod 2\pi)-\pi\big)/2$ on the
boundary. Thus $z^N\bar P/P$ has speed $q$ and the required
jumps, fixing the phase of $c$ up to sign.

For the harmonic extension $Y$ of $F$, put
$H=z\partial_z Y=\sum_{r>0} r A_r z^r$. On open plateaus of $f$,
$2H=\partial_{\rm rad}Y-i\partial_t F=\partial_{\rm rad}Y+qF$.
Differentiation of the Poisson kernel gives
$\Re(\bar F\partial_{\rm rad}Y)=D_F$ there. Multiply by $|P|^2$
and integrate, using $|P|^2\bar F=z^{-N}P^2$.
To justify extraction of coefficient $N$, write
\[
 H(z)=\frac{1}{2\pi i}\int \frac{z}{\zeta-z}\,dF(\zeta).
\]
Atoms give simple poles. On arcs $F$ is a constant times $\zeta^q$,
so arc terms have at worst logarithmic singularities by polynomial
division. The radial bound for $P^2H$ near $\zeta_j$ is
$O_f(1+|z-\zeta_j|^{2d_j-1})$, with an integrable majorant.
Finally $FP$ has no frequencies above $N$, giving the compressed
pairing.
\end{proof}

\subsection{The discrete maximum}

For vectors of length $n$ use zero extension,
$c_r(v)=\sum_j v_{j+r}\bar v_j$, and put
\[
 S_n=\max_{\|v\|_2=1}n^{-3}\sum_{r=1}^{n-1} r^2 |c_r(v)|^2 .
\]
Identify vectors with step functions of values $\sqrt n\,v_j$
on the cells $[j/n,(j+1)/n)$. We show $S_n=S+O(1/n)$ and
record the compactness needed below.

Cell averages of any fixed profile give $\liminf S_n\ge S$
by uniform convergence of correlations. On a subsequence
with $S_n\to L$, take unit vectors within $o(1)$ of the maximum.
Modulate them by $v_j\mapsto e^{ij\theta}v_j$ to maximize the
absolute mean of the steps. This stays bounded below since the
objective is at most
$n^{-1}\int|\sum v_jz^j|^4\,dm\le n^{-1}\|\sum v_jz^j\|_\infty^2$.
Extract a nonzero weak limit $w$ and subtract its cell averages.
The mixed correlations tend uniformly to zero by compactness
of translates of $w$ in $L^2(\R)$. The cross term between the
two remaining correlations tends to zero as well. Indeed it is
a quadratic form of the weakly null remainder whose step kernel
converges in $L^2$ to the triangular kernel
$\mathbf1_{x>y}(x-y)^2\overline{a_w(x-y)}$, up to transposition.
Consequently
\[
 L\le S\|w\|_2^4+L(1-\|w\|_2^2)^2.
\]
Thus $L=S$, $\|w\|_2=1$ and convergence is strong.

We may take $w$ positive after a further modulation and constant
phase. Indeed $|w|$ also maximizes by the triangle inequality.
Writing $u=|w|$, the Euler equation is $Ku=u$ for the kernel
\[
           K(x,y)=|x-y|^2 a_u(|x-y|)/(2S).
\]
It gives continuity and strict positivity, since positivity
propagates through short nonzero lags. The top eigenvalue one
is simple by the identity
\[
 \langle (I-K)h,h\rangle=
 \tfrac12\iint K(x,y)u(x)u(y)|h(x)/u(x)-h(y)/u(y)|^2\,dx\,dy .
\]
Equality of the correlation moduli forces the phase of $w(t+s)$
divided by that of $w(t)$ to depend only on $s$ almost everywhere.
This ratio is $a_w(s)/a_u(s)$, continuous for $|s|<1$.
Using triples gives the local multiplicative equation and hence
an exponential $e^{i\tau s}$, first near zero by a continuous
argument and then throughout by subdivision. Sampling the
inverse modulation removes it.

For an exact nonnegative maximizing vector $v$, available by
the modulus inequality, define $M_0$ with zero diagonal and
symmetric Toeplitz lags $m_r=r^2c_r(v)/(2n^3 S_n)$, $r>0$.
Then $\|M_0\|\le1$ by Cauchy--Schwarz and $M_0v=v$.
The unmodulated steps converge on extraction to a positive
maximizer by the preceding proof, since nonnegative vectors
already maximize their absolute mean. The matrices converge
in step kernel norm to $K$ by uniform correlation convergence,
so there is a uniform top gap. Reversal gives $v_j=v_{n-1-j}$.
The eigenvector equation gives $\sqrt n\,v_j=u(j/n)+o(1)$
uniformly by row convergence, in particular $v_0\gtrsim n^{-1/2}$.
We also have
\begin{equation}\label{eq:window-differences}
                  \sum_{j=0}^{n-2}|v_{j+1}-v_j|^2=O(n^{-2}).
\end{equation}
Indeed put $d_j=v_{j+1}-v_j$, $d_{n-1}=0$. On the first $n-1$
rows of $(I-M_0)d$, differencing the eigenvector equation leaves
two shifted columns times end entries, of combined norm $O(1/n)$.
The last row costs $O(n^{-1/2})\|d\|_2$ by the row bound.
The gap gives the same estimate for the component perpendicular
to $v$. Since $d$ has mean zero and the steps of $v$ have mean
bounded below, absorption proves \eqref{eq:window-differences}.

Thus the steps are bounded in supremum and total variation.
Their autocorrelations are uniformly Lipschitz by translation
in $L^1$, giving $S_n\le S+O(1/n)$ by quadrature. A limiting
maximizer inherits the two bounds by lower semicontinuity.
Its cell averages have $L^1$ error $O(1/n)$, so their squared
norm and every correlation have errors $O(1/n)$ by boundedness.
Testing the normalized averages gives $S_n\ge S-O(1/n)$.
The subsequence arguments give uniform bounds, since any
sequence violating them has such a further subsequence.

\subsection{The nonlinear trial}

\begin{proof}[Proof of Theorem~\ref{thm:sublinear}, upper bound]
Use $v,M_0$ just constructed. Lemma~\ref{lem:window-gram}
represents $I-M_0$ by a probability on exactly $n-1$ nodes.
Write $x_j$ for their positions in the scaled period
$x=nt/(2\pi)$ of length $n$, $\rho_j$ for the masses and
$b_j=n\rho_j$. We claim
\begin{equation}\label{eq:window-nodes}
 b_j\asymp1,\qquad
 \sum_j\big((b_j-1)^2+\operatorname{dist}(x_j,\mathbb Z)^2\big)\le C .
\end{equation}
Indeed factor $I-M_0=HH^*$ with columns
$\sqrt{\rho_j}(e^{-2\pi i l x_j/n})_{0\le l<n}$.
The eigenvalues of $H^*H$ are bounded above and away from zero,
and $\|H^*H-I\|_{\rm HS}^2\le\|M_0\|_{\rm HS}^2=O(1)$.
This gives the mass bounds on the diagonal. Also the nodes
have fixed minimum separation since nearby normalized columns
differ by $O(|x_i-x_j|)$ while the least singular value stays
positive. At each node $z=e^{2\pi i x_j/n}$ the polynomial
of $v$ vanishes. Multiplying it by $1-z$ gives
\[
 v_0(z^n-1)=\sum_{l=1}^{n-1}(v_l-v_{l-1})z^l .
\]
Integrate the squared modulus against the probability and use
the norm bound on $I-M_0$, \eqref{eq:window-differences} and
$v_0\gtrsim n^{-1/2}$ to prove \eqref{eq:window-nodes}.

Take the mean-zero phase $\psi$ with $d\psi=2\pi d\mu-dt$
in angular coordinates. Since $ir\widehat\psi(r)=-m_r$ for
$1\le r<n$ and $\sum|m_r/r|^2=O(n^{-3})$,
Lemma~\ref{lem:window-gram} bounds $p(x)=n\psi(2\pi x/n)$
uniformly. Compare with $p_0(x)=2\pi(\lfloor x\rfloor+1/2-x)$.
Move each jump of $p$ to its nearest integer, keeping the slope
and changing the value only on the displaced strip. The result
is $p_0+h$, with $h$ constant on each integer interval.
We show $\|h\|_{L^2(dx)}=O(1)$ with unnormalized measure.

The projection of $p-p_0$ onto $|r|\le n/2$ has this bound
by the low coefficients just computed. Moving the jumps costs
$O(1)$ after projection. Indeed the strip areas in absolute
value, summed per unit interval, have bounded squared sum by
separation and \eqref{eq:window-nodes}. For any test polynomial
$G$ in the projected band the squared sum of its suprema on
unit intervals is bounded by $C\int(|G|^2+|G'|^2)\,dx
\le C'\|G\|_2^2$. Apply duality. Finally the Fourier coefficients
of $h$ on these indices are the normalized discrete Fourier
coefficients of its levels times
$e^{-\pi ir/n}\sin(\pi r/n)/(\pi r/n)$, interpreted by continuity.
The factor has modulus at least $2/\pi$ and all residues occur.
Discrete Parseval proves the assertion.

Put $R(t)=e^{-i\eta t}-1+i(\sin(\pi\eta)/\pi)t$. It satisfies
$R(\pi)=R(-\pi)$ and $|R'|\le C\eta^2$ on the bounded range.
Then
\[
                \|R(p)-R(p_0)\|_{L^2(dx)}\le C\eta^2 .
\]
Off the strips use the level bound. Discard the bounded number
of cells adjacent to displacements exceeding a small fixed
fraction of the minimum separation, at this same cost.
On each remaining strip the two arguments are within
$C(|h|+|b_j-1|+\operatorname{dist}(x_j,\mathbb Z))$ of opposite
endpoints $\pm\pi$, since the actual level differs from the
moved one by $\pm2\pi b_j$ towards the other endpoint.
Use \eqref{eq:window-nodes} and the level bound again.

Take $f=\exp(-iq(t+\psi))$. For small $\eta$ the forward
fractions $1-q\rho_j$ lie in $(0,1)$ and sum to $k$.
Since $R(p_0)$ has period one in $x$, it misses the measured
modes of $F$. Thus
\[
 (A_r/q)_{1\le r<n}
   =\frac{\sin(\pi\eta)}{\pi\eta}(m_r/r)_{1\le r<n}
                          +O_{\ell^2}(\eta n^{-3/2}).
\]
Now $n^3\sum(m_r/r)^2=1/(4S_n)$. This gives the upper bound
by fixed-degree approximation in Section~\ref{sec:relax}.
\end{proof}

\subsection{Localizing the pressure}

\begin{proof}[Proof of Theorem~\ref{thm:sublinear}, lower bound]
It suffices by Section~\ref{sec:relax} to use the staircases
of Lemma~\ref{lem:window-pressure}, choosing errors separately
at each degree. Take a sequence with
$\mathcal A=n^3\sum_{r=1}^N |A_r/q|^2\le C_1+O(\eta)$ and
$\eta\to0$. Write $p=\Pi/q$. All row and column norms of $T$
are $O(n^{-1/2})$, and
\[
 1+p=2\Re\langle TP,FP\rangle,\qquad
 2|\langle Tx,x\rangle|\le2\sqrt{\mathcal A S_n}\|x\|_2^2
\]
by Cauchy--Schwarz on the correlations. Thus $p=O(1)$.
We first connect the two pairings without assuming that $F$
is near a constant on the full circle.

Put $m=\lfloor\sqrt{nq}\rfloor$,
$H_y(z)=m^{-1/2}\sum_{j=0}^{m-1}z^j e^{-ijy}$,
$K_m=|H_0|^2$ and let $\mathbf E$ denote normalized integration
in $y$. Then
\begin{equation}\label{eq:window-average}
 1+p=2\Re\,\mathbf E\,
 \overline{F(e^{iy})}\langle T(H_yP),H_yP\rangle+o(1).
\end{equation}
Indeed $\|(F-K_m*F)P\|_2^2\le4\Pi/m=o(1)$ by Jensen and
$|1-z|^2K_m(z)\le4/m$. Replacing $F$ by this convolution gives
the stated average with $H_y(TP)$ in the first slot. Commuting
$H_y$ past $T$ costs $O(\sqrt{m/n})$ in root mean square by
orthogonality of the $y$ modes. For each shift $z^j$ the
commutator is supported in the $j$ output rows beyond the
block since the lags are positive, with Hilbert--Schmidt norm
$O(\sqrt{j/n})$ by the row bound. Use
$\mathbf E\|H_yP\|_2^2=1$ to conclude.

Thus $1+p\le2\sqrt{\mathcal A S_n}+o(1)$, giving $p\to0$ and
$\mathcal A\to C_1$. Also there exist unit vectors $x$ in the
block with $2|\langle Tx,x\rangle|\to1$. They nearly maximize
$S_n$. On extraction rotate the argument of both $P,F$ and
modulate $x$ accordingly so that its steps tend to a positive
maximizer $u$ up to constant phase. Rotate the target so
$\langle Tx,x\rangle$ is positive, updating $T$.
These rotations preserve the integral pairing.
Equality to leading order in Cauchy--Schwarz gives
\[
 n^3\sum_{r=1}^{n-1}
 \left|A_r/q-\frac{r\,a_u(r/n)}{2 n^3 S}\right|^2=o(1)
\]
by uniform convergence of the correlations. Hence $T$ converges
in step kernel norm to the strictly lower triangular half of $K$.

In particular any unit vectors $h$ with
$2|\langle Th,h\rangle|\to1$ tend in steps to $u$ up to phase,
and their coefficient tails outside the block tend to zero.
Indeed take a weak step limit on the block. Compactness preserves
the triangular pairing, forcing norm one and modulus $u$ by
simplicity of the top eigenvalue of $K$. Equality in the triangle
inequality forces the phase ratio to be constant for almost every
ordered pair. Using triples forces that constant to be one.
For the normalized samples $u_n$ of $u$,
\eqref{eq:window-average} therefore implies
$\mathbf E|\langle H_yP,u_n\rangle|^2\to1$. To see this,
normalized vectors with absolute scalar product at most
$1-\epsilon$ lose a fixed amount in the triangular bound, so
their share of the squared norm in the average tends to zero.
The last average equals
$m^{-1}\sum_{j<m}|\langle z^jP,u_n\rangle|^2$.
Shifting $u_n$ by $o(n)$ indices costs $o(1)$ uniformly by
continuity of translation for its limiting step profile.
Thus $\|P-u_n\|_2\to0$ after phase choice.

For a polynomial or Hardy function $h$ put
$h_{[n]}(x)=h(e^{2\pi ix/n})/\sqrt n$ on $[-n/2,n/2)$,
zero elsewhere. Then $P_{[n]}$ converges strongly in $L^2(\R)$
to $\int_0^1 u(s)e^{2\pi ixs}\,ds$. For $u_n$ this follows
from local Riemann convergence and equality of limiting norms
by Plancherel, and the rest costs $o(1)$.
Choose $|t_0|\le2\pi/n$ with $D_F(t_0)\le C\Pi$ by positive
limiting mass. Writing $\lambda=F(e^{it_0})$ we have
\begin{equation}\label{eq:window-anchor}
 \int_{-n/2}^{n/2}
 \frac{|F(e^{2\pi ix/n})-\lambda|^2}{1+x^2}\,dx
                 \le C\Pi/n=C\eta p .
\end{equation}
This follows directly by bounding the chord in $D_F(t_0)$.
Consequently $\|(F-\lambda)P\|_2=o(1)$ by concentration.
Since $2\langle TP,P\rangle=1+o(1)$, the pressure identity
forces $\lambda\to1$. Rotate by its inverse, preserving all
limits and giving \eqref{eq:window-anchor} with $\lambda=1$.

Let $a$ be a unit top eigenvector of $T+T^*$ and
$P=\gamma a+e$, $e\perp a$. Kernel convergence gives a
uniform top gap and alignment of $a$ with $u_n$.
The difference proof of \eqref{eq:window-differences} applies
unchanged except that the scalar product of the difference
vector with the unit constant vector is now $O(1/n)$ by
telescoping and the row bound. Thus $a$ has total variation
$O(n^{-1/2})$ including endpoints. So does $Ta$ by convolution
with its bounded $\ell^1$ lag norm and the row bounds at the
ends. Summation by parts gives
$|a_{[n]}|+|(Ta)_{[n]}|\le C/(1+|x|)$.
By \eqref{eq:window-anchor},
\[
      \|(F-1)a\|_2+\|(F-1)Ta\|_2\le C\sqrt{\eta p}.
\]
Moreover $\|(F-1)T\|=o(1)$ in operator norm. Otherwise take
unit inputs violating this. Their outputs have strongly
convergent steps on extraction by compact kernel convergence.
As for $P$ this gives strong convergence in the scaled spatial
coordinate, where $F\to1$ locally in measure and $|F|\le1$.

In the pressure pairing replace $F$ by one. Terms involving
$a$ cost $O(\sqrt{\eta p})$ by the two norm bounds, and the
pure $e$ term costs $o(1)\|e\|_2^2$, absorbed by the eigenvalue
gap. The top eigenvalue is at most $2\sqrt{\mathcal A S_n}$,
so $1+p\le 2\sqrt{\mathcal A S_n}+C\sqrt{\eta p}$.
Absorption gives $\mathcal A\ge 1/(4S_n)-O(\eta)$.
Applying the argument to any sequence violating a uniform bound
proves the theorem.
\end{proof}

The trial and the pressure inequality thus select the same
maximum $S_n$. The quadrature error $O(1/n)$ is absorbed by
$O(q/n)$ even for $q=1$. This uniformity will allow the limit
at a positive ratio to be continued down to zero.

\section{Proportional windows}\label{sec:hall-proportion}

We first prove convergence for $q=\lfloor\alpha k\rfloor$
by adapting the insertion of Section~\ref{sec:insertion}.
The two edges now move at different speeds. This changes both
the proof of decay of the projection and the phase that must
be recorded at a return. A comparison of windows of equal length
then gives continuity and convergence for every $q/k\to\alpha$.

\begin{theorem}[Limit at a prescribed ratio]\label{thm:hall-proportion}
There is a nondecreasing function $C:(0,1]\to(0,\infty)$
with $C(1)=C_{\rm H}$, Lipschitz on each $[a,1]$ for $0<a<1$.
For $0<\alpha\le1$, along every sequence of integer pairs
$k\to\infty$, $1\le q\le k$ with $q/k\to\alpha$,
\[
                 k W_k(q)\longrightarrow C(\alpha).
\]
In particular $k W_k(q)=C(q/k)+o(1)$ uniformly for $a\le q/k\le1$.
Moreover
\[
  \frac{9\alpha^2}{2(1+\alpha)^3}
  \le C(\alpha)\le\frac4{1+\alpha}
       \sin^2\!\left(\frac{\pi\alpha}{1+\alpha}\right).
\]
\end{theorem}

\subsection{Profiles and a test at a single jump}

Fix $0<\alpha\le1$ and take $q/k\to\alpha$ as $k\to\infty$. Write
$F_k=e^{i\phi_k}$ for an exact relaxed minimizer in the
coordinates of Section~\ref{sec:hall-profile}, $P_k$ for its
projection onto indices $1-q,\ldots,k$ and $R_k$ for the
scaled stress. Thus $\int_0^k|P_k|^2=kW_k(q)$.
All period norms below use unnormalized Lebesgue measure.
We write $e(z)=\exp(2\pi iz)$.

In the proof of Lemma~\ref{lem:hall-mass} the symmetric band
allowed a count of the zeros forced by the plateaus. For unequal
edges we instead divide out selected zeros to isolate one jump.

\begin{lemma}[A test at one jump]\label{lem:proportion-jump}
Suppose $v$ is unimodular, has distributional Fourier gap
$(-\alpha,1)$, is constant between locally finite genuine jumps,
and every jump lies at a zero of a nonzero entire function $w$
of polynomial growth on the line with Fourier support in
$[-\alpha,1]$. Assume also that each maximal plateau contains
an interior zero of $w$. These conditions are incompatible.
\end{lemma}
\begin{proof}
All plateaus have uniformly bounded length. Convolution
with a nonnegative Schwartz probability kernel supported in
frequency inside $(-\alpha,\alpha)$ vanishes. A plateau with
more than half of the kernel mass viewed from its midpoint would
contradict this. The same test excludes constant rays.
Such a kernel is obtained by normalizing the squared modulus of
the inverse transform of a smooth bump supported in
$(-\alpha/3,\alpha/3)$.

The number of jumps in $[-R,R]$ is $O(1+R)$ by Jensen applied
about a nonzero value of $w$ with radius twice the required one.
The exponential type bound needed here follows by smooth Fourier
reproduction with a slightly larger frequency interval.
Choose one jump $x_0$, let $m$ be its zero multiplicity, and
divide $w(z)$ by $(z-x_0)^m$ and by enough additional factors
$z-t_j$ at distinct interior plateau zeros to give a function $p$
decaying as $O((1+|x|)^{-3})$ on the line. Division preserves
the Fourier support. Indeed for any one division the transform of
the quotient solves
$-(2\pi i)^{-1}\widehat p'-t_j\widehat p=\widehat{(x-t_j)p}$
in distributions. On either exterior ray its homogeneous solution
is a constant times $e(-t_j s)$. The constant vanishes by testing
against a translated smooth frequency bump around $s\to\pm\infty$,
since the quotient times the inverse transform of the bump is
integrable and its Fourier transform vanishes at infinity.

Now $p$ vanishes at all jumps except $x_0$, where it is nonzero.
For $1/2<r<1$, $p(rx)$ has spectrum strictly inside the gap.
Multiply by a Schwartz cutoff tending to one with bandwidth
tending to zero, small enough to stay inside the gap. These
are Schwartz tests by smooth Fourier reproduction. Pair their
conjugates with $dv$ and pass first to the cutoff limit and
then to $r\uparrow1$. The jump count and the uniform cubic decay
justify both passages by dominated convergence. Thus
$\int\bar p\,dv=0$, contradicting the single surviving jump.
\end{proof}

\begin{lemma}[Profiles for unequal edges]\label{lem:proportion-profile}
The projections satisfy $\int_0^k|P_k|=O(1)$. After centering
at a maximum of $|P_k|$ and passing to a subsequence,
$P_k\to W$ locally uniformly on the complex plane and
$F_k\to F=e^{i\phi}$ locally in $L^1$, with $\phi$ nondecreasing.
Here $W$ is a nonzero entire function in $L^1(\R)\cap L^2(\R)$
on the line, $\widehat W$ is supported on $[-\alpha,1]$,
and $G=F-W$ has Fourier gap $(-\alpha,1)$.
\end{lemma}
\begin{proof}
Put $l=q-1$. Lemma~\ref{lem:hall-stationary} applies since
$W_k(q)=O(1/k)$ by Theorem~\ref{thm:long-bounds}.
The argument speed is bounded below by $(k-l)/2>0$ in the
angular coordinate. The same compression and Cauchy--Schwarz
bounds as in Lemma~\ref{lem:hall-profile} give
\[
 \frac{l}{2(k+l)}\le\|P_k\|_\infty
 \le\sqrt{(k+l+1)W_k(q)}=O(1).
\]
Thus centering at a maximum of $|P_k|$, taking a weak limit of
the step densities and applying the crossing bound gives a
nonzero entire limit $W$ and a limiting map $F$ with nondecreasing
lift. Here $\widehat W$ is supported on $[-\alpha,1]$.
For every Schwartz function $h$ with Fourier support compactly contained in
$(-\alpha,1)$, the periodic extensions satisfy
\[
 \int_\R(F_k-P_k)\overline h\,dx=0
 \quad\text{for all sufficiently large }k,
 \qquad \int_\R(F-W)\overline h\,dx=0 .
\]
Indeed only frequencies $j/k$ in the measured window meet
$\operatorname{supp}\widehat h$, and the second identity follows
by local convergence and uniform boundedness.

The positive and negative tails in $R_k$ have lengths $k$ and
$l$ in mode indices. The stress and variation identities in
Lemma~\ref{lem:hall-profile} hold by extending the step
densities by zero. In particular
\[
 M_k=(|P_k|^2+R_k)\,dx+|P_k|\,d|dF_k|,\qquad
 \int_{\rm period}dM_k=O(1).
\]
Both tail integrals still run up to one.
The crossing argument applies at
any translated center with a nonzero entire limit of positively
rescaled projections. It gives local compactness of the lifts
after removing integer turns. In each such limit the chord
identity $dv=i(w/|w|)\,d|dv|$ holds away from the real zeros
of the limiting rescaled projection $w$. Here $v$ denotes the
corresponding limit of the unimodular maps.

It remains to control the period $L^1$ norm.
We obtain \eqref{eq:local-mass} with the same
$K=(1+x^2)^{-2}$. Otherwise the normalization in
Section~\ref{sec:hall-count} gives $w_k=P_k/a_k$, $a_k=|P_k(0)|$,
after translation, with $\int K|w_k|\le1/\epsilon$ and
$\int K\,dM_k=o(a_k)$. Smooth reproduction gives a locally uniform
entire limit $w$ with $|w(0)|=1$, polynomial growth on the real
line and spectrum in $[-\alpha,1]$. For the support statement
the weighted bound gives distributional convergence against
Schwartz tests. Also $P_k\to0$, $R_k/a_k\to0$ locally uniformly
by the same reproduction and positivity. The limiting map $v$
has gap $(-\alpha,1)$ by the periodic open-band identity.
On compact intervals away from real zeros of $w$, the weighted
variation estimate forces $v$ to be constant. Consequently every
genuine jump lies at a real zero. Each plateau $I$ of value $u$
is bounded by the kernel test above. The finite maps have jumps
approaching both endpoints by local convergence. Sum the plateau
variation identities between these jumps and divide by $a_k$
to get $\int_I\Im(\bar u w)=0$.
The zero stress gives $\Re(\bar w\partial_yY_v)=0$ on $I$ for
the Poisson extension $Y_v$, while
$\Re(\bar u\partial_yY_v)<0$ there by nonconstancy.
Thus an interior point with $\Im(\bar u w)=0$ must be a zero
of $w$. Lemma~\ref{lem:proportion-jump} gives a contradiction.
Integrate \eqref{eq:local-mass} with $\epsilon\|K\|_1<1/2$.
This proves $\int_{\rm period}|P_k|=O(1)$ and $W\in L^1$.
\end{proof}

\subsection{Quadratic decay from the two edge identities}

Write $H_b$ for the positive-frequency part continued to the
upper half-plane and $U_b=H_b'/(2\pi i)$, as in
Section~\ref{sec:hall-identities}. For the gapped input $G=F-W$
put
\[
 E=e(z)W^\#,\quad D=e(\alpha z)W,\quad
 A=e(-z)H_G,\quad B=e(-\alpha z)H_{\bar G}.
\]
For the finite data use $P_k,G_k=F_k-P_k$ in place of
$W,G$ and $q/k$ in place of $\alpha$ in $D,B$.
The measured spectrum lies in $[(1-q)/k,1]$, and the omitted
positive frequencies for $G_k,\bar G_k$ begin at $1+1/k,q/k$.
Thus the frequencies of $E_k,A_k,D_k,B_k$ are bounded below by
$0,1/k,1/k,0$, respectively. Both products $E_kA_k,D_kB_k$
have strictly positive frequencies. The bounds on $A,B$ for
$y\ge1$ and their derivatives $O(1/y)$ for $y\ge2$ follow by
the same smooth cutoff argument as in
Section~\ref{sec:hall-identities}, now using a transition
width less than $\alpha/4$ at the second edge.

As in Section~\ref{sec:hall-identities}, define $L_k$ by
$L_k'=\Im(\overline{P_k}F_k)$ on each plateau and $L_k=0$
at its left endpoint. Phase variation gives zero terminal
value and $L_k\ge0$. The plateau lengths are uniformly bounded
by the probability kernel test of Lemma~\ref{lem:proportion-jump}.
A long constant interval would force the convolution of $P_k$
to stay bounded away from zero on an interval of unbounded length,
violating its period norm bound. Hence
$L_k(x)\le\int_{x-C}^{x+C}|P_k|$ and the period integral is
bounded by Lemma~\ref{lem:proportion-profile}.
Take a locally uniform limit $L$ after extraction. Then
\begin{equation}\label{eq:proportion-primitive}
 L'=\Im(\overline W F),\qquad 0\le L(x)\le\int_{x-C}^{x+C}|W(t)|\,dt .
\end{equation}
In particular $L$ is integrable. These conditions determine it
uniquely since two integrable primitives agree.

The unchanged products in the finite stress and primitive
identities of Section~\ref{sec:hall-identities} therefore give
\begin{align}
 EA-DB&=i(\mathcal P L)',\label{eq:proportion-L}\\
 E(A+A'/(2\pi i))+D(\alpha B+B'/(2\pi i))
   &=\frac{i}{4\pi}(\mathcal P |W|^2)'.\label{eq:proportion-S}
\end{align}
Here $\mathcal P h=(\pi i)^{-1}\int h(t)/(t-z)\,dt$.
Indeed the second product before demodulation is $W U_{\bar G}$,
accounting for the factor $\alpha$. The real-part multiplier
$-|s-t|/2$ in the stress calculation is independent of the two
cutoffs. Bounded mass per period again justifies passage with
the differentiated Cauchy kernels.

We use both identities to control a positive measure in any
limit that would violate quadratic decay. Its total mass is
first shown finite and then zero.

\begin{lemma}[Quadratic decay for unequal edges]\label{lem:proportion-decay}
Every profile in Lemma~\ref{lem:proportion-profile} satisfies
$|W(x)|+L(x)=O((1+x^2)^{-1})$.
\end{lemma}
\begin{proof}
By \eqref{eq:proportion-primitive} it suffices to prove the
bound for $W$. If it fails, take the bad
annuli of Section~\ref{sec:hall-decay}. Their construction and
\eqref{eq:spatial-stress} use only bandwidth at most one.
At centers $X$ with $a=|W(X)|\to0$, $X^2a\to\infty$,
$|W(X+t)|\le4a$ for $|t|\le |X|/4$, we obtain
\[
 W(X+z)/a\to w(z),\qquad R_{\widehat W}(X+z)/a\to0
\]
locally uniformly. Here $|w(0)|=1$, $|w|\le4$ on the line,
and the spectrum is in $[-\alpha,1]$ since the normalized
translates are bounded by $C(1+t^2)$ on the line.
As in that section diagonal finite approximation and the
crossing bound give $F(X+\cdot)\to v$ locally in $L^1$
along a subsequence, with $v$ unimodular of locally bounded
variation and gap $(-\alpha,1)$. The chord identity holds and
the homogeneous stress equation is
\[
                  w^\# U_v+w U_{\bar v}=0 .
\]
Indeed, translate the stress identity of
Lemma~\ref{lem:hall-profile} and divide by $a$. The stress
on the left tends to zero by the spatial estimate, while the
differentiated Poisson kernels on the right are integrable
at each positive height. Local $L^1$ convergence of the maps
and their common bound therefore suffice. The operator
$\partial_y+i\partial_x$ on Poisson extensions selects $-4\pi U$
of the boundary data.

Also $L(X+\cdot)/a$ has a locally uniform limit $L_v$ after
extraction, by the local bound and the derivative estimate.
It satisfies $0\le L_v(t)\le\int_{t-C}^{t+C}|w|$, hence is bounded.
Passing in \eqref{eq:proportion-L} gives
\[
 w^\#H_v-wH_{\bar v}=\frac1\pi\int_\R\frac{L_v(t)}{(t-z)^2}\,dt .
\]
The integral beyond $|t|\ge |X|/8$ before passage is
$O_z(\|L\|_1/(aX^2))$ and the integrand in the nearer range
has a uniformly bounded numerator. On the left the modulations
cancel, and the positive parts converge by the gapped smooth
Poisson multipliers at every fixed height.

\paragraph{Separating the two edges.}
Write $E_v=e(z)w^\#$, $D_v=e(\alpha z)w$,
$A_v=e(-z)H_v$, $B_v=e(-\alpha z)H_{\bar v}$.
The first two are bounded above the real axis by their
nonnegative spectrum and the bounded half-plane maximum
principle, using a factor $e(\epsilon z)$ and then letting
$\epsilon\downarrow0$. The latter two have the high-line
bounds for $A,B$ above. Set $X_+=E_v A_v$, $X_-=D_v B_v$.
The primitive identity controls the difference of these products,
and zero stress controls a positive linear combination. For $y\ge2$
we obtain
\[
\begin{aligned}
 |X_+-X_-| &\le \frac{\|L_v\|_\infty}{\pi}
            \int_\R\frac{dt}{(t-x)^2+y^2}
           =\frac{\|L_v\|_\infty}{y},\\
 X_++\alpha X_-&=-(E_v A_v'+D_v B_v')/(2\pi i)=O(1/y).
\end{aligned}
\]
The last equality uses the Cauchy estimates for the bounded
demodulated factors. Adding $\alpha$ times the difference to
the second combination bounds $(1+\alpha)X_+$. In particular,
with $Z=w^\#U_v$,
\[
        Z=X_++E_v A_v'/(2\pi i)=O(1/y)
\]
uniformly along each horizontal line at these heights.

\paragraph{A positive boundary measure.}
By the chord identity $\mu=-i\bar w\,dv=|w|\,d|dv|$ is positive.
At zeros of $w$ both sides vanish, even if $dv$ has an atom.
It has uniformly bounded mass on unit intervals by integration
by parts with translated smooth cutoffs, since $v,w,w'$ are
bounded. The gap permits the splitting
$v=H_v+\overline{H_{\bar v}}$ in boundary distributions.
Differentiation and the homogeneous stress identity give
\[
 \frac{dv}{2\pi i}=U_v-\overline{U_{\bar v}},\qquad
 \frac{\mu}{2\pi}=\bar w U_v-\bar w\,\overline{U_{\bar v}}
             =\bar w U_v+\overline{\bar w U_v}.
\]
Hence the distributional trace of $4\pi\Re Z$ equals $\mu$.
We next check that this trace determines the harmonic function:
\[
 4\pi\Re Z(x+iy)
    =\frac1\pi\int_\R\frac{y}{(x-t)^2+y^2}\,d\mu(t).
\]
To justify the Poisson formula apply it first above height
$\epsilon>0$, where the harmonic function is bounded. For
$0<\epsilon<1$, $H_v(\cdot+i\epsilon)$ has uniformly bounded
$L^2$ norm on each unit interval. Its multiplier is
$e^{-2\pi\epsilon s}$ times a smooth selector vanishing below
$1/2$ and equal to one above one. The multiplier is bounded
and its second derivative is uniformly integrable. Use
Plancherel on the input within distance two of the interval and
the uniform inverse-square kernel bound on the rest.
In the Poisson integral from height $\epsilon$ integrate by parts
to transfer the horizontal derivative of $H_v$ to $w^\#$ and
the Poisson kernel. The functions $w^\#$ and $(w^\#)'$ are
uniformly bounded in the closed strip of heights zero to one
by smooth reproduction. For fixed $x,y$ and
$0<\epsilon<\min(1,y/2)$ the kernel at height $y-\epsilon$
and its derivative are $O_{x,y}((1+t^2)^{-1})$. Thus on
$[j,j+1]$ the integrated expression costs at most
$C_{x,y}(1+j^2)^{-1}$ by Cauchy--Schwarz. This estimate also
allows a smooth cutoff to be removed after integration by parts.
The uniformly summable tails and local distributional convergence
give the formula at $\epsilon=0$.

At $iy$ it follows that
\begin{equation}\label{eq:proportion-mu-mass}
 4\pi^2 y\Re Z(iy)=\int_\R\frac{y^2}{t^2+y^2}\,d\mu(t).
\end{equation}
The left side stays bounded as $y\to\infty$. The right side
increases to $\mu(\R)$, which is therefore finite.

\paragraph{Excluding a second nonzero translate.}
We claim $w(x)\to0$ at both ends. Otherwise translate again
by $x_j$ tending to infinity in modulus with $|w(x_j)|$
bounded below. Smooth reproduction gives a locally uniform
nonzero entire limit $w_*$ of the translates, bounded on the
line. The maps have a further local $L^1$ limit $v_*$ with the
same gap. Indeed for any compact interval $I$ off the real
zeros of $w_*$ choose $\eta>0$ with $|w_*|\ge2\eta$ on $I$.
For large $j$,
\[
       |dv|(x_j+I)\le \eta^{-1}\mu(x_j+I)\longrightarrow0 .
\]
Thus on each such interval we may extract convergence to a
constant. On a given compact set only finitely many zeros of
$w_*$ remain. Discarding arbitrarily short neighborhoods of them
costs arbitrarily little in $L^1$ since $|v|=1$. Diagonal
selection gives a piecewise constant limit with jumps only
at those zeros. The gap passes by boundedness and testing, and
the zero stress passes by the gapped multipliers.

For completeness let $I$ be a maximal plateau of $v_*$ of value
$u$. Its two endpoints are finite by the gap test of
Lemma~\ref{lem:proportion-jump}. Approximate the twice translated
pair on expanding windows by finite pairs, first selecting a
translate of the line profile with the required relative accuracy
in $W/a$ and then a finite approximation with projection error
$o(a)$. The maps require only $o(1)$ error in local $L^1$.
Finite jumps approach each endpoint because both are genuine
jumps of $v_*$. Summing the integrated phase variations between
them and dividing by $a$ gives $\int_I\Im(\bar u w_*)=0$.
At some interior point $w_*$ is therefore a real multiple of $u$.
The boundary stress there is $\Re(\bar w_*\partial_yY_{v_*})=0$.
Since $\Re(\bar u\partial_yY_{v_*})<0$ by the Poisson formula
and nonconstancy, the multiple is zero.
Lemma~\ref{lem:proportion-jump} excludes this pair, proving the claim.

\paragraph{Vanishing of the total mass.}
Consequently $L_v$ tends to zero at infinity and
$E_v(iy),D_v(iy)\to0$ by Poisson extension of their bounded
boundary values. In the two high-line estimates at $iy$ the
errors are now $o(1/y)$, using $t=yu$ and dominated convergence
in the integral for the first one. Thus $Z(iy)=o(1/y)$.
Equation~\eqref{eq:proportion-mu-mass} forces $\mu=0$. This again leaves all
variation at zeros of $w$, contradicting Lemma~\ref{lem:proportion-jump}
just as for $w_*$.
\end{proof}

\subsection{Transfer at rounded ratios}

Two changes to the insertion at Hall's endpoint will matter.
First, a return by an integer $T$ restores the positive modulation
but leaves the factor $e(-\alpha T)$ at the negative edge.
We include this phase in the recurrence. Second, the prescribed
winding must absorb the errors in rounding both band edges.
We choose the excess insertion length large compared with these
errors and small compared with $\sqrt k$.

\paragraph{The two edges.}
To apply the insertion we need a nonvanishing positive edge
and a bound on the real lift. Both follow from the preceding
decay. For later use we record the limits at both edges.
Uniformly in the horizontal coordinate as $\Im z\to\infty$,
\begin{equation}\label{eq:proportion-edges}
 \begin{aligned}
 z^2 EA &\longrightarrow c_+
  =\frac{\|W\|_2^2/(4\pi^2)+\alpha\int_\R L/\pi}{1+\alpha}>0,\\
 z^2 DB &\longrightarrow c_-
  =\frac{\|W\|_2^2/(4\pi^2)-\int_\R L/\pi}{1+\alpha}.
 \end{aligned}
\end{equation}
Indeed, by Lemma~\ref{lem:proportion-decay} the proof of
\eqref{eq:uniform-edges} gives bounded $(z+i)^2 E,(z+i)^2 D$
and the limits of the differentiated Cauchy kernels after
multiplication by $z^2$. The terms involving $A',B'$ then
vanish in the limit. Solve \eqref{eq:proportion-L}
and \eqref{eq:proportion-S}, adding $\alpha$ times the first
to the second to obtain the positive edge.

Choose a real even smooth cutoff $\chi$ equal to one near zero
and supported in $(-\alpha/4,\alpha/4)$. Let $\mathcal C$
be its multiplier and set
$a=\mathcal C(e(-t)G)$, $b=\mathcal C(e(-\alpha t)\bar G)$.
The differences $A-a,B-b$ are exponentially small at large
heights by the smooth multiplier bound of
Section~\ref{sec:insertion}. Hence \eqref{eq:proportion-edges}
also holds for $a,b$ in place of $A,B$.
In particular $a$ is bounded away from zero above some height
$h/2$. The reflected-root formula for $E_k=e P_k^\#$
still gives zero avoidance in the upper half-plane and the
boundary argument $2\pi x-\gamma_k(x)$ up to a constant,
where $\gamma_k$ is the lifted projection argument.
The vertical argument comparison in Lemma~\ref{lem:hall-discrepancy}
uses exactly this information, quadratic decay and the positive
limit in \eqref{eq:proportion-edges}. It yields
bounded $D_0=\phi-2\pi x-\arg a(x+ih)$ and
\eqref{eq:splice-discrepancy} for $F=e^{i\phi}$.

\begin{lemma}[Transfer between two sequences]\label{lem:proportion-transfer}
Take any source sequence $n\to\infty$, $q_n-\alpha n=o(\sqrt n)$,
with $n W_n(q_n)$ converging, and any target sequence
$k\to\infty$, $q_k-\alpha k=o(\sqrt k)$. Then
\[
 \limsup_k k W_k(q_k)\le\lim_n n W_n(q_n).
\]
\end{lemma}
\begin{proof}
\emph{Returning with the second phase.}
Use a profile from the source sequence. In the integer return
construction of Lemma~\ref{lem:hall-return} include $\alpha m\bmod1$
as an extra coordinate of the translated pair at shift $m$.
The shift acts by adding $\alpha$ on this circle. A minimal
compact invariant subset still has returns with bounded gaps.
After the same fixed translation to a continuity point the
limiting $v$ and its lift $\psi$ therefore satisfy
\eqref{eq:return-real} with $a_v=\mathcal C(e(-t)v)$.
The proof of \eqref{eq:return-index} gives increasingly
accurate integer returns $T$ with
\[
 \begin{aligned}
 \psi(T-)-\psi(0)&=2\pi D+o(1),\qquad D=T+O(\log(2+T)),\\
 \big[\arg a_v(t+ih)\big]_0^T&=2\pi(D-T)+o(1),
 \end{aligned}
\]
where $D$ is now an integer. In addition
$\alpha T-Q=o(1)$ for an integer $Q$. This ensures that
$b_v=\mathcal C(e(-\alpha t)\bar v)$ also matches at the
return, since the extra modulation at the right cut is
$e(-\alpha T)$. A fixed preliminary shift of origin by $c$
changes the translated filters by the constants $e(c)$
and $e(\alpha c)$ respectively.

\paragraph{Choice of lengths and filters.}
Fix a small $\delta>0$ for the analytic perturbations. Choose
the source degrees and cuts by the diagonal procedure of
Section~\ref{sec:insertion}, so that $F_n\to v$ locally in
$L^1$ and $P_n\to0$ locally uniformly at the cut. For the target
degrees put $S=k-n$ and choose
\[
 r_k=k^{1/4}(1+|q_k-\alpha k|)^{1/2},\qquad
 T=S+r_k+o(r_k),\qquad \ell=n+T .
\]
Here $r_k=o(\sqrt k)$ and
$\log^4 k+|q_k-\alpha k|=o(r_k)$, since $r_k$ is the geometric
mean of $\sqrt k$ and $1+|q_k-\alpha k|$. At stage $j$ take the
threshold so large that $n_j+1+\tau_j\le r_k/j$ for all later
targets, where $\tau_j$ now bounds the gaps for the joint return
including the circle coordinate. With $n=n_j$, take the first
such return at or after $S+r_k$. In particular $T\ge n$ and
$n=o(r_k)$ along this choice. No relation between the two
sequences of degrees is required.

Concatenate $F_n$ on $A=[0,n]$ and $v$ in local coordinate
$s=t-n$ on $B=[n,\ell]$, periodically, to obtain $U$.
With $G_n=F_n-P_n$ take
\[
\begin{aligned}
 a_A(z)&=e(-z/n)\mathcal C(e(-t)G_n)(z),&
 b_A(z)&=\mathcal C(e(-q_n t/n)\overline{G_n})(z),\\
 a_B&=a_v,& b_B&=b_v .
\end{aligned}
\]
The two $A$ factors are periodic of period $n$ and analytic
with nonnegative spectrum. They match the corresponding $B$
factors on compact complex sets at both joins by smooth
convolution, local convergence and $\alpha T-Q=o(1)$.
Define $\theta$ as in \eqref{eq:splice-filter}.
Let $\beta(t)=q_n t/n$ on $A$ and $q_n+\alpha s$ on $B$,
except on the final unit of $B$ where a smooth correction of
$C^1$ norm $O(|Q-\alpha T|)$ changes the terminal value to
$q_n+Q$. Extend with that increment. Let $J$ have symbol
one on $[-\alpha,1]$, $\chi(s-1)$ to the right and
$\chi(s+\alpha)$ to the left. It equals one on the measured
target band for all sufficiently large $k$.
The filter identity is
\[
 JU=\mathbf1_A P_n+e(t+\theta(t))a_j+
          \overline{e(\beta(t))b_j}+o_{L^2(0,\ell)}(1)
\]
with local evaluation on the indicated piece.
On $A$ the shift of the negative cutoff costs at most
$C\sqrt n\,|q_n/n-\alpha|=o(1)$ by Parseval and the Lipschitz
bound for $\chi$. Here $\chi=1$ in a fixed neighborhood of
zero, so even omitted modes just inside the limiting band
are treated correctly. On $B$ the correction costs $o(1)$
in the last unit. The ordinary Schwartz kernel tails and
local matching at the joins give the remaining error as in
\eqref{eq:splice-filter}.

\paragraph{Exact winding and projection.}
Apply Lemma~\ref{lem:hall-sewing} with $f_j^+=a_j(\cdot+ih)$
and $f_j^-=b_j$. Their inputs are uniformly bounded analytic
functions, the $A$ inputs are periodic analytic polynomials,
the cut germs match, and $f_B^+$ is uniformly separated from
zero throughout the closed upper half-plane. The return formula
gives the argument change of $f_B^+$ required by the lemma.
For the other sign count the turns of $e(\beta)$ before
conjugation. There are $q_n+Q$ turns, the lift correction
adds $D-S$, and the target carrier must make $q_k$ turns.
Thus prescribe
\[
 m_-=D-S+q_n+Q-q_k.
\]
Subtracting $(1+\alpha)(T-S)$ leaves the four errors
$D-T$, $q_n-\alpha n$, $Q-\alpha T$ and $-(q_k-\alpha k)$.
Their sum is $o(r_k)$, so $m_-\sim(1+\alpha)r_k$. In
particular $\log^2(2+\ell)=o(m_-)$ and $m_-=o(\sqrt\ell)$.
The lemma now gives phases $P_\pm$ with exact increments
$2\pi(T-D)$ and $2\pi m_-$ and the same derivative and
matching bounds as at Hall's endpoint.

Solve for $X=t+d$ and $\gamma$ by
\[
 \gamma-2\pi d-2\pi X/k+2\pi\theta=P_+,\qquad
 -\gamma+2\pi\beta-2\pi(q_k/k)X=P_- .
\]
Adding the two rows gives
\[
 \left(1+\frac{1+q_k}{k}\right)d
 =\theta-\frac{t}{k}+\beta-\frac{q_k}{k}t
   -\frac{P_++P_-}{2\pi}.
\]
The coefficient on the left is at least one.
As in \eqref{eq:splice-transport}, the derivatives of $d,\gamma$
tend to zero in $L^2$ and $L^\infty$. Indeed the only new term
has derivative uniformly $o(1)$ and satisfies
\[
 \|\beta'-q_k/k\|_2
 \le \sqrt n\,|q_n/n-\alpha|
     +\sqrt \ell\,|q_k/k-\alpha|+O(|Q-\alpha T|)=o(1).
\]
The right side of the equation for $d$ increases by
\[
 1+q_n+Q-\frac{1+q_k}{k}\ell-(T-D)-m_-
 =\left(1+\frac{1+q_k}{k}\right)(k-\ell).
\]
Thus $X(t+\ell)-X(t)=k$ exactly. The first row then gives
$\gamma(t+\ell)-\gamma(t)=2\pi(S-D)$, restoring the total
winding from $n+D$ to $k$.

Set $V(X(t))=e^{i\gamma(t)}U(t)$. The kernel comparison for
$J$ in Section~\ref{sec:insertion} uses only its Schwartz
kernel and the derivative bounds above, so
$(JV)\circ X=e^{i\gamma}JU+o_{L^2}(1)$. The carrier factors
in the target coordinate $x$ are now $e((1+1/k)x)$ and
$\overline{e((q_k/k)x)}$, with the respective phase factors
$\exp(iP_+)$ and $\overline{\exp(iP_-)}$ inside the products.
Thus for $1-q_k\le j\le k$ the required premodulation indices
are $j-(k+1)$ and $-j-q_k$, both strictly negative.
By Lemma~\ref{lem:hall-transport}, specifically
\eqref{eq:circle-transport}, the sewn analytic factors
cost $o(1)$ on these indices. The positive-side residual
$a_j-a_j(\cdot+ih)$ costs $o(1)$ by
\eqref{eq:splice-residual}, whose proof uses only matching
near the cuts, a bounded analytic primitive and the same
derivative bounds. The projected norm is consequently at most
\[
      (1+o(1))\sqrt{n W_n(q_n)}+C_\alpha\delta+o(1).
\]
Finally apply Lemma~\ref{lem:hall-repair} to the corrected lift.
The uniform gain on long
intervals in $A$ follows using a probability kernel
of bandwidth less than $\alpha/2$ as above. In $B$ it follows
from the discrepancy bound. Both join errors are $o(1)$ by
the cut selection and the real return. The running supremum
therefore changes the exponential by $o(1)$ in period $L^2$
and preserves the exact increment. Parseval and fixed-degree
relaxation give the transfer inequality after $\delta\downarrow0$.
\end{proof}

\subsection{Comparison at fixed window length}

The transfer error in Lemma~\ref{lem:proportion-transfer}
requires $q-\alpha k=o(\sqrt k)$. A comparison at fixed $k+q$
removes this restriction. Its key input is the $L^1$ bound on
the projection, which controls the linear cost of repairing
the lift after shifting the frequency window.

\begin{lemma}[One step at fixed length]\label{lem:proportion-step}
Write $H(k,q)=kW_k(q)$ and fix $0<a<1$. Then
for $q/k\ge a$ and $q+1\le k-1$,
\begin{equation}\label{eq:proportion-step}
 H(k-1,q+1)\le\frac{k-1}{k}H(k,q)+\frac{K_a}{k}
\end{equation}
with a constant independent of $k,q$.
\end{lemma}
\begin{proof}
The bound on $\|P_k\|_1$ in Lemma~\ref{lem:proportion-profile}
is uniform for $q/k\in[a,1]$. Otherwise a
sequence violating it would have a subsequence with convergent
ratio and convergent bounded energy $H(k,q)$, contradicting
the bound on that subsequence.

Write $F_k=e^{i\phi_k}$ with the right-continuous nondecreasing
lift of increment $2\pi k$. For all sufficiently large $k$ every
interval of some fixed length $B_a$ has lift gain at least one.
Indeed convolve with a nonnegative Schwartz probability kernel
of bandwidth less than $a/2$, which gives the same result for
$F_k$ and $P_k$. On an interval of gain at most one the component
of $F_k$ in the middle direction is at least $\cos(1/2)$.
After deleting fixed end strips the convolution therefore has
modulus bounded below by a positive constant. Its squared period
norm is at most $H(k,q)$, uniformly bounded. This bounds the
length of such intervals within one period.

Put $\psi(t)=\phi_k(t)-2\pi t/k$ and $V=e^{i\psi}$. For large
$k$ the gain of $\psi$ on each interval of length $B_a$ is
positive, so $\psi^*(t)=\sup_{s\le t}\psi(s)$ uses only the
last $B_a$ units. Hence $0\le\psi^*-\psi\le2\pi B_a/k$.
It has increment $2\pi(k-1)$ over length $k$, and gives an
admissible relaxed competitor after linear rescaling.
Let $P$ denote projection onto indices $-q,\ldots,k-1$ on
the old period. Multiplication by $e(-t/k)$ shifts the old
indices $1-q,\ldots,k$ exactly onto this new window, so
$PV=e(-t/k)P_k$. For $r=e^{i\psi^*}-V$ we obtain
\[
 \|P(V+r)\|_2^2
 \le H(k,q)+2\|P_k\|_1\|r\|_\infty+k\|r\|_\infty^2
 \le H(k,q)+O_a(k^{-1}).
\]
Multiplication by $(k-1)/k$ converts the period norm squared
to the new scaled energy and proves \eqref{eq:proportion-step},
enlarging $K_a$ for the finitely many small degrees.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hall-proportion}]
Apply Lemma~\ref{lem:proportion-transfer} first to a lower-limit
subsequence of
$q_k=\max(1,\lfloor\alpha k\rfloor)$ and its full sequence.
This gives a limit $C(\alpha)$, with $C(1)=C_{\rm H}$ by
Theorem~\ref{thm:insertion}. Applying the transfer in both
directions to convergent subsequences gives the same limit
whenever $q_k-\alpha k=o(\sqrt k)$. The bounds follow from
Proposition~\ref{prop:phase-bound} and
Theorem~\ref{thm:long-bounds}. At fixed $k$ enlarging $q$
adds modes, so $C$ is nondecreasing.

Fix $0<a<1$. For $a\le\alpha\le\beta\le1$ take an integer $N$ and put
$j_\lambda=\lfloor N\lambda/(1+\lambda)\rfloor$ for
$\lambda=\alpha,\beta$. Then
$j_\lambda-\lambda(N-j_\lambda)=O(1)$.
Apply \eqref{eq:proportion-step} at $(k,q)=(N-j,j)$ for
$j_\alpha\le j<j_\beta$. For large $N$ the ratios are at
least $a/2$ and $j+1\le N-j-1$ since $j_\beta\le N/2$.
Keep the degree factor. Subtract $K=K_{a/2}$ at each step
and divide by the new degree $N-j-1$. Thus
\[
 \frac{H(N-j_\beta,j_\beta)-K}{N-j_\beta}
 \le\frac{H(N-j_\alpha,j_\alpha)-K}{N-j_\alpha}.
\]
Multiplying by $N$ and using the rounded limits gives
\[
 0\le (1+\beta)(C(\beta)-C(\alpha))
 \le(\beta-\alpha)(K-C(\alpha)).
\]
Finally, when $q/k\to\alpha$, compare at the same $k$ with
rounded windows at fixed ratios just below and above $\alpha$,
using $q\le k$ for the upper bound at $\alpha=1$.
Continuity gives the claimed limit. A failure of uniformity
on $[a,1]$ would persist on a subsequence with convergent ratio,
contradicting this limit and continuity.
\end{proof}

\begin{corollary}[Uniform approximation for all windows]
\label{cor:all-window-ratios}
As $t\downarrow0$, $C(t)=C_1t^2+O(t^3)$. Moreover,
\[
 \lim_{k\to\infty}\max_{1\le q\le k}
 \left|\frac{k W_k(q)}{C(q/k)}-1\right|=0 .
\]
\end{corollary}
\begin{proof}
Take any sequence $t\downarrow0$. For each $t$ choose $k$
so large that $1/k\le t^2$ and, with $q=\lfloor tk\rfloor$,
$|k W_k(q)-C(t)|\le t^3$. For $n=k+q+1$ we have
$q/k=t+O(t^2)$ and $n/k=1+O(t)$. Theorem~\ref{thm:sublinear}
therefore gives $n^3W_k(q)/q^2=C_1+O(t)$ and the expansion follows.
For the maximum extract a subsequence on which the maximizing
ratios converge. At a positive limiting ratio use
Theorem~\ref{thm:hall-proportion} and continuity. At zero use
the expansion just proved and Theorem~\ref{thm:sublinear} again.
\end{proof}

\subsection{Strict increase from the negative edge}

We now ask how much of a limiting projection must lie near
its negative edge. The quantity $c_-$ from
\eqref{eq:proportion-edges} gives a direct answer when it
is nonzero. When it vanishes, the second variation prevents
the primitive from having too little mass on long intervals.

\begin{theorem}[Mass at the negative edge]\label{thm:proportion-strict}
Fix $0<\beta\le1$ and let $F,W$ be any profile as in
Lemma~\ref{lem:proportion-profile} at ratio $\beta$. Let $L$
denote the unique integrable primitive of $\Im(\overline W F)$
from \eqref{eq:proportion-primitive}. Put
\[
 S_\beta(h)=\int_{-\beta}^{-\beta+h}|\widehat W(s)|^2\,ds,\qquad
 c_-=\frac{\|W\|_2^2/(4\pi^2)-\int_\R L/\pi}{1+\beta}.
\]
For $0<h<\beta$,
\[
 C(\beta)-C(\beta-h)\ge S_\beta(h).
\]
There are positive constants depending on the profile such that
for all sufficiently small $h>0$,
\[
 c h^5\le S_\beta(h)\le C_0h^3.
\]
If $c_-\ne0$, one has $S_\beta(h)\ge c h^3$ instead.
Thus $C$ is strictly increasing and
$\liminf_{h\downarrow0}(C(\beta)-C(\beta-h))/h^5>0$.
\end{theorem}

\begin{lemma}[Mass of the primitive]\label{lem:proportion-primitive}
In the setting of Theorem~\ref{thm:proportion-strict}, if $c_-=0$ then
\begin{equation}\label{eq:proportion-L-tail}
                   \liminf_{y\to\infty}y\int_y^{2y} L(t)\,dt>0 .
\end{equation}
\end{lemma}
\begin{proof}
We first obtain an inequality for displacing the jumps.
For every smooth real compactly supported $g$,
\begin{equation}\label{eq:proportion-source}
 \int g^2\,d\Lambda\le\int_{-\beta}^1|\widehat{g\,dF}(s)|^2\,ds,
 \qquad d\Lambda=\Re(\overline{W'}\,dF)\ge0 .
\end{equation}
Indeed move the finite jumps from $x$ to $x+\epsilon g(x)$.
The first coefficient variation in centered coordinates is
$-k^{-1}\widehat{g\,dF_k}(j/k)$. The second variation pairs
with the projection to give
$-k^{-1}\int g^2\Re(\overline{P_k'}\,dF_k)$.
Multiply the nonnegative second variation of the energy by
$k/2$ and pass to Riemann sums. Local weak convergence of the
derivatives as measures and bounded local variations give
uniform transform convergence on the band. Also $P_k'\to W'$
locally uniformly and positivity passes from the finite geometry.

\paragraph{Consequences of small primitive mass.}
Use \eqref{eq:proportion-edges} at ratio $\beta$. In particular
$|z^2 E(z)|$ and $|A(z)|$ are bounded below at large heights
because $c_+>0$ and both factors are bounded there.
For any sequence $X\to+\infty$ extract a locally uniform entire limit
$X^2 W(X+z)\to w(z)$ by quadratic decay and smooth Fourier
reproduction. Indeed the scaled translates are bounded by
$C(1+t^2)$ on the real axis. The limit is bounded there.
Since $|z^2 E(z)|$ is bounded below above a fixed height,
$w$ is nonzero. The discrepancy bound \eqref{eq:splice-discrepancy}
gives uniform unit variation of $F$, so after extraction
$F(X+\cdot)\to v$ in local $L^1$ with $v$ unimodular.
The positive parts of the translated $G,\bar G$ converge at
fixed positive heights by the gapped multipliers. Thus
\[
 \begin{aligned}
 (X+z)^2(EA)(X+z)&\longrightarrow w^\#(z)H_v(z),\\
 (X+z)^2(DB)(X+z)&\longrightarrow w(z)H_{\bar v}(z).
 \end{aligned}
\]
The two products on the right tend respectively to $c_+>0$
and $c_-=0$ at large heights, by the uniform limits above.

Consider translating sequences satisfying
\[
                  X^2L(X+\cdot)\to0\quad\text{in local }L^1(\R).
\]
Since $L'=\Im(\bar W F)$, differentiation in distributions gives
$\Im(\bar w v)=0$ almost everywhere on the whole line.
If $w$ were real
after rotation then $v$ would be real after the same rotation,
making the two limiting products equal. Thus $w$ has no fixed
direction. The finite root formula implies $|w|\le|w^\#|$
in the upper half-plane, so $(\arg w)'>0$ away from real zeros.
Indeed $w/w^\#$ is a nonconstant analytic contraction there,
and the boundary point lemma applied locally to the logarithm
of its modulus gives the strict inequality.

Choose an open subinterval of $(0,1)$ avoiding the zeros of $w$.
There $v=\pm w/|w|$ almost everywhere. On a smaller open
subinterval the sign is constant since a two-valued function
of bounded variation has only finitely many switches on compact
intervals. The chord identity passes under translation and scaling
as before, giving $dv=i(w/|w|)\,d|dv|$. Consequently on this
smaller interval the sign is positive and
\[
 X^2\,d\Lambda(X+\cdot)\ \rightharpoonup\
 \Re(\overline{w'}\,dv)=|w|((\arg w)')^2\,dt .
\]
In particular for any fixed integer $m$ one can find $m$
smooth real functions with pairwise disjoint compact supports
in $(0,1)$, bounded by one, whose squares all have strictly
positive integrals against this limiting measure.

\paragraph{Cancellation of moments.}
If \eqref{eq:proportion-L-tail} failed, take $y\to\infty$
with $y\int_y^{2y}L\to0$. For all but $o(y)$ of the integers
$X$ in $[4y/3,5y/3]$ we have
$X^2\int_{-R_y}^{R_y} L(X+t)\,dt=o(1)$ uniformly, for some
$R_y\to\infty$. Indeed the average is at most
$C R_y y\int_y^{2y}L$ when $1\le R_y\le y/4$. Choose $R_y$
growing sufficiently slowly and use Markov's inequality.
Fix $m=600$. In every retained unit interval there are $m$
disjointly supported bumps as above with
$\int g^2\,d\Lambda\ge c/y^2$ for a common $c>0$ and all
large $y$. Otherwise choose intervals where the supremum of
the minimum scaled integral tends to zero and extract the
preceding limits. The fixed bumps for the resulting limit
contradict this choice.

The number of disjoint bumps is $600(y/3+o(y))$. They span
a real space of dimension greater than $2N$ for $N=\lceil 40y\rceil$. Choose a linear combination $g$
whose coefficient vector has Euclidean norm one and for which
\[
       \int(t-y)^j g(t)\,dF(t)=0\qquad (0\le j<N).
\]
There are at most $2N$ real constraints. By disjointness
$\int g^2\,d\Lambda\ge c/y^2$ and $|g|\le1$. Yet on
$[-\beta,1]$ Taylor expansion of $e(-s(t-y))$ gives
\[
 |\widehat{g\,dF}(s)|\le |dF|([y,2y])\frac{(2\pi y)^N}{N!}
       \le C y(2\pi\exp(1)y/N)^N .
\]
This exponential bound contradicts \eqref{eq:proportion-source},
proving \eqref{eq:proportion-L-tail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proportion-strict}]
Compare the given minimizers at $(k,q)$ to the infimum at
$(k,\lfloor(\beta-h)k\rfloor)$. The difference of the scaled
minima is at least the scaled energy in the deleted modes.
On each compact subinterval of $(-\beta,-\beta+h)$ this energy
bounds the squared norms of the step densities for all large
$k$. Use weak lower semicontinuity,
Theorem~\ref{thm:hall-proportion} and exhaustion.

Quadratic decay gives
\[
 |\widehat W(s+h)-2\widehat W(s)+\widehat W(s-h)|
 \le C_0\int_\R \frac{\min(1,h^2t^2)}{1+t^2}\,dt=O(h).
\]
At $s=-\beta$ the middle and last terms vanish by continuity
and spectral support, giving the upper estimate.

Use $E,D,A,B$ at ratio $\beta$ as in
\eqref{eq:proportion-L} and \eqref{eq:proportion-S}, and
denote their respective right sides by
\[
 P(z)=\frac1\pi\int_\R\frac{L(t)}{(t-z)^2}\,dt,\qquad
 Q(z)=\frac1{4\pi^2}\int_\R\frac{|W(t)|^2}{(t-z)^2}\,dt .
\]
By \eqref{eq:proportion-edges}, uniformly as $\Im z\to\infty$,
$z^2 EA\to c_+>0$ and $z^2 DB\to c_-$. In particular $|A|$
is bounded above and below by positive constants there.

\paragraph{Isolating a strip without an exponential tail.}
Take an even nonnegative Schwartz probability density $\rho$
with Fourier support in $(-1/2,1/2)$, for instance by squaring
the modulus of a transform of a smooth bump supported in
$(-1/4,1/4)$ and normalizing. Put $R=1/h$ and write
$\langle u\rangle_R=\int_\R u(x)\rho(x/R)\,dx/R$.
For any of $J=A,B,B'$ and $z=x+iy$, $1\le y\le bR$ with
fixed $b>1$, we have
\begin{equation}\label{eq:proportion-strip-test}
 \left|\left\langle z^2 D(z)J(z)\right\rangle_R\right|
       \le C_b R^{3/2}\sqrt{S_\beta(1/R)} .
\end{equation}
In fact $J$ is bounded with nonnegative spectrum on this
horizontal line, by the gapped multipliers. The frequencies of
$D$ above $1/R$ contribute zero since the polynomial times
the averaging kernel has bandwidth $1/(2R)$. This follows
by integrating each exponential against the product of $J$
with that kernel, using $\widehat W\in L^1$. The remaining
part of $D$ has $L^2(dx)$ norm at most $\sqrt{S_\beta(1/R)}$
by Plancherel, including the damping at height $y$. The
$L^2$ norm of $z^2\rho(x/R)/R$ is $O_b(R^{3/2})$.
Taking $y=R$ and $J=B$ proves the cubic lower estimate if
$c_-\ne0$.

\paragraph{Averaging the real part.}
If the fifth-power bound failed we would have $S_\beta(1/R)=o(R^{-5})$
along a sequence $R\to\infty$. The preceding cubic bound forces
$c_-=0$, so Lemma~\ref{lem:proportion-primitive} applies.
Put $f=L/\pi-|W|^2/(4\pi^2)$,
so $\int f=0$.
For $z=x+iy$, by evenness of the averaging density,
\[
 \left\langle\Re\big(z^2(Q-P)(z)\big)\right\rangle_R
 =\int_\R f(t)\left\langle K(t/y,x/y)\right\rangle_R\,dt ,
\]
where
\[
 K(u,v)=1-\tfrac12\Re\left(
 \frac{(v+i)^2}{(u-v-i)^2}+\frac{(-v+i)^2}{(u+v-i)^2}\right).
\]
For $m(u)=u^2/(1+u^2)$ we have
\[
 \begin{gathered}
 m(u)\le K(u,0)=\frac{u^2(u^2+3)}{(1+u^2)^2}\le3m(u),\\
 |K(u,v)-K(u,0)|\le C |v|(1+v^2)m(u).
 \end{gathered}
\]
Indeed $\partial_v K$ and its first two $u$ derivatives are
bounded by $C(1+v^2)$ since the denominators are bounded away
from zero. Use evenness in $u$ and $K(0,v)=0$ for the extra
quadratic factor when $|u|\le1$. The finite first and third
absolute moments of $\rho$ now give, for some fixed large $a$
and all $y\ge aR$,
\[
 \tfrac12m(u)\le \langle K(u,x/y)\rangle_R\le4m(u).
\]
Since $L\ge0$, \eqref{eq:proportion-L-tail} applied on
$[y,2y]$ and $\int t^2|W(t)|^2\,dt<\infty$ give
\begin{equation}\label{eq:proportion-strip-real}
 \left\langle\Re\big(z^2(Q-P)(z)\big)\right\rangle_R
                   \ge c_0/y
\end{equation}
for large $R$, with $c_0>0$ independent of $y\ge aR$.

\paragraph{Integrating in height.}
At fixed $R$ use the same horizontal density for every height.
The exact difference of the edge identities is
\[
 z^2(Q-P)=z^2 EA\,\frac{A'}{2\pi i A}
           +z^2 D\left((1+\beta)B+B'/(2\pi i)\right).
\]
For any fixed $b>a$, uniformly over $aR\le y\le bR$, replacing
$z^2 EA$ by $c_+$ costs $o(1/y)$ since $A'/A=O(1/y)$.
The average of the second term is $o(1/R)$ by
\eqref{eq:proportion-strip-test} on the assumed sequence.
Consequently \eqref{eq:proportion-strip-real} gives
\[
 \frac{d}{dy}\left\langle\log|A(x+iy)|\right\rangle_R
 =-2\pi\left\langle\Re\frac{A'}{2\pi i A}\right\rangle_R
 \le-\frac{\pi c_0}{c_+ y}
\]
for sufficiently large $R$ depending on $b$.
Differentiation under the integral follows from the same
derivative bound. The total decrease is at least
$(\pi c_0/c_+)\log(b/a)$. Choosing $b$ sufficiently large
before passing to large $R$ contradicts the uniform upper
and lower bounds on $|A|$. This proves the fifth-power
estimate. Strict increase follows from
the first inequality and monotonicity.
\end{proof}

Together with Corollary~\ref{cor:all-window-ratios} this proves
Theorem~\ref{thm:window-law}. The lower estimate is pointwise in
$\beta$. It gives a positive cost at every positive limiting ratio
without requiring a uniform constant as $\beta\downarrow0$.

\subsection{The slope of the limiting law}

To vary the ratio continuously, keep the total window length
fixed and vary the lower bound on the derivative of a periodic
phase. The derivative of the minimum is then the integral of a
nonnegative primitive.

\begin{proposition}[A formula at differentiability points]\label{prop:window-contact}
Fix $0<u<1/2$, put $t=u/(1-u)$, $V(u)=(1+t)C(t)$, and
let $\Pi_N$ project on the modes $1-N,\ldots,0$ of period $N$.
For integers $N\ge2$ put
\[
 V_N(u)=\min_\psi\int_0^N|\Pi_N F|^2\,dx,\qquad
 F=\exp(i(1-u)(\psi-2\pi x)),
\]
over nondecreasing lifts with increment $2\pi N$.
For each minimizer let $L$ be the periodic primitive of
$\Ima(\overline{\Pi_N F}F)$ with minimum zero.
The functions $V_N$ converge locally uniformly to $V$. At every
differentiability point of $V_N$ and for every minimizing lift,
$V_N'(u)=4\pi\int_0^N L(x)\,dx$. The measures $V_N'(u)\,du$
converge weakly on compact subintervals to $V'(u)\,du$.

At every differentiability point of $V$ there exist $u_N\to u$
such that for \emph{every} choice of minimizers at $u_N$,
\[
 4\pi\int_0^N L_N(x)\,dx\longrightarrow V'(u)
 =(1+t)^2C(t)+(1+t)^3 C'(t).
\]
\end{proposition}
\begin{proof}
For fixed $N$ the lifts modulo constants form a compact family
in $L^1(0,N)$ by monotonicity and the increment bound.
For instance normalize their mean to zero. The objective and
its first derivative in $u$ are continuous on this family by the
uniform bound there. The possible real phases of $F$ are periodic
with derivative bounded below by $-2\pi(1-u)$ in distributions.
These classes shrink with $u$. At $u=q/N$ modulation by mode
$-k$ with $k=N-q$ gives $V_N=NW_k(q)$. Monotonicity and the
continuous limit in Theorem~\ref{thm:window-law} imply locally
uniform convergence to $V$ by squeezing between grid points.

The primitive exists since the projection is orthogonal.
Vary $d\psi$ towards any positive measure of equal mass.
Integration by parts in the first variation gives
$2(1-u)\int L\,d(\widetilde\psi-\psi)\ge0$.
Taking the competitor concentrated at a minimum of $L$ gives
$\int L\,d\psi=0$. Hence at fixed minimizing lift the derivative
in $u$ equals $2\int L\,d(2\pi x-\psi)=4\pi\int L\,dx$.

The compactness argument also gives local Lipschitz continuity
of $V_N$ for fixed $N$. Wherever it is differentiable, every
minimizing lift gives a smooth upper bound touching it at $u$,
so the derivatives agree. Integrating over any compact interval
and using uniform convergence gives convergence of the masses
there. Since the measures are positive, approximation by step
functions gives weak convergence.

Choose $r_N\downarrow0$ slowly enough that the local uniform
error is $o(r_N)$. Write $p=V'(u)$ and
$\epsilon_N=N^{-1}+\sup_{|h|\le r_N}|V_N(u+h)-V_N(u)-ph|/r_N=o(1)$.
A minimum of $V_N(u+h)-ph+2\epsilon_Nh^2/r_N$ is interior,
at $h_N$ say. Every minimizing lift at $u+h_N$ gives a smooth
objective touching the same lower quadratic there. Its derivative
is $p-4\epsilon_N h_N/r_N$, as required. This argument makes
no claim about limits along arbitrary grid sequences.
\end{proof}

\begin{proposition}[One integer step at fixed window length]
\label{prop:fixed-length-lower}
For each $0<a<1$, uniformly for $ak\le q$ and $q+1\le k-1$ as
$k\to\infty$,
\[
 W_{k-1}(q+1)-W_k(q)\asymp_a k^{-2}.
\]
More precisely, put $d=k-1$. Along any subsequence with
$(q+1)/d\to\beta>0$ giving a profile $(F,W)$ of the minimizers
for $W_d(q+1)$ as in Lemma~\ref{lem:proportion-profile}, the
primitive $L$ of \eqref{eq:proportion-primitive} satisfies
\[
 \liminf d^2\big(W_d(q+1)-W_k(q)\big)
 \ \ge\ 4\pi\int_{\R}L(x)\,dx>0 .
\]
This estimate concerns integer parameters, whereas
Proposition~\ref{prop:window-contact} selects parameters of
the continuous interpolation.
\end{proposition}
\begin{proof}
In \eqref{eq:proportion-step} substitute $H(k,q)=kW_k(q)$
and divide by $d$ to obtain the upper bound. For the reverse
inequality work on a centered period of length $d$, with
unnormalized measure. Write $F_d$ for the minimizing map and
$P_d$ for its projection on indices $-q,\ldots,d$. For a fixed
real $h\in C_c^\infty(\R)$ with $h'\ge-2\pi$, the map
\[
 x\longmapsto F_d(x)\exp\big(i(2\pi x+h(x))/d\big)
\]
has a nondecreasing lift of degree $k$ for all large $d$.
The extra turn shifts the indices $-q,\ldots,d$ exactly to
$1-q,\ldots,k$. Expanding the remaining factor $e^{ih/d}$ gives
\[
 d W_k(q)\le d W_d(q+1)
 -\frac2d\int h\,\Im(\overline{P_d}F_d)\,dx+O_h(d^{-2}).
\]
Indeed the quadratic error uses the fixed support of $h$,
contractivity of projection and $\|P_d\|_2=O(1)$. By local
convergence the liminf is at least $2\int hL'=-2\int h'L$.
Choose $h(x)=R h_0(x/R)$, where
$h_0'=-2\pi$ on $[-1,1]$ and $h_0'\ge-2\pi$ everywhere.
Such a compactly supported smooth $h_0$ is obtained by integrating
a negative cutoff with a positive bump outside its support to
cancel the integral. Take $R\to\infty$ using $L\in L^1$.

It remains to show that $L\ge0$ cannot vanish identically.
Suppose it does. Off the real zeros of $W$, put $w=W/|W|$.
Then $F=\pm w$ almost everywhere, and the sign has locally bounded
variation. The speed $\omega=(\arg W)'$ is at least
$\pi(1-\beta)$ by Lemma~\ref{lem:hall-stationary} in the
scaled coordinates and local convergence of the projections and
their derivatives. If $\omega$ is positive anywhere, choose a
smaller interval where the sign is constant and $|W|,\omega$
are bounded below by positive constants. The sign is positive
by the chord identity $dF=iw\,d|dF|$. Thus on this interval
$d\Lambda=\Re(\overline{W'}\,dF)=|W|\omega^2\,dx$.
For a fixed nonzero real smooth bump rescaled to width $\epsilon$
there, the left side of \eqref{eq:proportion-source} is bounded
below by $c\epsilon$, whereas the right side is $O(\epsilon^2)$
since $F'$ is bounded there. This is impossible.

Consequently $\beta=1$ and $\omega=0$ off the zeros. A constant
rotation makes $W$ real on one interval, hence everywhere on
the line by analyticity. Now $F$ is a sign, constant between
the zeros by the chord identity. It is nonconstant since $F-W$
has Fourier gap $(-1,1)$ and $W\in L^2$. On each plateau the
Poisson extension $Y$ of $F$ satisfies
$\Re(\bar F\partial_yY)<0$ at the boundary, by direct integration
against the opposite sign. The boundary stress identity in
Lemma~\ref{lem:hall-profile} gives
$-\Re(\bar W\partial_yY)=2\pi R_{\widehat W}\ge0$.
Thus $F=\operatorname{sign}W$ almost everywhere.
Testing the gap of $F-W$ against $W$ gives
$\|W\|_1=\|W\|_2^2$. This test follows by approximation in $L^1$
by Schwartz functions of bandwidth strictly below one, as in
Theorem~\ref{thm:real-limit}, since $F-W$ is bounded.
By lower semicontinuity of the period energies on expanding
intervals we obtain
\[
 I\le \frac{\|W\|_1^2}{\|W\|_2^2}=\|W\|_2^2
 \le C(1)=C_{\rm H}<I ,
\]
where the last inequality is Theorem~\ref{thm:separation}.
This proves positivity also at the endpoint. If the uniform
lower bound failed, a sequence with scaled difference tending
to zero would admit just such a profile after extraction, a
contradiction.
\end{proof}

\section{Sharp pressure bounds for two moving endpoints}
\label{sec:rank-pressure}

Until now the upper endpoint has been the degree. What changes
if we measure modes above the degree too? Put
\[
 D_{k,L}(q)=\inf_{f\in\mathcal A_k}\sum_{j=1-q}^L |c_j(f)|^2,
 \quad 1\le q\le k\le L,\qquad d=L-k+1 .
\]
Thus $D_{k,k}(q)=W_k(q)$. The infimum is unchanged by relaxation
even for $L=\infty$, by continuity of Fourier projection in $L^2$.
For finite $L$ write $n=k+q+d$, $N=n-1$. The extra $d-1$
frequencies let us replace the single analytic factor of
Proposition~\ref{prop:phase-bound} by a space of dimension $d$.

\begin{proposition}[Uniform order]\label{prop:two-ends}
With $h=\min(d,k)$ and $p=k+q+h$,
\[
 \frac{9q^2h}{2p^3}\le D_{k,L}(q)\le
             \frac{8\pi^2q^2h}{3p^3}.
\]
\end{proposition}
\begin{proof}
\textbf{The invariant space.}
We give the trace argument first for $q=1$, $L<\infty$.
Write $M=L+1$, $E_L=\sum_{j=0}^L |c_j(f)|^2$ and $z=e^{it}$.
Work initially with a smooth increasing lift $\phi$.
As in Proposition~\ref{prop:phase-bound}, choose a smooth
zero-free analytic factor $\Phi$ with boundary argument
$(kt-\phi(t))/2$, by taking this smooth periodic function as
the imaginary part of its holomorphic logarithm. Thus
$f\Phi=z^k\overline\Phi$ on the circle. The antiunitary
involution $Ju=z^L\bar f\bar u$ of $L^2$ preserves
\[
 V=\Phi\,\operatorname{span}\{1,z,\ldots,z^{d-1}\}
\]
by reversing the powers. For an orthonormal basis $u_i$ of $V$ put
$\rho=\sum_i|u_i|^2$. The total first moment is basis independent.
By differentiating $Ju_i$ and adding the moment for the original
basis, we get
\[
 2\sum_i\sum_{j\ge0}j|\widehat u_i(j)|^2
  =\int (L-\phi')\rho\,dm\le Ld .
\]

\textbf{Two projections.}
Let $P_a$ project onto the powers $0,\ldots,a-1$ and set
$A=P_a$, $B=JP_bJ$ for $a+b=M+1$. The sum of squares of the
positive eigenvalues of $A+B-I$ equals $\|AB\|_{\mathrm{HS}}^2$.
Indeed take orthonormal bases of the two ranges in which the
cross Gram matrix is diagonal rectangular, with singular
values $\sigma$. Each paired span with $0<\sigma<1$ gives
eigenvalues $\pm\sigma$ by adding and subtracting the two
unit vectors. Common directions give $1$, orthogonal unpaired
directions give zero, and the remaining complement gives $-1$.
Hence by Hilbert--Schmidt Cauchy--Schwarz with the projection onto $V$,
\[
 \operatorname{tr}_V(A+B-I)
 \le\sqrt d\,\|AB\|_{\mathrm{HS}}
 =\left(d\sum_{0\le i<a,\,0\le j<b}|c_{L-i-j}|^2\right)^{1/2}
 \le\sqrt{d\min(a,b)E_L}.
\]
Here the trace denotes the trace of the compression. Sum over
$a=1,\ldots,M$. The $B$ terms have the same total trace as
the $A$ terms by invariance of $V$. Thus the left side sums to
\[
 2\sum_i\sum_{j\ge0}(M-j)_+|\widehat u_i(j)|^2-Md
 \ \ge\ Md-Ld=d ,
\]
where the $i$ sum runs over the chosen basis. For general $q$, truncate at $k+h-1$ and apply the same
two projections to $z^{q-1}f$. This has
degree $k+q-1$, measured modes $0,\ldots,p-2$, and speed at
least $q-1$ for smooth lifts. Hence twice the total first
moment is at most $(p-2-(q-1))h$. The summed trace is at least
$qh$. Thus for measured energy $E$,
\[
 qh\le\sqrt{hE}\sum_{a=1}^{p-1}\sqrt{\min(a,p-a)}
 \le\sqrt{hE}\,\sqrt2 p^{3/2}/3 ,
\]
using the trapezoidal inequality for a concave function.
Approximation gives the lower bound.

For $d\le k$ take $n$ equal cells with the values of $z^{-q}$
at their midpoints. Its frequencies are $-q+jn$, hence the
window is empty. Replace $d$ disjoint adjacent pairs by their
common backward angular midpoints. The cyclic center gaps in
cell units are $1,3/2$ or $2$, and $2q<n$. Thus the forward
increments are positive with sum $n-d-q=k$ turns. By projection
the cost is at most $8d\sin^2(\pi q/(2n))/n\le2\pi^2dq^2/n^3$.
For $d\ge k$ sample $z^{-q}$ at the midpoints of $k+q$ cells.
This gives degree $k$ and the squared distance to $z^{-q}$ is
at most $\pi^2q^2/(3(k+q)^2)$ by integrating the squared angle
error. Use $(2k+q)^3\le8k(k+q)^2$.
\end{proof}

\begin{theorem}[Two sharp regimes]\label{thm:two-ends}
For finite $L$ one has
\begin{equation}\label{eq:rank-lower}
 \frac{n^3D_{k,L}(q)}{dq^2}
 \ge \frac{27/4}{1+243q/(20n)} .
\end{equation}
Suppose $k\to\infty$, $q=o(k)$, $d\to\infty$ and
$d/n\to\beta\in[0,1/2]$. Then
\[
 \lim\frac{n^3D_{k,L}(q)}{dq^2}=
 \begin{cases}
  27/4,&0\le\beta\le1/3,\\[2pt]
  1/(\beta(1-\beta)^2),&1/3\le\beta\le1/2 .
 \end{cases}
\]
In particular for $q=o(k)$, $1<A\le2$ and $L=\lfloor Ak\rfloor$,
\[
 \lim\frac{k^2 D_{k,L}(q)}{q^2}
 =\begin{cases}
  27(A-1)/(4A^3),&1<A\le3/2,\\
  1,&3/2\le A\le2 .
 \end{cases}
\]
\end{theorem}

\subsection{Pressure as a sum over a projection}

It suffices for the lower bound to take smooth lifts.
Write $F=z^q f$, $f=e^{i\phi}$, $E=\sum_{r=1}^N|\widehat F(r)|^2$,
and use $dm=dt/(2\pi)$. As in Proposition~\ref{prop:two-ends},
let $\Phi$ have boundary phase $(kt-\phi)/2$ and let $P$
project onto $V=\Phi\,\operatorname{span}(1,\ldots,z^{d-1})$.
For any orthonormal basis $u_1,\ldots,u_d$ of $V$ put
\[
 \rho=\sum_j|u_j|^2,\qquad
 D_F(x)=\int\frac{|F(x)-F(y)|^2}{|e^{ix}-e^{iy}|^2}\,dm(y),
 \qquad \Pi=\int\rho D_F\,dm.
\]
Every $u\in V$ has frequencies $\ge0$ and $Fu$ has frequencies
$\le N$, by $F\Phi=z^{k+q}\overline\Phi$.
For the harmonic extension $Y$ of $F$, the boundary real part
of $2\bar F z\partial_z Y$ is $D_F+q+\phi'$ by radial and
tangential differentiation as in Lemma~\ref{lem:window-pressure}.
Integration against $\rho$ now gives
\begin{equation}\label{eq:rank-pressure}
 qd+\Pi\le2\Re\sum_{r=1}^N r\widehat F(r)
         \overline{\widehat{F\rho}(r)}
 \le2\sqrt E\left(\sum_{r=1}^N r^2|\widehat{F\rho}(r)|^2\right)^{1/2}.
\end{equation}
For $B=FP$ (multiplication on the left), the matrix in the
bilateral Fourier basis has entries only at $i\le N$, $j\ge0$.
The sum of its diagonal $i-j=r$ is $\widehat{F\rho}(r)$.
There are at most $n-r$ entries for $1\le r<n$. Thus, putting
$w(s)=s^2(1-s)$ on $[0,1]$ and zero otherwise,
\[
 n^{-3}\sum_{r=1}^N r^2|\widehat{F\rho}(r)|^2
 \le\sum_{i,j}w((i-j)/n)|B_{ij}|^2 =: \mathcal J(B).
\]
In particular $\Pi=O(qd)$ whenever $E=O(dq^2/n^3)$, since
$\|B\|_{\mathrm{HS}}^2=d$.

\paragraph{Removing the phase without truncating the basis.}
With $K(t)=\sum_r w(r/n)e^{-irt}$, the expression for
$\mathcal J(B)$ is
\[
 \iiint K(t) F(x+t)\overline{F(x)}
       P(x+t,y+t)\overline{P(x,y)}\,dm(x)\,dm(y)\,dm(t),
\]
where $P(x,y)=\sum_j u_j(x)\overline{u_j(y)}$.
This follows by Fourier orthogonality. Removing the two factors
of $F$ gives $\mathcal J(P)$. Using the squared row norms
$\rho$ and Cauchy--Schwarz first in $y$, then in $(x,t)$,
\[
 \begin{aligned}
 |\mathcal J(B)-\mathcal J(P)|
 &\le\iint |K(t)|\,|F(x+t)-F(x)|\sqrt{\rho(x+t)\rho(x)}
                \,dm(x)\,dm(t)\\
 &\le\sqrt{\Pi d}\,\|(1-z)K\|_2
 \le\sqrt{2\Pi d/(15n)} .
 \end{aligned}
\]
For the last bound apply Parseval to first differences of
$w(r/n)$, and use $\int_0^1|w'|^2=2/15$.

\subsection{Two estimates for the off-diagonal entries}

For $1/2\le a\le2/3$ let $g_a$ be the continuous mean-zero
triangular wave of period $2a$, with slope $1$ on $[0,a]$
and $-1$ on $[a,2a]$. Denote period average by brackets.
For $0\le x\le a$,
\[
 U_a(x)=\langle(g_a(t+x)-g_a(t))^2\rangle
       =x^2(1-2x/(3a)).
\]
Indeed the increment has modulus $x$ except on a fraction $x/a$
where it is uniform on $[-x,x]$. The function $U_a$ is even
and $2a$-periodic. For every $x\in[0,1]$,
\begin{equation}\label{eq:tent-majorant}
 w(x)\le a(2-3a)x+3(2a-1)U_a(x).
\end{equation}
On $[0,a]$ the surplus is $(2-3a)x(a-x)^2/a$. At $a+y\le1$
the surplus equals that at $a-y$ plus $2y^3$.

If $Q$ is a positive contraction of trace at most $d$, put
$G_t=\operatorname{diag}(g_a(t+j/n))$. Then
\[
 \sum_{i>j} U_a((i-j)/n)|Q_{ij}|^2
  =\tfrac12\langle\|QG_t-G_tQ\|_{\mathrm{HS}}^2\rangle
  \le d a^2/12 .
\]
In fact the half square equals
$\operatorname{tr}(Q^2G_t^2)-\operatorname{tr}(QG_tQG_t)$.
The subtracted term is the squared Hilbert--Schmidt norm of
$Q^{1/2}G_tQ^{1/2}$, and $\langle g_a^2\rangle=a^2/12$.
At $a=2/3$ the linear term in \eqref{eq:tent-majorant} vanishes
and $U_a$ majorizes $w$ also beyond one. Thus $\mathcal J(P)\le d/27$.
With $x=\Pi/(qd)$, \eqref{eq:rank-pressure} gives
\[
 \frac{n^3 E}{dq^2}\ge\frac{27}4
     \frac{(1+x)^2}{1+27\sqrt{2qx/(15n)}}
 \ge \frac{27/4}{1+243q/(20n)}
\]
by $b\sqrt{x}\le2x+b^2/8$. This proves \eqref{eq:rank-lower}.

\paragraph{The gain from cuts.}
Suppose now $d/n\to\beta\in[1/3,1/2]$, $q=o(k)$.
It suffices to consider $E=O(dq^2/n^3)$ by
Proposition~\ref{prop:two-ends}. Compress $P$ to indices
$0,\ldots,n-1$ to obtain $Q$. The sum of the diagonal entries
discarded is $o(d)$. To see this, for each $u_j$ apply a
divided-difference estimate using the vanishing of the modes
of $Fu_j$ above $N$.
Explicitly, the coefficient of order $l\ge N$ in $v$ of
$(F(z)-F(v))u_j(v)/(v-z)$ is
$F(z)\sum_{r>l}\widehat u_j(r)z^{r-l-1}$, by the coefficient
recursion and square summability. Summing its squared norm gives
\[
 \sum_{r>N}(r-N)P_{rr}\le\Pi=O(qd).
\]
Since $P_{rr}\le1$, splitting at $N+\lceil\sqrt{qd}\rceil$
gives a tail of order $\sqrt{qd}=o(d)$. By the projection
identity $\sum_j|P_{ij}|^2=P_{ii}$ the loss
$\mathcal J(P)-\mathcal J(Q)$ is also $o(d)$.

Every rectangular block across a cut after $l$ indices has
rank at most $\min(l,n-l,d)$ and norm at most $1/2$ since
subtracting $I/2$ leaves it unchanged. Summing its squared
Hilbert--Schmidt norm over cuts gives
\[
 \sum_{i>j}\frac{i-j}{n}|Q_{ij}|^2
 \le\frac1{4n}\sum_{l=1}^{n-1}\min(l,n-l,d)
 =\frac{d(1-\beta)}4+o(d).
\]
Use \eqref{eq:tent-majorant} at $a=1-\beta$. The preceding
two estimates yield
\[
 \mathcal J(B)\le
 d\left[\frac{a^2(2-3a)}4+\frac{3(2a-1)a^2}{12}\right]+o(d)
 =\frac{da^2(1-a)}4+o(d).
\]
Equation~\eqref{eq:rank-pressure} proves the second lower bound.

\subsection{A short block of longer cells}\label{sec:upper-cutoff-block}
For $d=o(k)$ a trial attaining the lower constant must suppress
leakage from the first unmeasured harmonic. We replace three
unit cells by two equal cells repeatedly in a single block
and adjust the exterior grid.

\begin{theorem}\label{thm:upper-cutoff-block}
Along every sequence with $k\to\infty$, $d\to\infty$,
$d=o(k)$ and $1\le q=o(k)$,
\[
 \limsup \frac{k^3 D_{k,k+d-1}(q)}{d q^2}\le\frac{27}{4}.
\]
\end{theorem}
\begin{proof}
Use the line transform $\widehat h(s)=\int h(x)e^{-2\pi isx}\,dx$
and $I=(0,1)$. Fix $\epsilon>0$. We first choose real
$\theta\in C_c^\infty(\R\setminus\bar I)$, extended by zero, with
\[
 B=1_{I^c}e^{2\pi i\theta}-1,\qquad
 \int_{-\infty}^0|\widehat B(s)|^2\,ds<\epsilon^2 .
\]
Indeed $U(z)=\exp(ia\log((z-1)/z))$ with $a>0$ and argument
in $(0,\pi)$ in the upper half-plane has boundary modulus
$e^{-\pi a}$ on $I$ and one outside. The function $U-1$ has no
negative frequencies. It is bounded and $O_a(1/|z|)$ at infinity,
so one can close a horizontal contour upwards at negative
frequencies and pass to the boundary in $L^2$. Choose $a$ large.
Outside $I$ take $2\pi\theta$ equal to the argument given by
this logarithm and cut it off smoothly near the endpoints
and at infinity. The resulting $B$ approximates $U-1$ in $L^2$
to within $\epsilon$, since the error on $I$ is $e^{-\pi a}$
and the argument at infinity is $O_a(1/|x|)$.

All
constants below may depend on this fixed choice.

\paragraph{The grid and the winding.}
Put $M=3d$ and $n=k+q+d$, so $L+q=n-1$.
First work on the line. On $[0,M]$ use the grid
$3j/2$ for $0\le j\le 2d$. Outside this interval use the points
where $y(x)=x+\theta(x/M)$ is an integer. The two endpoints
are counted once each. For large $d$, $1/2\le y'\le 3/2$,
and $y$ is the identity near both endpoints and outside
$[-RM,RM]$ for a fixed $R>2$. Let $a(x)$ be the midpoint
of the grid cell containing $x$, using left-closed cells, and put
\[
 p(x)=\tfrac12-\{x\},\qquad b(x)=x+p(x),\qquad
 u(x)=a(x)-b(x).
\]
Every cell has length at most two. Thus $u$ is bounded and,
enlarging $R$ if needed, supported in $[-RM,RM]$.

Use the period $[-\lfloor n/2\rfloor,n-\lfloor n/2\rfloor)$
in the variable $x=nt/(2\pi)$, taking $n>2RM+4$.
Both ends have unchanged unit cells. Repeat this part of the grid
by translation through $n$ and denote the resulting midpoints by
$a_n(x)$, so $a_n(x+n)=a_n(x)+n$ and $a_n=a$ on the chosen period.
The exterior has $n-M$ cells since $y$ fixes all four endpoints
of the two exterior intervals. There are $n-M+2d=n-d$ cells
in total. Put
\[
 f(t)=e^{-2\pi iq a_n(x)/n},\qquad f_0(t)=e^{-2\pi iq b(x)/n}.
\]
Across each jump, including the seam, the increase $\Delta a_n$
of the midpoint is positive and at most two. For $2q<n$ the
forward jump fractions $1-q\Delta a_n/n$ lie in $(0,1)$.
Their sum is $(n-d)-q=k$. Smooth approximation of this lift
at fixed parameters preserves the infimum bound as in
Section~\ref{sec:relax}. The shift through
one unit of $x$ multiplies $f_0$ by $e^{-2\pi iq/n}$, so its
frequencies are congruent to $-q$ modulo $n$. None are measured.

\paragraph{Uniform passage to the line.}
On the chosen period $a-x$ and $b-x$ are bounded by one.
Factoring out $e^{-iqt}$ before Taylor expansion gives
\[
 f-f_0=e^{-iqt}\left(-\frac{2\pi iq}{n}u(x)+h(x)\right),
 \qquad |h(x)|\le C(q/n)^2 1_{[-RM,RM]}(x).
\]
The line function $u$ is used only on this period. For
$1-q\le j\le L$ the linear coefficients are
$-2\pi iq\,\widehat u((j+q)/n)/n^2$. The full normalized
$L^2$ norms of the linear term and the remainder are respectively
$O((q/n)\sqrt{M/n})$ and $O((q/n)^2\sqrt{M/n})$.
Projection and Cauchy--Schwarz therefore give
\[
 \frac{n^3}{Mq^2}\sum_{j=1-q}^L |c_j(f)|^2
 =\frac{4\pi^2}{Mn}\sum_{\ell=1}^{n-1}|\widehat u(\ell/n)|^2
 +O(q/n).
\]
For $G=|\widehat u|^2$, Plancherel gives
$\|G'\|_1\le4\pi\|u\|_2\|xu\|_2=O(M^2)$ and
$G(0)\le\|u\|_1^2=O(M^2)$. The left Riemann sum on $[0,1]$
has error at most $\|G'\|_1/n$, and dropping its first sample
costs $G(0)/n$. Consequently
\begin{equation}\label{eq:block-line}
 \frac{n^3}{Mq^2}\sum_{j=1-q}^L |c_j(f)|^2
 =\frac{4\pi^2}{M}\int_0^1|\widehat u(s)|^2\,ds
 +O\big((M+q)/n\big).
\end{equation}

\paragraph{The two contributing frequencies.}
On $[0,M)$ we have $a(x)-x=\tfrac32p(2x/3)$. On an exterior cell
$[l,r)$ one has $y(r)=y(l)+1$, whence
\[
 a(x)-x-p(y(x))
 =\theta(x/M)-\tfrac12\big(\theta(l/M)+\theta(r/M)\big)
 =O(M^{-1}).
\]
This difference vanishes off $[-RM,RM]$. With $v=x/M$ it follows
that in $L^2(\R)$, up to an error $O(M^{-1/2})$, $u$ equals
\[
 \tfrac32 1_I(v)p(2x/3)+1_{I^c}(v)p(x+\theta(v))-p(x).
\]
Expand $p$ in its period-one Fourier series, with zero mean
and coefficients $p_j=1/(2\pi ij)$ for $j\ne0$. At each
nonzero index $j$ the two terms after grouping are
\[
 \tfrac32 p_j 1_I(v)e^{2\pi i(2j/3)x},
 \qquad p_j\big(1_{I^c}(v)e^{2\pi ij\theta(v)}-1\big)e^{2\pi ijx}.
\]
For a finite truncation, a term $A(x/M)e^{2\pi i\nu x}$
has transform $M\widehat A(M(s-\nu))$. After division by $M$
its squared norm on $[0,1]$ tends to $\|A\|_2^2$ for
$0<\nu<1$, to $\int_{-\infty}^0|\widehat A|^2$ for $\nu=1$,
and to zero outside $[0,1]$. There is no zero frequency.
Distinct frequencies have vanishing normalized cross terms
by approximating their transformed envelopes in $L^2$ by
compactly supported functions. Coincident frequencies can be
grouped first. Only $2/3$ and $1$ contribute, both from $j=1$.

To pass to the full series, the combined truncation error
vanishes off $[-RM,RM]$ since the two exterior copies there
cancel. On this interval its squared norm divided by $M$ is
bounded by a constant times the periodic mean square tail of
$p$, by change of variables using $y'\ge1/2$ and the constant
slope $2/3$ in the block. The same estimate holds after band
projection. Hence
\[
 \lim_{d\to\infty}\frac{4\pi^2}{M}\int_0^1|\widehat u(s)|^2\,ds
 =\frac94+\int_{-\infty}^0|\widehat B(s)|^2\,ds
 \le\frac94+\epsilon^2 .
\]
Since $M/d=3$ and $k/n\to1$, \eqref{eq:block-line} gives the
joint bound on sending $\epsilon$ to zero. The same estimate
allows $k\to\infty$ first at $q=1$ and any sufficiently large
fixed $d$, followed by $d\to\infty$. This proves the upper estimate.
\end{proof}

\subsection{Trials attaining the two bounds for positive limiting ratios}

For $\beta=0$ the upper bound follows from
Theorem~\ref{thm:upper-cutoff-block}. For $1/3\le\beta\le1/2$
let $m=\max(n-d,\lceil n/2\rceil)$. Sample $z^{-q}$ at
midpoints of $m$ equal cells. The measured frequencies satisfy
$1\le j+q<n$, so only $j=m-q$ contributes. Its coefficient
has modulus
\[
 \frac{\sin(\pi q/m)}{\pi(1-q/m)}\sim q/m .
\]
When $m>n-d$, merge $m-(n-d)=o(n)$ disjoint adjacent pairs
into their backward midpoints. The squared change in norm is
$O((m-n+d)q^2/m^3)=o(q^2/n^2)$ and the new degree is
$m-(m-n+d)-q=k$ as in Proposition~\ref{prop:two-ends}.
Thus the scaled upper bound is $1/(\beta(1-\beta)^2)$.

It remains to treat $0<\beta<1/3$. The interval of length $3d$
from Section~\ref{sec:upper-cutoff-block} now occupies a positive
fraction of the period. We give the periodic replacement of its
exterior phase. Use $y=x/n=t/(2\pi)$ on the unit circle,
$I=(0,3\beta)$ and $I_n=(0,3d/n)$. For every $\epsilon>0$
there is a smooth real $\theta$ supported compactly in
$(3\beta,1)$ such that
\begin{equation}\label{eq:rank-mask}
 \sum_{j<0}|\widehat{1_{I^c}e^{2\pi i\theta}}(j)|^2<\epsilon^2 .
\end{equation}
Indeed take the bounded analytic function
\[
 H(z)=\exp\left(-b\int_I
          \frac{e^{2\pi is}+z}{e^{2\pi is}-z}\,ds\right),\qquad b>0.
\]
Its boundary modulus is $e^{-b}$ on $I$ and one outside by the
Poisson formula. The boundary limits exist away from the endpoints
by integration of the kernel (a difference of logarithms plus a
constant). They have no negative coefficients by dominated
convergence. Take $b$ large and cut off the smooth argument on
the open complement near both ends. The resulting masked phase
approximates $H$ in $L^2$, proving \eqref{eq:rank-mask}.

Use cells of length $3/2$ in $0\le x<3d$ and the exterior
grid $x+\theta(x/n)\in\mathbb Z$ through $n$. The phase vanishes
near both seams for all sufficiently large $n$. As before there
are $n-d$ cells and the midpoint values $e^{-2\pi iq a_n(x)/n}$
give winding $k$. With $p(x)=1/2-\{x\}$, in the unit variable $y$
one has
\[
 a_n(ny)-ny=
 \tfrac32 1_{I_n}(y)p(2ny/3)
 +1_{I_n^c}(y)p(ny+\theta(y))+O(1/n)
\]
by the exterior midpoint calculation. Multiplication by $z^q$
and Taylor expansion reduce the energy times $n^2/q^2$ to
$4\pi^2$ times the squared norm of the projection of this
expression onto $1,\ldots,n-1$, up to $o(1)$.

We may replace $I_n$ by $I$ at vanishing $L^2$ cost and first
truncate the Fourier series of $p$ at any fixed order. The
$L^2$ tails vanish uniformly as the truncation increases by
change of variable, since both slopes are comparable to $n$.
For the interior block each nonzero harmonic $j$ has frequency
$2jn/3$. Rounding this to the nearest integer leaves a factor
$e^{2\pi i\delta y}$ with $|\delta|\le1/2$, a compact family
of envelopes in $L^2(0,1)$ after multiplication by $1_I$.
Its Fourier tails are uniformly small by compactness. Thus
only $j=1$ survives, with full norm. For the exterior each
harmonic is centered at $jn$. Only $j=1$ can contribute, and
its surviving envelope is exactly the negative projection in
\eqref{eq:rank-mask} in the limit. The two retained centers
separate by order $n$, hence their cross term tends to zero
by the same tail bound. Since $|p_1|=1/(2\pi)$, we conclude
\[
 \limsup n^2D_{k,L}(q)/q^2\le\tfrac94|I|+\epsilon^2
                         =\tfrac{27}4\beta+\epsilon^2.
\]
Let $\epsilon$ decrease to zero. This completes the proof of
Theorem~\ref{thm:two-ends}.

In particular the coefficient for $L=\lfloor Ak\rfloor$
is continuously differentiable through $A=3/2$ but has a jump
in its second derivative there. The argument leaves open the
sharp law for $A>2$ and the individual constants for fixed
$d>1$.

\subsection{Breaking regular spacing above the second cutoff}
\label{sec:sidebands}

The second regime in Theorem~\ref{thm:two-ends} cannot simply
be extended by summing the visible harmonics of the regular grid.

\begin{proposition}\label{prop:sidebands}
For any integer $m\ge2$ and $m<A<m+1/2$, if $q=o(k)$ and
$L=\lfloor Ak\rfloor$, then
\[
 \limsup_{k\to\infty}\frac{k^2 D_{k,L}(q)}{q^2}
 <\sum_{j=1}^m j^{-2}.
\]
The right side is the limit for the equal-cell trial.
\end{proposition}
\begin{proof}
Choose an integer $R$ with $RA\notin\mathbb Z$ and an integer
$l$ with $A-m<t=l/R<1/2$. This is possible by taking $R$
arbitrarily large outside the multiples of the denominator
when $A$ is rational. Perturb both the positions and weights
of an $R$-periodic grid by
\[
 x_j=j+\epsilon\cos(2\pi tj),\qquad
 w_j=1+\epsilon b\sin(2\pi tj).
\]
Here $b$ is fixed and $\epsilon>0$ sufficiently small. The nodes
are strictly ordered, $w_j>0$, and the weight per period is $R$.
Let $u$ be the mean-zero periodic primitive of the measure
$\sum_j w_j\delta_{x_j}-dx$.

Set $p=k+q$ and work on $[\epsilon,\epsilon+p)$ in the variable
$x=p\theta/(2\pi)$. Use $\lfloor p/R\rfloor$ full periods and
fill the remaining integer length by unit intervals with unit
weights at their left ends. Call the resulting periodic primitive
$u_p$, choosing it equal to $u$ on the full periods and
continuing with the specified jumps and slope $-1$. The last
piece has zero net increment including its left jump, and
$u_p$ is uniformly bounded. Therefore
\[
 f(\theta)=\exp(-2\pi i q(x+u_p(x))/p)
\]
is a staircase with $p$ jumps of forward fractions $1-qw_j/p$
(using $w_j=1$ on the fill). They are positive for large $p$
and sum to $k$.

After multiplying by $e^{iq\theta}$, expand to first order in
$q/p$. The remainder has normalized $L^2$ norm $O((q/p)^2)$.
The constant term is unmeasured, and replacing $u_p$ by $u$
costs $O_R(p^{-1/2})$ in normalized norm before the linear factor.
The frequencies of $u$ are $y\in R^{-1}\mathbb Z$. Its coefficient
at $y\ne0$ is $\mu_y/(2\pi i y)$, with
\[
 \mu_y=R^{-1}\sum_{j=0}^{R-1} w_j e^{-2\pi i y x_j}.
\]
Thus
\[
 \lim_{k\to\infty}\frac{k^2 E}{q^2}
       =\sum_{0<y<A}|\mu_y/y|^2
\]
where $E$ is the measured energy. Indeed truncate the periodic
series in $L^2$, with the same tail bound up to a bounded
factor on the longer interval by periodicity. Each fixed
harmonic is centered at index $py$ with bounded rounding
error, exactly as for the interior harmonics in
Section~\ref{sec:rank-pressure}. Distinct centers separate,
the mean is zero and $RA\notin\mathbb Z$ excludes the upper
edge. At $\epsilon=0$ only the integers contribute and $f$
is regular.

For an integer $1\le j\le m$, averaging the expansion gives
$\mu_j=1-\pi^2j^2\epsilon^2+O(\epsilon^3)$ since the sampled
cosine has mean square $1/2$ and mean product with the sine
zero. At nonintegers the only first-order contributions are
congruent to $t$ or $-t$ modulo one. Reflecting the latter
to negative frequencies preserves moduli and gives the list
$y=j+t$, $-m\le j<m$, by the choice of $t$. At these points
$\mu_y=-i\epsilon(b+2\pi y)/2+O(\epsilon^2)$.
The $2m$ constant squares $\pi^2\epsilon^2$ cancel the integer
loss. The change in the sum is therefore
\[
 \epsilon^2\left(\pi b\sum_{j=-m}^{m-1}\frac1{j+t}
      +\frac{b^2}4\sum_{j=-m}^{m-1}\frac1{(j+t)^2}\right)
      +O(\epsilon^3).
\]
The first sum is positive by pairing $j$ with $-j-1$ for
$j\ge0$. Fix a sufficiently small negative $b$ and then
a sufficiently small positive $\epsilon$ to get the strict gain.
\end{proof}

\section{Weighted one-sided windows}\label{sec:weights}

Return to $q=1$, so $n=k+2$ and $N=n-1$. Charge the coefficient
$c_{r-1}(f)$ a positive cost $\omega_r$ which may depend on $k$. Put
\[
 E_\omega(f)=\sum_{r=1}^N \omega_r|c_{r-1}(f)|^2,\qquad
 \delta_\omega=\inf_{f\in\mathcal A_k} E_\omega(f),\qquad
 M=\sum_{r=1}^N r^2/\omega_r,\qquad p_r=\frac{r^2}{M \omega_r}.
\]
Thus $p_r$ are probabilities. For vectors indexed by $0,\ldots,N$
and extended by zero write
\[
 b_r(v)=\sum_j v_{j+r}\bar v_j,\qquad
 L=\max_{\|v\|_2=1}\sum_{r=1}^N p_r|b_r(v)|^2 .
\]
The dimension in this maximum matters when the mass of the
reciprocal costs is concentrated at a few indices.

\begin{theorem}[Weighted Toeplitz comparison]\label{thm:weighted-toeplitz}
Fix $c,C>0$. Uniformly for arrays satisfying
$L\ge c$ and $\sum_{r=1}^N p_r/r\le C/n$,
\[
                    4ML\delta_\omega=1+O_{c,C}(n^{-1/6}).
\]
\end{theorem}
\begin{proof}
We first realize a prescribed coefficient direction by adjusting
the Toeplitz moments. The lower bound will follow by smoothing
the pressure identity from Lemma~\ref{lem:window-pressure}.

\paragraph{Prescribing the direction of the coefficients.}
Choose a nonnegative maximizer $v$ by taking moduli. For complex
lags $t=(t_r)_{r=1}^N$ let $D(t)$ be the Hermitian Toeplitz matrix
with zero diagonal and lower lags $t_r$. Set
\[
 t_r^0=-p_r b_r(v)/(2L),\qquad h(t)=-\lambda_{\min}(D(t)).
\]
Then $h(t^0)=1$. Indeed for unit $y$,
$-y^*D(t^0)y=L^{-1}\Re\sum p_r b_r(v)\overline{b_r(y)}\le1$
with equality at $v$. An absolute Taylor error in $E_\omega$ could
exceed the predicted minimum. We correct the lags before forming
the staircase, on the closed ball
\[
                  \|((t_r-t_r^0)/r)_{r=1}^N\|_2\le B/n^2 .
\]
For fixed $B$ we have $|h(t)-1|\le2\sum|t_r-t_r^0|=O(B/\sqrt n)$.
For large $n$, $I+D(t)/h(t)$ is positive semidefinite and singular.
By Lemma~\ref{lem:window-gram} its unique representing probability
$\mu_t$ has at most $N$ atoms. It depends weakly continuously on
$t$ by compactness and uniqueness. Its mean-zero phase $\psi_t$,
defined by $d\psi_t=2\pi d\mu_t-d\theta$, depends continuously in
$L^2$ by Parseval since $ir\widehat\psi_t(r)=\widehat\mu_t(r)$
and $|\widehat\mu_t(r)|\le1$. The map
$f(e^{i\theta})=e^{-i(\theta+\psi_t(\theta))}$ is relaxed of
degree $k$. Use forward jumps $2\pi(1-\mu_t\{\theta\})$ at the
atoms and add full turns at unused sites to reach $N$ sites.

By Cauchy--Schwarz on the ball,
\[
 \sum_{r=1}^N|\widehat\psi_t(r)|
 \le h(t)^{-1}\left(\sum_{r=1}^N p_r/(2Lr)+B n^{-3/2}\right).
\]
Lemma~\ref{lem:window-gram}
therefore gives $\|\psi_t\|_\infty\le C_0/n$, where $C_0$ depends
only on $c,C$ once $n$ is large depending on $B,c,C$.
Put $R_t=e^{-i\psi_t}-1+i\psi_t$. By Parseval the continuous map
\[
 t\longmapsto t^0+h(t)(r\widehat R_t(r))_{r=1}^N
\]
preserves the ball for $B>C_0^2$, since $|R_t|\le C_0^2/(2n^2)$.
At a Brouwer fixed point,
$c_{r-1}(f)=-t_r/(rh(t))+\widehat R_t(r)=-t_r^0/(rh(t))$.
Thus $4ML\delta_\omega\le h(t)^{-2}=1+O(n^{-1/2})$.

\paragraph{The angle in the pressure identity.}
By approximation it suffices to treat the finite staircases of
Lemma~\ref{lem:window-pressure} with $M E_\omega(f)=O_{c,C}(1)$.
Use its $F=zf$, $P$, $T$, and $\Pi$, and put $d\mu=|P|^2dm$.
Then $\|T\|\le\sum r|\widehat F(r)|\le\sqrt{M E_\omega(f)}$, so
$1+\Pi=2\Re\langle TP,FP\rangle$ gives $\Pi=O(1)$. We claim
\begin{equation}\label{eq:weighted-angle}
 \sqrt{1-|\langle P,FP\rangle|^2}\le\Pi+O(n^{-1/6}).
\end{equation}
Let $F_t$ denote Poisson smoothing at radius $t=1-n^{-1/3}$,
and set $s=1-n^{-2/3}$. By Cauchy--Schwarz,
\[
 \sum_{r=1}^N|\widehat F(r)|
 \le\sqrt{M E_\omega(f)}\left(\sum_{r=1}^N p_r/r^2\right)^{1/2}
 =O(n^{-1/2}).
\]
The higher positive modes of $F_s$ have absolute sum at most
$s^n/(1-s)$. Removing all positive modes from $F_s$ and dividing
by $1+O(n^{-1/2})$ gives $H(\bar z)$ on the circle, with $H$
analytic and bounded by one on the disk. For $\tau=t/s$ we have
$V(z)=H(\tau\bar z)=F_t(z)+O(n^{-1/2})$ uniformly.

The Poisson average at $tz$ of $|F(\cdot)-F(z)|^2$ equals
$1-|F_t(z)|^2+|F_t(z)-F(z)|^2$. The Poisson kernel at $\zeta$
is at most $(1-t^2)/(t|\zeta-z|^2)$. Integrating against $\mu$
gives $\|V-F\|_{L^2(\mu)}=O(n^{-1/6})$ and, for
$D(z)=(1-|V(z)|^2)/(1-\tau^2)$,
\[
 \int D\,d\mu\le\frac{1-t^2}{t(1-\tau^2)}\Pi+
                   O\big(n^{-1/2}/(1-\tau^2)\big)
               \le\Pi+O(n^{-1/6}).
\]
Schwarz--Pick gives $|V(z)-V(w)|^2\le\tau^2|z-w|^2D(z)D(w)$
by cross multiplication. Integrating against $d\mu(z)d\mu(w)/2$
bounds the variance of $V$ by
$\tau^2((\int D\,d\mu)^2-|\int zD(z)\,d\mu(z)|^2)$.
The square root of the variance is the distance to the constants
in $L^2(\mu)$, proving \eqref{eq:weighted-angle}.

For any operator of numerical radius $w(T)=\sup_{\|u\|=1}
|\langle Tu,u\rangle|$ and unit vectors $x,y$,
\[
 |\langle Tx,y\rangle|\le
 w(T)\big(1+\sqrt{1-|\langle x,y\rangle|^2}\big).
\]
Indeed rotate $y$ to make the inner product nonnegative and write
$x=au+bv$, $y=au-bv$ with $u,v$ orthonormal and $a,b\ge0$.
The diagonal terms cost at most $w(T)$ and the cross terms at
most $2ab\,w(T)$ by $\|(T-T^*)/(2i)\|\le w(T)$.
Apply this to $P,FP$ on the circle with $T$ extended by zero.
Weighted Cauchy--Schwarz on the original $n$ entries gives
$w(T)\le\sqrt{M E_\omega(f)L}$. Hence
\[
 1+\Pi\le2\sqrt{M E_\omega(f)L}\,(1+\Pi+O(n^{-1/6})).
\]
Division gives the asserted lower bound.
\end{proof}

\begin{corollary}[Averaging reciprocal costs]\label{cor:array-limit}
Suppose the reciprocal costs $\beta_r=1/\omega_r$ lie in a fixed compact
subinterval of $(0,\infty)$ and $\beta_{\lfloor ns\rfloor}$ tends
weak star in $L^\infty(0,1)$ to $\beta(s)$, assigning any bounded
value on the missing first cell. With $a_u(s)=\int u(x+s)\bar u(x)\,dx$
for zero extensions from $[0,1]$,
\[
 n^3\delta_\omega\longrightarrow
 \left(4\sup_{\|u\|_2=1}\int_0^1s^2\beta(s)|a_u(s)|^2\,ds\right)^{-1}.
\]
In particular fixed periodic costs multiply the unweighted leading
constant by their harmonic mean.
\end{corollary}
\begin{proof}
Here $M\asymp n^3$, $\sum p_r/r=O(1/n)$ and the constant vector
gives $L\gtrsim1$. We show $ML/n^3$ tends to the displayed supremum.
Testing normalized cell averages of a fixed profile gives the lower
limit by uniform convergence of correlations and weak star convergence.
For the reverse inequality take $v\ge0$ as above. Since
$v=-D(t^0)v$ and each entry of the matrix is $O(1/n)$, we have
$v_j=O(n^{-1/2})$. Extract a weak star limit $g$ of the steps with
values $nv_j^2$. For fixed $0<\epsilon<1/2$ and $d=\lfloor\epsilon n\rfloor$
put
\[
                y_j=\left(d^{-1}\sum_{i=0}^{d-1}v_{j-i}^2\right)^{1/2}.
\]
This unit vector satisfies $b_r(y)\ge b_r(v)$ at every lag by
Cauchy--Schwarz followed by summation. Truncating to $n$ entries
costs $O(\sqrt\epsilon)$ in norm and hence in every correlation.
The truncated steps with values $\sqrt n\,y_j$ converge strongly
in $L^2[0,1]$ to $(\epsilon^{-1}\int_{x-\epsilon}^x g)^{1/2}$,
with $g$ extended by zero. Indeed weak star convergence on intervals
and uniform boundedness give pointwise convergence, then dominated
convergence applies. This limit has norm at most one. Testing its
correlations as before bounds the upper limit by the supremum
plus $O(\sqrt\epsilon)$. Let $\epsilon\downarrow0$. Periodic
reciprocals converge weak star to their arithmetic average.
\end{proof}

\begin{corollary}[Interior zeros of the cost]\label{cor:weight-zeros}
Let $\omega_r=\omega((r-1)/k)$ for continuous nonnegative $\omega$ positive at
both endpoints. A sampled zero gives $\delta_\omega=0$. Otherwise
Theorem~\ref{thm:weighted-toeplitz} applies with constants depending
only on $\omega$. In particular, if $a\in(0,1)$ is the only zero and
$\omega(t)\asymp |t-a|^\alpha$ near $a$ for $\alpha>0$, then for
$\rho_k=\operatorname{dist}(ka,\mathbb Z)>0$,
\[
 \delta_\omega^{-1}\asymp_\omega k^{2+\alpha}
           \left(\rho_k^{-\alpha}+\sum_{j=1}^k j^{-\alpha}\right).
\]
\end{corollary}
\begin{proof}
At a sampled zero $j/k$ use $z^j$ with $k-j$ full turns added to
the relaxed lift. Otherwise $M\gtrsim_\omega n^3$, and splitting at a
small fixed fraction of $n$ gives $\sum p_r/r=O_\omega(1/n)$.
The top $\epsilon n$ lags have total mass $O_\omega(\epsilon+1/n)$
for small $\epsilon$, so the constant vector gives $L\gtrsim_\omega1$.
The order formula follows by separating the closest grid point to
$a$ and ranking the remaining distances in a fixed neighborhood,
which are comparable to $j/k$.
\end{proof}

For example take $a=1/2$, odd $k=2q'+1$ and $\omega(a)=0$. Put
$\omega(t)=\exp(-1/|t-a|)$ on the left and $\omega(t)=|t-a|$ on the right.
The nearest left reciprocal is $e^{2k}$ while all others are
$O(e^{2k/3}+k)$, so $p_{q'+1}\to1$. Interchanging sides gives
$p_{q'+2}\to1$. Both lag distributions on $r/n$ converge to the
same point mass. Yet $4M\delta_\omega$ tends respectively to $2$ and
$4$. Indeed at lag $r$ the maximum of $|b_r|$ is
$\cos(\pi/(1+\lceil n/r\rceil))$ by grouping indices into chains
at spacing $r$ and using the sine eigenvectors of the tridiagonal
matrix with off-diagonals $1/2$. The two longest chains have three
and two entries respectively.

\section{What the product identities miss}\label{sec:hall-hierarchy}
The lower bound for $C_{\rm H}$ in Section~\ref{sec:hall-lower}
uses only products with $i+j<2k$. How much can we gain by
retaining more products? Recall that $R_k(B)$ is the infimum
of $kE$ with the identities imposed on $0\le i,j<Bk$.
There are two ways to strengthen this bound. We can enlarge
the square, or we can test angular speed on shorter arcs.
Only the second can close the gap left by the full matrix.

\begin{theorem}[Products and winding]\label{thm:hall-hierarchy}
For every integer $B\ge2$ the limit $\rho_B=\lim_k R_k(B)$
exists. We have
\[
 \gamma\le\rho_2<\rho_3<\cdots,\qquad
 \rho_2<1.028,\qquad \sup_{B\ge2}\rho_B<C_{\rm H},
\]
where $\gamma$ is the constant in Proposition~\ref{prop:hall-split}.
In the full product problem the cost infimum becomes $kW_k(k)$
at each degree if one requires
\[
 (b_{i-j})_{0\le i,j\le L}\succeq0\quad\text{for all }L,\qquad
 b_h=\sum_{i-j=h}(k-i-j)\Phi_i\overline{\Phi_j}.
\]
It is unchanged if all these moments are required to vanish.
\end{theorem}

For a smooth map $g=z^k\bar\Phi/\Phi$ the $b_h$ are the Fourier
coefficients of the angular speed times $|\Phi|^2$. The original
moment bound $b_0\ge0$ tests only the mean. The matrix tests
integrate the same speed against squared moduli of polynomials,
which can concentrate on arbitrarily short arcs.

\paragraph{Proof of Theorem~\ref{thm:hall-hierarchy}.}
By Theorem~\ref{thm:hall-finite-lags}, perturbing a staircase
inside a plateau saves a fixed positive cost even with all
products and any fixed number of prescribed moments. Taking
only $b_0=0$ gives the gap uniformly in $B$.
Theorem~\ref{thm:hall-recovery} recovers a monotone lift from
all the matrix tests, including at zeros of the factor.
Staircases attain the same infimum with every $b_h=0$.

For the square, Theorem~\ref{thm:hall-square} reduces feasibility
to approximation of one squared polynomial.
Theorem~\ref{thm:hall-line-square} gives the limit and the lower
bound $\gamma$ by passage to the line.
Corollary~\ref{cor:hall-strict-squares} proves strict increase,
and Proposition~\ref{prop:hall-line-trial} gives $\rho_2<1.028$.
\hfill$\square$

\paragraph{A test for unit cost.}
The measured triangle alone cannot prove $C_{\rm H}>1$.
Even adding about $k/10$ anti-diagonals leaves its limiting
upper cost below $0.994$ (Theorem~\ref{thm:hall-completion}).
For the square with $B=2$, the strictly increasing line value
of Appendix~\ref{sec:hall-line-square} satisfies $L_2(\rho_2)=3$.
Thus
\[
 L_2(1)\le3\quad\Longleftrightarrow\quad \rho_2\ge1
 \quad\Longrightarrow\quad C_{\rm H}>1 .
\]
Even equality suffices because the gap is strict. An upper
bound on $\rho_2$ gives no upper bound on $C_{\rm H}$.
Theorem~\ref{thm:hall-split-tail} confines any maximizer with
$L_2(1)\ge3$ to a high-frequency share between $1\%$ and $20\%$
of the weighted mass. Appendix~\ref{sec:hall-extremizers} studies these
maximizers. Appendix~\ref{sec:hall-transfer} gives an independent
finite criterion for the stronger assertion $L_2(1)<3$.
The sign of $L_2(1)-3$ remains open.

\section{Conclusion}\label{sec:conclusion}
Theorem~\ref{thm:window-law} connects the one-sided constant $C_1$
and Hall's constant $C_{\rm H}$ through a single strictly increasing
function. Two quantitative questions remain. For $q=o(k)$ the
relative error in the leading term $C_1q^2/k^3$ is $O(q/k)$ by
Theorem~\ref{thm:sublinear}. At positive limiting ratios the
insertion argument gives convergence without a rate. A quantitative
version would need to control how long one waits for the real
argument to return within a prescribed tolerance. The fifth-power
lower bound in Theorem~\ref{thm:proportion-strict} also leaves open the
optimal local order of increase. Proposition~\ref{prop:window-contact}
expresses the derivative of the rescaled law through finite
minimizers, but differentiability at every interior ratio remains open.

\paragraph{A conjecture at Hall's endpoint.}
We conjecture $C_{\rm H}=E_*$, where $E_*$ is the energy of the
stationary staircase in Theorem~\ref{thm:hall-stationary}.
The theorem gives a local minimum under changes of positions and
levels with fixed combinatorics. Even splitting a plateau goes
beyond its hypotheses.

A related question concerns the background
of a minimizing map. The sign restriction leaves a strict gap. Even
with complex phases, Theorem~\ref{thm:joint-cells} gives
$\liminf_{M\to\infty}M(\mathcal E_M-C_{\rm H})\ge32/(3\pi^4)$.
Proposition~\ref{prop:cell-diameter} reduces each fixed budget to
an attained minimum on a bounded interval.
Does $\lim_{M\to\infty}\mathcal E_M=C_{\rm H}$? Equality would
reduce the search for the unknown endpoint constant to compact
changes of a single background.

Theorem~\ref{thm:hall-hierarchy} gives another approximation
at fixed degree. Corollary~\ref{cor:hall-cutoffs} proves convergence
as the square size and the number of moment tests tend to infinity.
How fast must these two cutoffs grow with $k$ to recover
$C_{\rm H}$? Theorem~\ref{thm:hall-finite-lags} shows that the
number of tests must itself tend to infinity.

\clearpage
\appendix
\section{Summing the prefix tests}\label{app:hall-common}
We prove Proposition~\ref{prop:hall-split}. First we average
over all complementary prefix lengths. Next we group the result
by frequency. The finite calculation bounds
explicit weighted sums along these diagonals.

\begin{proof}
Put $N=7680$, $m=2N$, $K=N\lfloor k/N\rfloor>0$, $x_j=j/K$
and $\mu_j=|\Phi_j|^2$. Thus $\sum\mu_j=1$ and
$\sum x_j\mu_j\le k/(2K)$.

\medskip\noindent\textbf{Integrating the contractions.}
On $(0,2)$ let $w,t$ be positive step functions with $w(a)=w(2-a)$
almost everywhere. Let $z(a)=t(a)/t(2-a)$ and choose a bounded
nonnegative function $v$ supported in $[0,2)$. Put
\[
 X_a=\sum_{x_j<a}v(x_j)\Phi_j e_j,\quad
 g_a=\sum_{x_j<a}v(x_j)\mu_j,\qquad h_a=\|X_a\|^2 .
\]
For $b=2-a$ the vectors $X_a-g_a\Phi$ and $X_b-g_b\Phi$ are
orthogonal to $\Phi$. Contractivity and the weighted
arithmetic-geometric mean inequality give
\begin{align*}
 \Re T(X_a,X_b)
 &\ge g_a g_b-\sqrt{(h_a-g_a^2)(h_b-g_b^2)}\\
 &\ge \tfrac12(\sqrt z\,g_a+g_b/\sqrt z)^2
                  -\tfrac12(zh_a+h_b/z).
\end{align*}
Apply $y^2/2\ge uy-u^2/2$ with $y=\sqrt z\,g_a+g_b/\sqrt z$
and $u=t(a)/\sqrt z$. The coefficients of $g_a,g_b$ are $t(a),t(b)$ and the constant is
$-t(a)t(b)/2$. Fix a slope $\lambda>0$. Define, with the integrals $A,R$ zero for $x\ge2$,
\[
 A(x)=\int_x^2 wt,\quad R(x)=\int_x^2 wz,\quad
 D=\tfrac12\int_0^2 w(a)t(a)t(2-a)\,da,\quad
 C(x)=D-\lambda(x-\tfrac12).
\]
By reflection, the integral $L=\int_0^2 w(a)\Re T(X_a,X_{2-a})\,da$
satisfies
\[
 L\ge \sum_j\mu_j(2Av-Rv^2-C)(x_j)-\eta,\qquad
 \eta=\tfrac12\lambda(k/K-1).
\]
Indeed the constant before inserting the moment bound is $-D$,
and $\sum\mu_j C(x_j)\ge D-\eta$.

\medskip\noindent\textbf{A lower estimate on each cell.}
For a mesh of width $1/N$ suppose $w,t$ are constant on each
cell and $C(1)>0>C(2)$. Put $A_I=A(I/N)$, likewise for $R,C$.
For $0\le I<m$ take $v=v_I$ on $[I/N,(I+1)/N)$. If $C_I>0$ put
\[
 v_I=C_I/A_I,\qquad
 d_I=\left\lfloor 10^7\min_{j=I,I+1}
       (2A_j/v_I-R_j-C_j/v_I^2)\right\rfloor .
\]
Otherwise put $v_I=0$, $d_I=10^7$. With the choices below all
$d_I$ are positive. Since the three functions are affine on
each cell and $C$ decreases, writing $I(i)=\lfloor Nx_i\rfloor$,
$u_i=v(x_i)|\Phi_i|$ and $\Delta_i=d_{I(i)}/10^7$ gives
\[
 L\ge S-\eta,\qquad S=\sum_{i<2K}\Delta_i u_i^2 .
\]
For $K=k$ we have $S>0$ since $\Phi_0\ne0$. For large $k$ it
is uniformly bounded below since $C(1)>0$, the grid is fixed,
and $\sum_{x_j\le1}\mu_j\ge1-k/(2K)$.

\medskip\noindent\textbf{The diagonal sums.}
With $W(x)=\int_0^x w$ on $[0,2]$ put
$B_{ij}=(W(2)-W(x_i)-W(x_j))_+$ for $0\le i,j<2K$.
This is the weight of $x_i<a<2-x_j$. In particular $B_{ij}>0$
requires $i+j<2K$, and every tested frequency is measured.
Using the measured product identity, taking absolute values of
the integrated polynomial coefficients and applying Cauchy--Schwarz gives
\[
 L^2\le E Q,\qquad
 Q=\sum_s\left(\sum_{i+j=s}B_{ij}u_i u_j\right)^2 .
\]
Choose real numbers $|f_i|<1$ constant on each cell. Set
\[
 D_{ij}=\Delta_i\Delta_j(1-f_i f_j),\qquad
 Z_s=\sum_{i+j=s}\frac{B_{ij}^2}{D_{ij}},
\]
where $0\le i,j<2K$. On each diagonal use Cauchy--Schwarz with
these positive weights. Extending the resulting nonnegative sum
to all pairs gives
\[
 Q\le\max_s Z_s\sum_{i,j}D_{ij}u_i^2 u_j^2
   =\max_s Z_s\left[S^2-\left(\sum_i f_i\Delta_i u_i^2\right)^2\right]
   \le S^2\max_s Z_s .
\]
Thus one can reduce the cost on expensive diagonals at the expense
of others. The subtraction is valid for every input vector.

\medskip\noindent\textbf{Grid and minorant.}
Set $h=N/24$.
The integer arrays \texttt{T}, \texttt{HALF}, \texttt{F} in
\path{certificates/verify_hall_diagonal.py} are indexed from zero.
Let $w_r$ be the concatenation of \texttt{HALF} and its reversal.
On $r/24\le a<(r+1)/24$ take
$w(a)=w_r/10^5$, $t(a)=T_r/10^5$. Set
\[
 \lambda=2D/3+220/10^5,\qquad C(x)=D-\lambda(x-1/2).
\]
The verifier uses rational increments for $A,R$ and checks
$C(1)>0>C(2)$ and positivity of the $d_I$.
For $I=I(i)$ assign $f_i=F_I^*/10^5$, where $F_I^*$ is the
floor of the linear interpolation of \texttt{F} at
$(I+1/2)/h-1/2$, continued constantly beyond both ends.
Put $V_I=10^5 N W(I/N)$, starting with $V_0=0$ and increments
$w_{\lfloor I/h\rfloor}$. For $I+J<m$ define the integers
\begin{align*}
 b_{IJ}&=\left\lceil10(V_m-V_I-V_J)/N\right\rceil,\\
 p_{IJ}&=\left\lfloor 10^{-4}
  \left\lfloor d_I d_J/10^6\right\rfloor
  \left\lfloor(10^{10}-F_I^* F_J^*)/100\right\rfloor
  \right\rfloor,\\
 U_l&=\sum_{I+J=l}\left(1+\left\lfloor
                  10^6 b_{IJ}^2/p_{IJ}\right\rfloor\right)
                    \quad(0\le l<m).
\end{align*}
Here $J$ in a cell subscript denotes the second cell index.
On such a pair $10^6 B_{ij}\le b_{IJ}$ and
$10^{12}D_{ij}\ge p_{IJ}>0$. If $I+J\ge m$ the kernel is zero.
For fixed $s$ and fixed residue of $i$ modulo $K/N$, the cell
sum $I(i)+I(s-i)$ is fixed. Each first cell occurs at most once
for this residue. Summing over residues proves
\[
 \max_s Z_s\le\frac K{10^6N}\max_l U_l .
\]

\medskip\noindent\textbf{Replay.}
The maximum is $8219722374$ at $l=479$, and the sum of the $U_l$
is $120491741608506$. To check the integer ranges, the verifier
requires $3000\le d_I<2\cdot10^7$, $d_I\ge7\cdot10^6$ for $I<N$,
$|F_I^*|\le99990$ and $V_m\le2\cdot10^5 N$.
At least one index is below $N$, so $p_{IJ}\ge41997$.
The product before the last division in $p_{IJ}$ is at most
$8\cdot10^{16}$. Since $b_{IJ}\le2\cdot10^6$, even $40000$
summands bounded by $1+4\cdot10^{18}/41997$ fit signed 64-bit
arithmetic. The total across diagonals uses arbitrary precision.
Thus $Q\le KS^2/\gamma$. Combining the bounds on $L$ yields
$kE\ge(k/K)\gamma(1-\eta/S)^2$ whenever $S>\eta$.
Here $\eta=O(k^{-1})$ and $\eta=0$ at multiples of $N$.
This proves both assertions.
\end{proof}

\section{The complex trial and its tail}\label{app:hall-tail}
We construct a reference staircase for the upper estimate in
Theorem~\ref{thm:two-bounds}. The next appendix locates a stationary
point close to this trial.

Use the complex trial of Section~\ref{sec:hall-endpoint} with $A=(m+1)/2$,
$b_j=j/2+x_j$, $\theta_j=j-1/2+p_j$, where
\[
 x_j=\frac{a j}{j^2+b},\qquad
 p_j=\frac{c(j+1/2)}{(j+1/2)^2+d}\quad(j\ge16).
\]
Use the integer arrays \texttt{X}, \texttt{P} and \texttt{ABCD}
in \path{certificates/verify_hall_edges.py}, with common denominator
$10^{13}$. The first two prescribe $(x_j,p_j)$ for $1\le j\le15$.
The last prescribes $(a,b,c,d)$.
Both offsets lie in $(0,1/2)$,
so ordering, forward angular jumps and the loss of one turn
hold for every $m$. Put $p_0=1/2$ and
\[
 Q_j(s)=2-\sum_{\nu=0,-1}\exp(i\pi(p_{j+\nu}-2sx_j)),\qquad
 Z_m(s)=\sum_{j=1}^m(-1)^j\Re(e^{-i\pi js}Q_j(s)).
\]
For the difference $h_m=g-v$ in that construction, pairing the reflected jumps
and using their zero total gives
\[
 \pi s\widehat h_m(s)=Z_m(s)-Z_m(0)
    +\Im\big[-i(-1)^m(1-e^{i\pi p_m})(e^{-2\pi iAs}-1)\big].
\]
Indeed the values on the intermediate plateaus are
$-i(-1)^je^{i\pi p_j}$, including $j=0$. After division by
$\pi s$ the last term has squared norm $O(1/m)$ by splitting at
$1/m$.

For $j\ge17$, $u=1/j$, expand $Q_j=\sum_{r\ge1}i^rR_r(s)u^r$
using
\[
 x=\frac{au}{1+bu^2},\qquad
 p_\pm=\frac{cu(1\pm u/2)}{1\pm u+(d+1/4)u^2}.
\]
The polynomials $R_r$ are real since reflection of $u$ negates
$x$ and interchanges and negates $p_\pm$. On $|u|=1/2$,
\[
 |x|\le\frac{a/2}{1-b/4}<.143,\qquad
 |p_\pm|\le\frac{5c/8}{1/2-(d+1/4)/4}<.717.
\]
The denominators stay nonzero throughout the disk. For real
$|s|\le1$, these bounds give $|Q|,|\partial_s Q|<100$, so
Cauchy's estimates give $|R_r|,|R'_r|\le100\cdot2^r$.

On $-1<s<1$ the limit $Z$ exists and the partial sums are
uniformly bounded. Only the first power needs cancellation,
by the uniform bound on partial sums of $\sum\sin(jt)/j$
(split at the reciprocal distance to $2\pi\mathbb Z$ and sum
by parts). For $|s|\le1/2$ even $Z_m'$ is uniformly bounded.
The first two powers after differentiation use geometric sums
and their $1/j$ weighted versions, with
$|1+e^{-i\pi s}|\ge\sqrt2$, and the remainder is summable.
Dominated convergence now gives
$\widehat h_m\to H=(Z(s)-Z(0))/(\pi s)$ in $L^2(-1,1)$.
Thus $C_{\rm H}\le\|H\|_2^2$ by taking the finite-period limit
first for each $m$.

For the replay, sum the first 26 powers on the whole lattice
using
\[
 \sum_{j\ge1}(-1)^jj^{-r}\Re(i^re^{-i\pi js})=\pi^rP_r(s),
 \qquad P_1=-s/2,\quad P_{r+1}'=P_r,\quad \int_{-1}^1P_r=0.
\]
The first formula for $r=1$ follows by taking the imaginary
part of $-\log(1+e^{i\pi s})$ in the interior, and integration
gives the rest. Subtract the expanded contributions of $j\le16$
and restore their true ones. The sixteenth jump still uses $p_{15}$.
For $j\ge17$ the derivative of the omitted oscillatory terms divided
by $\pi$ is bounded by $200\cdot 2^{27} j^{-26}$, since
$(1+1/(\pi j))/(1-2/j)\le2$. The same bound therefore applies
after subtracting the value at zero and dividing by $\pi s$.
For the sixteen corrections replace the waves of rates
$\pi j,\pi(j+2x_j)<52$ by their degree 240 Taylor polynomials.
The real-variable integral remainder bounds the errors in value
and derivative by $52^{241}/240!$. Thus the product rule and
the integral test give a uniform error, including the interior
limits at both edges, at most
\[
 \frac{200\cdot2^{27}}{25\cdot16^{25}}
 +\frac{16(4+200(2^{27}-2))52^{241}}{240!}
 <8.471\cdot10^{-22}.
\]
The script checks the parameter and rate bounds and uses the polynomial construction of
\path{certificates/verify_defect.py} at $420$ bits in Arb.
Integrating the squared polynomial and allowing $\sqrt2$ times
the uniform error in its norm gives
\[
 1.2531544669449999594767<E<1.2531544669449999594821 .
\]
Here $E=\|H\|_2^2$. The lower endpoint concerns this trial alone.

\begin{proposition}[A test at the band edges]\label{prop:hall-edges}
For a finite initial list followed by a rational tail of the
above form, write $H_\pm=H(\pm1^\mp)$ for the interior limits.
If no single symmetric change in a node or a plateau phase
decreases $E$, then $H_+=H_-=0$. The reference staircase fails
this test.
\end{proposition}

\begin{proof}
The preceding argument with lattice polynomials gives
$H\in C^2[-1,1]$ after taking the interior limits. Indeed expand
the jump symbol through order six in $1/j$ beyond a sufficiently
large fixed index. The expansion is analytic near $1/j=0$,
uniformly for $s$ in a complex neighborhood of $[-1,1]$.
After removal of the six terms the oscillatory remainder and
its first three derivatives are $O(j^{-7+r})$ for derivative
order $r\le3$. The restored lattice terms are polynomials in the
interior. Subtracting the value at zero and dividing by $s$
leaves two continuous derivatives.

Write $T_j=\exp(i\pi p_j)$ and $V_j=\exp(-2\pi i s x_j)$.
For a single reflected pair the derivatives of $H$ with respect
to $x_j,p_j$ are the imaginary parts of $(-1)^j e^{-i\pi js}$
times, respectively,
\[
 -2 V_j(T_j+T_{j-1}),\qquad
 T_j(V_j-e^{-i\pi s}V_{j+1})/s .
\]
Indeed only jump $j$ depends on $x_j$, while jumps $j,j+1$
contain $p_j$ with opposite alternating signs. Their variations
at $s=0$ cancel before division. Both multipliers have uniformly
bounded $C^2$ norms, using the removable value at zero. At $s=\pm1$
their values are $-4+O(j^{-1})$ and $\pm2+O(j^{-1})$.
Integrating $2H\partial H$ twice by parts now yields
\[
 \partial_{x_j} E=-\frac{8}{\pi j}(H_+-H_-)+O(j^{-2}),\qquad
 \partial_{p_j} E=\frac{4}{\pi j}(H_++H_-)+O(j^{-2}).
\]
Each fixed coordinate allows perturbations of both signs, however
small the available interval. Vanishing of both derivatives for
all large $j$ implies the assertion.

At the endpoints the same uniform error gives
\[
 6.60\cdot10^{-7}<H_+<6.61\cdot10^{-7},\qquad
 -3.55\cdot10^{-8}<H_-<-3.53\cdot10^{-8}.
\]
Thus every sufficiently distant node pair admits a small increase
of $x_j$ that strictly lowers the energy. The changed trial still
has a finite exceptional list. The limiting construction of
Appendix~\ref{app:hall-tail} applies to it, proving the strict
inequality for $C_{\rm H}$. The lower endpoint for $E$ concerns
this trial alone.
\end{proof}

\section{A stationary staircase near the rational trial}\label{sec:hall-stationary}
We vary every node and plateau in Appendix~\ref{app:hall-tail}, keeping the ordering and
the number of coordinates. On each half-line use outward distances
$j/2+x_j$ and phases in units of $\pi$, with right plateau values
$-i(-1)^j\exp(i\pi p_j)$ and conjugate values in the reflected
left coordinates. The two sets of variables are independent.
Write the central value as $\exp(i\pi q)$. Use the real $\ell^2$
norm of all changes in $x,p,q$, with the reference trial at the origin and
$q=0$ there. This fixes translation and constant phase, whose
nonzero infinitesimal directions have constant tails.

\begin{theorem}\label{thm:hall-stationary}
Let $E$ be the band energy in this chart, $J=E/2$. On the closed
ball of radius $5\cdot10^{-6}$,
\[
 .07 I\le D^2J\le200I,\qquad
 1.39\cdot10^{-7}<\|\nabla J(0)\|<2\cdot10^{-7}.
\]
There is a unique stationary point in the ball. It is invariant
under conjugate reflection, at distance at most $2\cdot10^{-7}/.07$
from the origin, and a strict quadratic minimum in the chart.
Its energy $E_*$ is an upper bound for $C_{\rm H}$ and satisfies
\[
 E(0)-(2\cdot10^{-7})^2/.07\le E_*
 \le E(0)-(1.39\cdot10^{-7})^2/200<1.2531544669449999 .
\]
This gives no exclusion of additional plateaus or distant competitors.
\end{theorem}

\begin{proof}
\textbf{Derivative bounds.}
Let $H$ be the transform on $(-1,1)$, initially for finite changes.
Write $h$ for the real polynomial approximating $H(0)$ in Appendix~\ref{app:hall-tail},
where the argument $0$ denotes the unperturbed chart point.
At frequency $s$ put
\[
 E_j=(-1)^j e^{-i\pi(j+2x_j)s},\quad T_j=e^{i\pi p_j},\quad T_0=i.
\]
At the origin the right columns of $DH$ are
\[
 D_j=i E_j(T_{j-1}+T_j),\qquad
 P_j=T_j(E_j+E_{j+1})/(2is).
\]
The left columns are their conjugates. The central column is
$U=i\sin(\pi(1+2x_1)s)/s$. Direct interval differentiation gives
\[
 H_{x_jx_j}=-2\pi isD_j,\quad H_{p_jp_j}=i\pi P_j,\quad
 H_{x_jp_{j-\nu}}=-\pi E_jT_{j-\nu}\quad(\nu=0,1).
\]
Here $p_0$ indicates the central variation. We have $H_{qq}=i\pi U$
and the central mixed entry on the left is the negative conjugate
of that on the right. Other mixed entries vanish.
Write $C=\Re\langle h,D^2H\rangle$.

The reference satisfies $0<x_j<.206$, $0<p_j<.227$.
Throughout the ball spacings and forward jumps stay positive and
each plateau length is below $1.42$. Uniformly for finite changes,
\[
 \|DH\|<12,\qquad \|D^2H\|<30,\qquad \|D^3H\|<430 .
\]
Indeed expanding the node waves around the half-grid and applying
orthogonality at each order gives $2\sqrt2 e^{2\pi(.207)}$
for the node part. Disjoint plateaus and Plancherel give
$\pi\sqrt{1.42}$ for the phase part. Combine in Euclidean norm.
The $xx,xp,pp$ bounds are $\sqrt2(4\pi,2\pi,1.42\pi^2)$
by Cauchy--Schwarz on the two adjacency sums. Their symmetric
two by two matrix has row sums below 30. For the third derivative
sum $\sqrt2(8\pi^2,4\pi^2,2\pi^2,1.42\pi^3)$ with multiplicities
$1,3,3,1$. Uniform Taylor remainders and density extend $H$ and
its first two derivatives continuously to the chart, with the
stated third derivative bound as a Lipschitz bound for $D^2H$.
The band norm stays below $1.13$, so
\[
 \operatorname{Lip}(D^2J)\le3(12)(30)+1.13(430)=1565.9<1566,\qquad
 \|D^2J\|<200 .
\]
Replacing the reference transform by $h$ in the gradient and in
the curvature term costs at most $12\sqrt2\,10^{-21}$ and
$30\sqrt2\,10^{-21}$ respectively by the uniform approximation above.

\medskip\noindent\textbf{Gradient and curvature tails.}
The interval comparisons below are replayed by
\path{certificates/verify_hall_stationary.py}. Put $N=64$, $u=1/j$,
$v\ge0$. Integration by parts terminates and gives
\[
 \begin{aligned}
 W(u,v)&=j(-1)^j\int_{-1}^1h(s)e^{-i\pi(j+v)s}\,ds\\
 &=\sum_{k\ge0}
 \frac{u^k}{(1+uv)^{k+1}}
 (a_ke^{-i\pi v}+b_ke^{i\pi v}),\\
 (a_k,b_k)&=\frac{i(-i)^k}{\pi^{k+1}}
 (h^{(k)}(1),-h^{(k)}(-1)).
 \end{aligned}
\]
For $m_k=(|a_k|+|b_k|)/64^k$ the 420-bit check gives
$\sum m_k<.005$, $\sum(\pi+(k+1)/64)m_k<.015$ and
$\sum_{k\ge5}m_k<7\cdot10^{-10}$. Thus $|W|<.005$,
$|\partial_vW|<.015$ for $j>N$. The $xx,xp,pp$ entries of $C$
at such $j$ are bounded by $4(.015)/j$, $\pi(.005)/j$ and
$1.01\pi^2(.005)/(2j)$, respectively. There are at most two
mixed terms in a row, so the part touching the tail, including
the mixed interface on each side, has norm below $.002$.

Set $y=2x_j$, $L=1+2x_{j+1}-y$. The right gradient entries
computed with $h$, multiplied by $j$, are
\[
 \Re\{i(T_{j-1}+T_j)W(u,y)\},\qquad
 \Re\left\{T_j\frac{\pi L}{2}\int_0^1W(u,y+tL)\,dt\right\}.
\]
With five terms the replay bounds both by $4.9\cdot10^{-7}$ in
absolute value on 8192 equal closed cells covering $[0,1/64]$
at 80 bits. For the 16-point Gauss--Legendre phase average,
on $|t-1/2|=2$ we have $|v|<2.6$, $|1+uv|>.95$, so the five-term
sum has modulus below 100 by the $m_k$ bounds. Taylor expansion
through degree 31 and Gauss exactness give an error at most
$200\,4^{-32}/(1-1/4)$. Including the omitted terms gives
$5\cdot10^{-7}$ for each scaled component. The squared tail norm
is at most $4(5\cdot10^{-7})^2/64$. The head norm lies between
$1.395\cdot10^{-7}$ and $1.4\cdot10^{-7}$ by the quadrature below.

\medskip\noindent\textbf{Both reflection sectors.}
In the positive sector write $A$ for the head rows
$\sqrt2\Re(D_j,P_j)$ and in the negative sector use
$\sqrt2\Im(D_j,P_j),\Im U$. The head curvature $C_{00}$ uses
the displayed second derivatives, with central mixed entry
$\sqrt2\Re\langle h,-\pi E_1T_0\rangle$ in the negative sector.

Replace the tail columns by their zero-offset values $B$.
For $j>N$ we have $x_j<.0041$, $p_{j-1},p_j<.0061$. With
$b=e^{2\pi(.0041)}-1$ the derivative replacement costs less
than $.16$ in operator norm. The node component costs at most
$2\sqrt2(\pi(.0061)+b)$ by the lattice wave expansion.
The phase component costs at most $\pi^2(.0061)/\sqrt2+\sqrt2 b$
by rotating disjoint unperturbed plateaus and expanding both
endpoint changes in the formula for $P_j$. Combine in Euclidean
norm. For head and tail velocities $z,y$ Young's inequality gives
\[
 \|DH(z,y)\|^2\ge c\|A^tz+By\|^2-
 \frac{c(.16)^2}{1-c}\|y\|^2,\qquad c=.97.
\]

In the positive sector the model rows are integer sines for
nodes and half-integer cosines for phases, up to alternating
signs and multipliers $2\sqrt2,\sqrt2\sigma(s)$ respectively,
where $\sigma(s)=\sin(\pi s/2)/s$. In the negative sector
interchange sine and cosine. Since $\sigma\ge1$ and the parities
are opposite, $B^*B\ge8I_x\oplus2I_p$.
Let $O$ be the node-parity part of $A$ and $Z=\sigma(A-O)$.
Let $R_x(O)$ be the Gram matrix after projecting off integer
modes through $N$ of the matching parity, including the constant
in the cosine case. Define $R_p(Z)$ likewise for half-integers
$j+1/2$, $0\le j\le N$. Parseval gives the squared cross matrices
against the two model tails as $8R_x(O)$ and $2R_p(Z)$.
Completing the tail squares with $d=1.1$, the head test is
\[
 c\,\operatorname{Gram}(A)+C_{00}
 -c^2\left(\frac{8R_x(O)}{8c-d}+
             \frac{2R_p(Z)}{2c-d}\right)>.08I .
\]
The replay subtracts $.08I$ and checks every interval $LDL^t$
pivot. The smallest pivots exceed $2.139$ in the positive
reflection sector and $.0875$ in the negative sector.

For matrix integrals use 736-point Gauss--Legendre at 130 bits.
Each Gram or projection integrand is a Fourier integral of rates
below 425 and total variation below 1000 by the plateau integral
formula and the rectangle transform for $\sigma$. Terms involving
$h$ have rates below 210 and polynomial degree at most 266 with
coefficient mass below $10^{17}$ including derivative factors.
Taylor remainders on the real interval bound the errors by
$4000(425)^{1472}/1472!$ and $4\cdot10^{17}(210)^{1206}/1206!$,
both below $10^{-140}$. Each projection uses at most 65 products
of integrals of magnitude below 2000, with scalar factors below 4.
The added $10^{-90}$ radius per matrix entry covers propagation,
and the gradient norm comparison has slack greater than $10^{-12}$.

The tail slack is $d-c(.16)^2/(1-c)>.27$. Subtracting curvature
tail, polynomial error and Hessian variation leaves
\[
 .08-.002-30\sqrt2\,10^{-21}-1566(5\cdot10^{-6})>.07016>.07 .
\]
Hence $v\mapsto v-\nabla J(v)/200$ contracts by $1-.07/200$
on the ball and maps it into itself by the center gradient bound.
Uniqueness gives reflection symmetry. Strong convexity and the
first gradient step give the two energy bounds using the enclosure for $E(0)$ above.
Approximate the fixed point by symmetric finite-coordinate changes.
All lifts remain ordered with the same loss of one turn, and the
unchanged rational tails permit the return in
Appendix~\ref{app:hall-tail}. Continuity gives $C_{\rm H}\le E_*$.
\end{proof}

\section{A uniform gap with the whole product identity}\label{sec:hall-finite-lags}
Write $e(x)=\exp(2\pi ix)$. We find a plateau where the cost
differential has an analytic density but every nonzero combination
of limiting moment differentials at bounded frequencies has a
fractional power at one endpoint. We handle escaping frequencies
separately.

\begin{lemma}[A plateau seen by the analytic factor]\label{lem:hall-plateau}
For any sequence of exact relaxed Hall minimizers with $k\to\infty$,
one may pass to a subsequence and choose centers $t_k$ so that
in the coordinates $z=e^{it_k}e(x/k)$ of Lemma~\ref{lem:hall-profile}
the following hold. The maps $F_k$ converge in local $L^1$ to $F$,
and their projections $P_k$ converge locally uniformly to $W$,
which no rotation makes real. There are unit analytic factors
$\Phi$ with $F_k \Phi=z^k\bar \Phi$ on the circle such that
$|\Phi(z)|^2/k\to m_\infty(x)$ in local $L^1$.
On a right plateau $(0,c)$ of $F$ one has
\[
 m_\infty(x)=x^{2\alpha}a(x),
 \qquad 2\alpha>0,\quad 2\alpha\notin\mathbb Z ,
\]
where $a$ is positive and real analytic across $[0,c]$.
\end{lemma}

\begin{proof}
\textbf{Choosing the centers.}
At the finite jumps of size $\Delta_j$ at $\tau_j\in\mathbb T$
take
\[
 \Phi(z)=c_k\prod_j(1-z/\tau_j)^{\Delta_j/(2\pi)} .
\]
Each power starts at one at zero. Its boundary argument has
slope $\Delta_j/(4\pi)$ and jump $-\Delta_j/2$.
Thus we can choose $c_k$ to give the asserted identity and unit
norm. With $u_k(x)=e^{-ikt_k/2}\Phi(e^{it_k}e(x/k))/\sqrt k$
we have $F_k u_k=e(x)\bar u_k$ and period norm one.
Differentiating each factor in the upper half-plane gives
\[
 \partial_y\log|u_k(x+iy)|=-\pi+\tfrac12(P_y*d\phi_k)(x),
 \qquad P_y(x)=y/(\pi(x^2+y^2)),
\]
where $\phi_k$ is the scaled staircase lift. Multiplying by
$2|u_k|^2$, integrating on a period and letting $y\downarrow0$
in Parseval's formula gives $\sum j|\Phi_j|^2\le k/2$.

In the proof of Proposition~\ref{prop:phase-bound} some
$a+b=2k+1$ has $p_a+p_b-1\ge1/2$. Both masses are at least
$1/2$, and $1/2\le\sqrt{W_k(k)}\|X_a\|_\infty$.
Center where $|\Phi_{<a}|\ge c_0\sqrt k$ for a fixed $c_0>0$.
The squared translation difference of $u_k$ over the period
is $O(|h|)$ for a shift $h$, by the moment bound and
$|e(jh/k)-1|^2\le4\pi j|h|/k$. Local $L^2$ compactness gives
a strong local limit $U$ with $\|U\|_2\le1$. It is nonzero:
evaluation of the scaled truncation uses the convolution kernel
$k^{-1}\sum_{j<a,\ j\ge0}e(jx/k)$ bounded by $C'/(1+|x|)$
on the centered period. Its $L^2$ tails are uniformly small.
Schwartz testing gives nonnegative spectrum for $U$, and the
Poisson kernels give locally uniform holomorphic convergence
above the line by truncating their uniformly summable tails.
Thus $U$ is zero-free there by Hurwitz's theorem.

Extract a local weak-star limit $F$ and a locally uniform
projection limit $W$ as in Lemma~\ref{lem:hall-profile}.
We have $FU=e(x)\bar U$ and $\widehat W=\widehat F$ on $(-1,1)$.
Also $\int_0^\infty s|\widehat U|^2\le\|U\|_2^2/2$ by passing
the logarithmic derivative inequality to $U$ and integrating
at positive heights as above. Normalize $U$ temporarily to norm
one. Its spectral masses $p(a)=\int_0^a|\widehat U|^2$ satisfy
\[
 \int_0^1(p(a)+p(2-a)-1)\,da
 =1-\int_0^\infty\min(s,2)|\widehat U(s)|^2\,ds\ge1/2 .
\]
For a positive integrand, the corresponding normalized inverse
transforms of the two truncations have nonzero bilinear pairing
against $e(-x)F$ by the orthogonal splitting of
Proposition~\ref{prop:phase-bound}. Their demodulated product
is integrable with spectrum in $[-1,1]$. Thus $F$ can be replaced
by $W$ in this pairing, by dilation to a smaller band followed
by multiplication by Schwartz cutoffs of arbitrarily small
bandwidth. It follows that $W\ne0$. Returning to the original
normalization, $m_\infty=|U|^2$, and Lemma~\ref{lem:hall-profile}
now gives local convergence of the lifts and the chord identity.

\medskip\noindent\textbf{Excluding a real projection.}
By Lemma~\ref{lem:hall-mass} and Fatou, $W\in L^1$. The same
holds for $W'$ by smooth Fourier cutoff. The preceding pairing
argument gives
\[
 \int\bar W F=\|W\|_2^2,\qquad
 \int\Im(\bar W\,dF)=-\Im\int\overline{W'}F
                  =2\pi\int_{-1}^1s|\widehat W(s)|^2\,ds .
\]
The boundary terms vanish since $W$ tends to zero, and the
measure on the left is $|W|\,d|dF|$. If $W$ is real after
rotation, the last integral vanishes. Then $F$ is constant
between real zeros of $W$. Every such zero is simple and a
genuine jump. Indeed $R_B>0$ by \eqref{eq:spatial-stress} and
the upper half-plane stress identity of Lemma~\ref{lem:hall-profile}
excludes multiple zeros by $|\nabla Y|=O(1/y)$. On a plateau
its boundary identity excludes any zero. There is no infinite
plateau, since convolution with a Schwartz function of integral
one and spectrum inside $(-1,1)$ agrees for $F,W$ and tends
to zero at infinity. For a plateau of value $v$ sum the finite
plateau variation identities between jumps tending to its two
endpoints, as in Lemma~\ref{lem:hall-mass}. This gives
$\int\Im(\bar v W)=0$ on it. Since $W$ has strict constant sign
inside, $v=\pm1$ in the rotated coordinates. Positive stress
and $\Re(\bar v\partial_yY)<0$ force $v$ to agree with the sign
of $W$. Thus $\|W\|_1=\|W\|_2^2$, contradicting
$\|W\|_2^2\le C_{\rm H}<I$ by Theorem~\ref{thm:real-limit} and
the strict separation in Section~\ref{sec:hall-endpoint}.

\medskip\noindent\textbf{Isolating a jump.}
Moving the finite jumps from $x$ to $x+\epsilon g(x)$ for real
smooth compactly supported $g$ and using nonnegative second
variation gives in the limit
\[
 \int g^2\,d\Lambda\le\int_{-1}^1|\widehat{g\,dF}(s)|^2\,ds,\qquad
 d\Lambda=\Re(\overline{W'}\,dF)\ge0 .
\]
Indeed the first projected coefficient derivative in centered
coordinates is $-k^{-1}\widehat{g\,dF_k}(j/k)$. The second
derivative pairs with the projection to give
$-k^{-1}\int g^2\Re(\overline{P_k'}\,dF_k)$.
Local bounded variation, uniform convergence of the derivatives
and Riemann sums justify the limit. The transformed measures
converge uniformly on the band by compact support.
The finite root formula in Section~\ref{sec:hall-profile}
gives $|W|\le |W^\#|$ above the line. The ratio is nonconstant
by the preceding argument and extends through real zeros.
The boundary point lemma for its logarithmic modulus gives
$\gamma'=\Im(W'/W)>0$, extending smoothly across the real zeros.
Off those zeros $d\Lambda=|W|\gamma'\,d|dF|$. On a compact
interval there the variation inequality implies
\[
 c_1\int g^2\,d|dF|
 \le2|dF|(\operatorname{supp}g)\int g^2\,d|dF|
\]
for a fixed $c_1>0$. Thus every interior support point is an
atom of mass at least $c_1/2$. Near a real zero $a$ the zero
is simple by the same stress argument. Test with bumps isolating
two jumps $J_1,J_2$ at $x_1,x_2$ on the same side of $a$, with
values $1/|J_1|,-1/|J_2|$. The right side in the variation
inequality is $O(|x_1-x_2|^2)$ since $W/|W|$ is Lipschitz on
that side. The left side dominates $\max_j|x_j-a|$ up to a
positive constant by simplicity and $|J_j|\le2$. This prevents
accumulation.

The lift can only add whole turns between these jumps, locally
finitely many by bounded variation. Some jump of the lift has
size $2\pi\alpha$ with $2\alpha$ nonintegral. Otherwise $F$ and
thus $W$ would be real up to rotation. Translate that jump to
zero. The logarithmic derivative identity at $i$ and holomorphic
convergence bound the masses of $(1+x^2)^{-1}d\phi_k$.
Take a weak limit on the one-point compactification. An atom at
infinity contributes only a constant times $y$ to the limiting
vertical derivative because $(1+t^2)P_y(x-t)\to y/\pi$.
The jump at zero contributes $\alpha y/|z|^2$. The remaining
integral extends harmonically through zero by local isolation
and the weighted mass bound. It follows that
$U'/U-\alpha/z$ extends holomorphically through zero, by taking
a harmonic conjugate of its imaginary part. Integrating gives
$U(z)=z^\alpha h(z)$ with $h$ holomorphic and nonvanishing near
zero. This gives the asserted density on a sufficiently short
plateau.
\end{proof}

\subsection{Preserving finitely many moments}
For a unit Hardy function $u$ with $\sum j|u_j|^2<\infty$ put
\[
 b_h(u)=\sum_{i-j=h}(k-i-j)u_i\bar u_j\quad(h\in\mathbb Z).
\]
Each sum converges absolutely by Cauchy--Schwarz. In particular
$b_0\ge0$ is the moment bound of Section~\ref{sec:hall-lower}.

\begin{theorem}\label{thm:hall-finite-lags}
For each integer $\ell\ge0$ there are $\delta_\ell>0$ and $k_\ell$
such that for every $k\ge k_\ell$ and every set $S$ of at most
$\ell$ positive integers there is a unit $u$ as above, zero-free
in the disk, satisfying
\[
 b_h(u)=0\quad(h\in S\cup\{0\}),\qquad
 g=z^k\bar u/u,\qquad
 k\sum_{n=1-k}^k|\widehat g(n)|^2\le C_{\rm H}-\delta_\ell .
\]
Thus $\sup_{B\ge2}\rho_B<C_{\rm H}$, and the same uniform
upper bound applies to $\limsup_k R_k(B_k)$ for every sequence
of square sizes.
\end{theorem}

\begin{proof}
The form $T(v,w)=\int z^{-k}gvw\,dm$ for normalized circle
measure $m$ satisfies every product entry of Section~\ref{sec:hall-lower} and
$T(u,v)=\langle v,u\rangle$. Suppose the construction fails.
Take $k\to\infty$ and sets $S_k$ of fixed cardinality along
a subsequence for which no fixed saving is possible.

Apply Lemma~\ref{lem:hall-plateau} to exact minimizing
staircases along this subsequence. Use its notation, writing
$W_k$ for the scaled projection $P_k$, $m_k=|\Phi|^2/k$ and
$I=(0,c)$ for the limiting plateau.

For real $\theta\in C_c^\infty(I)$ extended with period $k$,
let $H_k\theta$ be the analytic completion with constant
$i\widehat\theta(0)$ and positive coefficients $2i\widehat\theta(j)$,
so its imaginary part is $\theta$. Multiply $\Phi$ by $\exp(H_k\theta)$
and normalize by a positive constant. This replaces $F_k$ by
$F_k e^{-2i\theta}$. Before normalization the distribution with
coefficients $b_h$ has density $k|u|^2-2\Im(\bar u\partial_t u)$
in angular coordinates. Apply the identity first at radius $r<1$,
then let $r\uparrow1$. At each root of exponent $\beta>0$ the
product of the factor with its differentiated conjugate is bounded
locally by a constant times $1+|t-t_j|^{2\beta-1}$. The moment
stays finite by the disk Dirichlet integral since the derivative
is locally $O(1+|z-z_j|^{\beta-1})$. The original phase slope is
$k/2$ off the jumps. Hence the equations are precisely
\[
 \int_I m_k\exp(2\Re H_k\theta)\theta'(x)e(\lambda x)\,dx=0,
 \qquad \lambda\in\{0\}\cup(\pm S_k/k).
 \tag{*}
\]
The cost variation in period Lebesgue measure is
$4\int_I\Im(\bar W_k F_k)\theta\,dx+O(\|\theta\|_2^2)$
by orthogonal projection, Taylor's formula and the uniform local
bound for $W_k$.

\medskip\noindent\textbf{Moving and colliding tests.}
Pass to a further subsequence so that each pair of frequencies
has a convergent difference or diverges in separation. Group
those with bounded differences. Use center zero for the bounded
group and a member $\omega_k$ for each other positive group,
with its negative for the reflected group. Offsets from the
center converge. Within each set of offsets with the same limit,
replace the exponentials by successive divided differences in
the offsets. These invertible row operations give functions
$e(\omega_k x)P_{j,k}(x)$ with $P_{j,k}\to P_j$ smoothly on
$[0,c]$. By the simplex integral for divided differences the
limits are nonzero multiples of $x^r e(\lambda_*x)$ with
consecutive powers starting at zero for each limiting offset
$\lambda_*$. They are independent by the exponential polynomial
identity. In the bounded group choose real and imaginary parts
giving an independent real basis in the limit. Conjugation
symmetry makes the real dimension equal to the number of frequencies
both before and after passage to the limit. In each positive remote
group use both parts, dropping its negative group.

For the bounded group, the limiting differentials
$\theta\mapsto\int_I m_\infty P_j\theta'$ are independent.
Indeed $(m_\infty P)'=0$ forces $m_\infty P=0$ by the endpoint
value. Moreover no combination gives the cost differential.
For nonzero $P$, $(m_\infty P)'$ has leading exponent
$2\alpha+\operatorname{ord}_0 P-1$, which is nonintegral.
The cost density on this plateau extends analytically through
zero and is not identically zero by nonreality of $W$.
Choose a fixed real test $\theta_*$ annihilating the bounded
differentials with strictly negative cost derivative. Choose
fixed real correction tests giving an invertible bounded block.

For a positive remote group take corrections
\[
 \theta_{k,\psi}=\Re\left(
       \frac{e(-\omega_k x)\psi(x)}{-2\pi i\omega_k}\right),
 \qquad \psi\in C_c^\infty(I;\mathbb C).
\]
Their derivatives are $\Re(e(-\omega_k x)\psi)+o(1)$ uniformly.
Against their own rows the complex differentials converge to
$\tfrac12\int_I m_\infty P_j\psi$. Choose envelopes spanning
the real and imaginary coordinates by independence. Every
off-block pairing tends to zero by local $L^1$ convergence of
$m_k$ and the Riemann--Lebesgue lemma. This also applies to the
remote rows tested on $\theta_*$. Thus the correction Jacobians
have uniformly bounded inverses.

All tests, their first derivatives and their analytic completions
are uniformly bounded. For the last claim the absolute coefficient
sum of a periodized modulated bump is bounded by the Riemann sum
of a translated Schwartz majorant on mesh $1/k$, uniformly in the
translation. Since $\int m_k=1$ over a period, the transformed
left sides of (*) have uniformly bounded second derivatives in
these finitely many parameters near zero. At $\epsilon\theta_*$
the residual is $o_k(1)\epsilon+O(\epsilon^2)$. Subtracting the
residual map times the inverse Jacobian at zero from the identity
gives a contraction in the correction variables on a ball of twice
the inverse norm times the initial residual norm, for small fixed
$\epsilon>0$ and large $k$. The corrected cost falls by a fixed
positive amount, since its linear term tends to a strictly negative
multiple of $\epsilon$ and the corrections cost
$o_k(1)\epsilon+O(\epsilon^2)$. The original costs tend to
$C_{\rm H}$, giving the contradiction.
\end{proof}

\section{Recovery from all shifted moments}\label{sec:hall-recovery}
To recover the speed where the weight may vanish, we regularize
$|u|^2$ before dividing. Green's formula then counts the interior
zeros, each accounting for two whole turns of the lift.

\begin{theorem}\label{thm:hall-recovery}
Let $u$ be a unit Hardy function of finite first moment as in
Appendix~\ref{sec:hall-finite-lags}. If every finite Toeplitz
matrix $(b_{i-j})_{0\le i,j\le L}$ is positive semidefinite,
$z^k\bar u/u$ admits a nondecreasing lift of increment $2\pi k$,
up to null sets. In the full product model the cost infimum
with these inequalities equals $kW_k(k)$. It is unchanged if
one requires $b_h=0$ for every $h$.
\end{theorem}
\begin{proof}
Put $F=|u|^2$ and let $D$ have multiplier $|j|$ on the circle.
The distribution $b$ with coefficients $b_h$ is positive by
testing on squared moduli of polynomials. Indeed one can approximate
the square root of any strictly positive smooth test in the smooth
topology by trigonometric polynomials, whose frequencies may then
be shifted to nonnegative indices without changing their modulus.
Thus $b$ is a measure. The identity $i+j=|i-j|+2\min(i,j)$ gives
\[
 DF+2\sum_{m\ge0}|u_{>m}|^2=kF-b ,
\]
where the tails keep indices above $m$ and the sum converges in
$L^1$ by the moment hypothesis. In particular $DF\le kF$.
For the Poisson semigroup $P_s=e^{-sD}$, $e^{ks}P_sF$ is increasing
in $s$. Comparing with $s=1$ gives $F\in L^\infty$ and hence
$u\in H^\infty$.

In the $H^{-1/2},H^{1/2}$ pairing the definition of $b$ gives
\[
 2\Re\langle\partial_\nu u,\theta u\rangle
 \le k\int\theta F\,dm
\]
for smooth real $\theta\ge0$, with outward normal derivative.
The identity follows by truncating $u$ in $H^{1/2}$.
We can use $\theta/(F+\epsilon)$ in place of $\theta$, for each
$\epsilon>0$. First put $|u(rz)|^2$ in the denominator. The radial
approximants converge in $H^{1/2}$ and are uniformly bounded.
The resulting products with $u$ converge in $H^{1/2}$ as well.
Indeed the smooth function of the pair $(u(rz),u(z))$ is Lipschitz
on the bounded range. Its squared difference quotients with
denominator $|z-w|^2$ are uniformly integrable by strong convergence
of the two component difference quotients in $L^2$, and converge
a.e.

Write $L_\epsilon=\log(|u|^2+\epsilon)$ in the disk and on its
boundary, and $H\theta$ for harmonic extension. Green's formula gives
\[
 \frac1{2\pi}\int_{\mathbb D}H\theta
 \frac{4\epsilon |u'|^2}{(|u|^2+\epsilon)^2}\,dA
 \le\int\left(\frac{kF}{F+\epsilon}\theta-L_\epsilon D\theta\right)dm .
\]
Indeed the fraction in the disk is $\Delta L_\epsilon$.
Apply Green's identity first to $u(rz)$ and pass to the limit
by Dirichlet convergence and the preceding boundary argument,
then use the normal derivative inequality.

With $\theta=1$ the mass on the left is at most $k$. Integrating
the radial mean derivative gives, for circular means $m_\epsilon$,
\[
 0\le m_\epsilon(1)-m_\epsilon(r)\le k\log(1/r).
\]
Thus $\log F$ is integrable by comparison with an interior circle,
and the means of $\log|u|^2$ tend to its boundary mean. On compact
subdisks the Laplacians tend distributionally to $4\pi\sum_a\delta_a$
over the zeros with multiplicity, by local integrability of the
logarithm. Their number $d$ is at most $k/2$. Divide by their finite
Blaschke product to obtain a bounded zero-free $O$. The radial
values of $\log|O|^2$ converge to $\log F$ in $L^1$ by convergence
of means and a.e. convergence with a common upper bound. Hence
$\log|O|^2$ is the Poisson extension of $\log F$.

Let $\epsilon\downarrow0$ in the Green inequality, using positivity
on the left to retain the interior zeros. With $P_a$ the Poisson
kernel at $a$ this yields
\[
 \mu=k-D\log F-2\sum_a P_a\ge0 .
\]
Here densities use angular measure when taking a primitive.
The derivative of the lifted argument of $O(re^{it})$ is half
the Poisson smoothing of $D\log F$, by harmonic conjugacy.
Since $D\log F$ is a finite signed measure, these arguments with
their fixed mean converge in $L^1$ to its half-primitive with
that mean, by Poisson approximation of a periodic function of
bounded variation. Exponentiating identifies the boundary phase.
The Blaschke argument contributes $\sum_aP_a$. Consequently a
right-continuous primitive of $\mu$, with suitable constant, lifts
$z^k\bar u/u$. Its increment is $2\pi(k-2d)$. Insert $2d$ whole
turns at a cut each period to obtain the required increment.

Full product equality implies $g=z^k\bar u/u$ by equality in
$|\int z^{-k}g u^2\,dm|\le1$ with integral one. Conversely the
staircase factors of Lemma~\ref{lem:hall-plateau} have all $b_h=0$
by the density calculation in the preceding proof at $\theta=0$.
Staircase approximation in Section~\ref{sec:relax} proves both
infimum assertions.
\end{proof}

\begin{corollary}\label{cor:hall-cutoffs}
At fixed $k$, impose the product identity on an $M$ by $M$
square of Section~\ref{sec:hall-lower} and positivity through order $L$. As both $M,L$
tend to infinity the infima converge to $kW_k(k)$, also if
one uses zero moments through order $L$.
\end{corollary}
\begin{proof}
For a near-minimizing sequence take a strong $L^2$ limit of
the factors by the common first moment bound, and a weak-star
limit of the symbols. The latter is bounded by one. Testing on
fixed truncations of the factors and then removing the truncation
by contractivity gives $\int z^{-k}gu^2\,dm=1$. The first moment
is lower semicontinuous. For every fixed polynomial square test,
the positive tail sum in the proof is lower semicontinuous by
Fatou and the other terms involving $F$ converge by strong $L^1$
convergence. Hence the limiting $b$ is positive, even if equality
of particular coefficients was lost. Apply the theorem, which
allows $u_0=0$. The finitely many cost coefficients converge.
Staircases supply the reverse inequality.
\end{proof}

\section{How far the measured product identities can go}\label{sec:hall-completion}

\begin{theorem}\label{thm:hall-completion}
The triangle relaxation of Section~\ref{sec:hall-lower} satisfies
\[
 0.93433<\liminf_k R^\triangle_k(1)
 \le\limsup_k R^\triangle_k(1)<0.944,\qquad
 \limsup_k R^\triangle_k(21/20)<0.994 .
\]
Both upper bounds hold even with equality in the first moment.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:hall-split} gives the lower bound. For the
upper bounds we realize each triangle both in a symmetric
contraction and as Fourier coefficients of a unimodular function.

\medskip\noindent\textbf{The continuous data.}
Use successively $(\sigma,\beta)=(1,0.944),(21/20,0.994)$.
For each pair we use two real polynomials $h,u$ of degree at most
seven on $[0,2]$, with $u(0)\ne0$. All integrals without limits
in this proof are over $[0,2]$. They satisfy
\begin{equation}\label{eq:hall-completion-data}
 \int u^2<1,\qquad \int (2-x)u^2>2-\frac1{2\sigma},\qquad
 \int h^2<\sigma\beta .
\end{equation}
For $c=3/10$ put
\[
 r(x)=\int_0^{2-x}h(y)h(y+x)\,dy-c h(x).
\]
We require $c^2+2\int |r|<0.99$.

One further check handles every split $a+b=2$, $a,b\ge0$.
Let $v(x)=(1,x,\ldots,x^7)^t$,
$M_a=\int_0^a v(x)v(x)^t\,dx$ and
$G_a=\operatorname{diag}(M_a,M_b,1)$. Write
$h(x+y)=v(x)^t H v(y)$ and $u(x)=v(x)^t q$. Set
\[
 B=\begin{pmatrix}0&H&q\\H^t&0&q\\q^t&q^t&0\end{pmatrix},\qquad
 p(a)=\det(I+B G_a).
\]
We check $p(a)>6\cdot10^{-6}$ on $[0,2]$. Thus
$I+G_a^{1/2} B G_a^{1/2}$ is uniformly positive definite.
At zero the Schur complement is $1-\int u^2>0$, and the
determinant $p(a)$ precludes any eigenvalue crossing zero.

\medskip\noindent\textbf{Exact verification.}
In \path{certificates/verify_hall_completion.py}, the input arrays
\texttt{H}, \texttt{U} for the first pair and
\texttt{H\_EXTRA}, \texttt{U\_EXTRA} for the second give the
Bernstein coefficients of $h,u$ at $x/2$ with denominator $10^7$.
The script integrates the powers in \eqref{eq:hall-completion-data}
directly. If $r_j$ are the Bernstein coefficients of $r$ in
degree $15$ at $x/2$, positivity and integration of the basis
give $2\int |r|\le4\sum |r_j|/16$, which suffices.

The determinant has degree at most $128$. Indeed expand in
minors of $G_a$. Each nonzero minor of a moment block has degree
at most the sum of its row indices, its column indices and its
size, since $(M_a)_{ij}=a^{i+j+1}/(i+j+1)$ for indices from
zero. This is at most $64$ per block. The script evaluates the
determinant at integers $0,\ldots,128$ by clearing denominators,
then uses Newton forward differences to recover the polynomial.
For $p(a)=\sum p_i a^i$ its degree-$128$ Bernstein coefficients
on $[0,1]$ are
\[
 \sum_{i=0}^j p_i\binom ji\big/\binom{128}i,\qquad 0\le j\le128.
\]
Every coefficient exceeds $6\cdot10^{-6}$ in each case.
Swapping the first two blocks gives $p(2-a)=p(a)$, finishing
the check.

\medskip\noindent\textbf{From cuts to one contraction.}
Put $J=\lceil\sigma k\rceil$, $m=2J$ and prescribe the real data
\[
 c_i=J^{-1/2}u(i/J)\quad(0\le i<m),\qquad
 H_{ij}^{(J)}=J^{-1}h((i+j)/J)\quad(i+j<m).
\]
For all sufficiently large $k$ and every $s+t=m+1$ with
$1\le s,t\le m$, we claim
\[
 \begin{pmatrix}
 I_s&H^{(J)}_{s,t}&c_{<s}\\
 (H^{(J)}_{s,t})^t&I_t&c_{<t}\\
 c_{<s}^t&c_{<t}^t&1
 \end{pmatrix}\succ0 .
\]
Here the subscript $s,t$ denotes the initial rectangle.
Indeed the matrix is $I+X B X^t$, where $X$ is block diagonal
with rows $J^{-1/2}v(i/J)^t$ in each of the first two blocks
and last block $1$. Uniformly over these cuts $X^t X=G_{s/J}+O(1/J)$
by Riemann sums, since $t/J=2-s/J+1/J$. The extra grid point
is essential for the last measured diagonal. Continuity of the
matrix square root and the uniform positive margin give the
assertion by the polar decomposition of $X$.

Take orthonormal vectors $V_0,\ldots,V_{m-1}$ and a unit vector
$D$ with $\langle V_j,D\rangle=c_j$, possible by $\sum c_j^2<1$.
Adjoin orthonormal vectors $U_i$ in increasing order. When adding
$U_i$ prescribe its products with $D$, the preceding $U$'s and
$V_0,\ldots,V_{m-1-i}$ by the displayed matrix with $s=i+1$,
$t=m-i$. All previously specified products on these vectors
agree. The Gram realization therefore extends the existing
vectors, using a fresh orthogonal direction if necessary.
No products with the other $V$'s are required.

Complete $c_{<m}$ to a real unit vector $\Phi$ with first moment
exactly $k/2$. Indeed filling the remaining mass at $m$ would give
moment divided by $J$ equal to
\[
 2-\frac1J\sum_{i<m}(2-i/J)u(i/J)^2
 \longrightarrow 2-\int (2-x)u(x)^2\,dx<\frac1{2\sigma}.
\]
For large $k$ split the remaining positive mass between two
consecutive indices at or beyond $m$ to reach the desired moment.
Extend the two orthonormal lists to isometries $U,V$ with
$U\Phi=V\Phi=D$. For each list the residual of $D$ after projection
onto its span has exactly the norm of the tail of $\Phi$, so the
tail isometry exists in a sufficiently large space. The real
contraction $U^t V$ and its transpose both fix $\Phi$.
Their average, extended as a complex bilinear matrix, is symmetric,
contractive and satisfies $T(\Phi,x)=\langle x,\Phi\rangle$
in the convention of Section~\ref{sec:hall-lower}. It retains all prescribed entries since
the data and the triangle are symmetric.

\medskip\noindent\textbf{One symbol for all prescribed entries.}
On the circle put
\[
 P_J(z)=-c+\frac1J\sum_{s=0}^{2J-1}h(s/J)z^{s+1}.
\]
In $|P_J|^2$ the constant coefficient is $c^2+O(J^{-1})$ and
the coefficient at $1\le l\le2J$ is
\[
 -\frac cJ h((l-1)/J)
 +\frac1{J^2}\sum_{s<2J-l,\ s\ge0}h(s/J)h((s+l)/J)
 =J^{-1}r(l/J)+O(J^{-2})
\]
uniformly by bounded derivatives. The sum of absolute Fourier
coefficients tends to $c^2+2\int |r|<1$. Thus
$z^{k+1}P_J(\bar z)$ has modulus at most one for large $J$ and
has the prescribed coefficients.

To obtain modulus one, maximize the real part of coefficient
$k+1$ among functions in the weak-star compact unit ball with
the specified coefficients. If a maximizer has positive slack
on a set of positive measure, restrict $z^{k+1}$ to such a set
with uniform slack and subtract its orthogonal projection there
onto the specified powers. This bounded residual is nonzero
by polynomial uniqueness. Extended by zero, a small positive
multiple increases the objective and respects every constraint.
This proves unimodularity. Finally
\[
 kE=\frac{k}{J^2}\sum_{s=0}^{2k-1} h(s/J)^2
 \longrightarrow \frac1\sigma\int_0^{2/\sigma}h(x)^2\,dx<\beta ,
\]
as required.
\end{proof}

\section{An exact test for the full square}\label{sec:hall-square}

The square determines $T(p,p)$ for every polynomial of degree
below $Bk$. The measured coefficients of $g$ pair only with the
first $2k$ coefficients of $p^2$, explaining the two cutoffs below.

Fix an integer $B\ge2$ and $M=Bk$. For an analytic polynomial
$p=\sum_{j<M}p_j z^j$ set
\[
 N_B(p)^2=\sum_{j<M}\frac{|p_j|^2}{B-j/k},\qquad
 A_t(p)=\min_{\deg q<2k}\left(\|p^2-q\|_1+
                      \sqrt{t/k}\,\|q\|_2\right),
\]
where $q$ is analytic and norms use normalized circle measure.
Define
\[
 \Lambda_B(t)=\max_{N_B(p)=1}\big(\|p\|_2^2+A_t(p)\big).
\]

\begin{theorem}\label{thm:hall-square}
For $0<t<k$ the sign of $\Lambda_B(t)-(2B-1)$ equals the
sign of $t-R_k(B)$, where $R_k(B)$ is the infimum in Section~\ref{sec:hall-lower}.
In particular $\Lambda_2(1+\epsilon)<3$ for all sufficiently
large $k$, with a fixed $\epsilon>0$, would imply $C_{\rm H}>1$.
\end{theorem}

\begin{proof}
\textbf{The symbol.}
For each $p$ one has
\[
 A_t(p)=\max_g\Re\int z^{-k}g p^2\,dm,\qquad
 \|g\|_\infty\le1,\qquad
 k\sum_{s=0}^{2k-1}|\widehat g(k-s)|^2\le t .
\]
Indeed subtracting $q$ and using Cauchy--Schwarz gives one
inequality. For the other, give $L^1$ and the polynomial space
of degree below $2k$ the direct sum norm
$\|f\|_1+\sqrt{t/k}\|q\|_2$. A norming functional at the
class of $(p^2,0)$ modulo $\{(-q,q)\}$ has first component
represented by $z^{-k}g$ and second component its restriction to
the polynomial space, by annihilation of the subspace. The
dual norm bounds give exactly the two constraints. This proves
the formula, with the zero case immediate. By preserving all
coefficients $\widehat g(k-s)$ for $0\le s\le2M-2$ the
unimodularization in Appendix~\ref{sec:hall-completion} gives a maximizing unimodular symbol.
Finite dimensional compactness and coercivity give both extrema
and continuity in $t>0$, since the minimizing $q$ are locally
uniformly bounded for normalized $p$.

\medskip\noindent\textbf{Necessity.}
For data of Section~\ref{sec:hall-lower} write $\Phi$ for the unit vector and view
$\ell^2$ as a real Hilbert space with scalar product
$(x,y)=\Re\langle x,y\rangle$. The form
$\Re T(x,y)=(x,Ay)$ defines a self-adjoint real contraction
with $A\Phi=\Phi$. Hence
\[
 \|p\|_2^2+\Re T(p,p)\ge 2(p,\Phi)^2
\]
by orthogonal decomposition. The maximum of the right side for
$N_B(p)=1$ is $2\sum_{j<M}(B-j/k)|\Phi_j|^2\ge 2B-1$ by the
moment bound. The square supplies the whole integral against
$p^2$. Thus feasibility at cost at most $t$ implies
$\Lambda_B(t)\ge2B-1$, also at a positive limiting infimum by
continuity.

\medskip\noindent\textbf{Strict sufficiency.}
Suppose $\Lambda_B(t)>2B-1$ and choose a maximizing unimodular
$g$. On $L^2$ let $\mathcal J f=z^k\bar g\bar f$ and let
$\Pi=(I+\mathcal J)/2$, the real orthogonal projection onto
its fixed vectors. Then
\[
 2\|\Pi p\|_2^2=\|p\|_2^2+\Re\int z^{-k}g p^2\,dm .
\]
Taking the operator norm from the polynomial space with norm
$N_B$ to the real fixed space, or maximizing $(p,D)$ in either
order, gives a fixed unit vector $D$ with
$\sum_{j<M}(B-j/k)|\widehat D(j)|^2>B-1/2$.
We may ensure $\widehat D(0)\ne0$ by a small perturbation in
the fixed space and renormalization. Indeed every complex
function is a sum of a fixed vector and $i$ times another fixed
vector, so the zeroth coefficient cannot vanish on that whole space.

Set $\Phi_j=\widehat D(j)$ for $j<M$, placing the remaining
squared norm at $M$. Its moment is strictly below $k/2$.
Choose a complex isometry $U:\ell^2\to L^2$ taking $e_j$ to
$z^j$ for $j<M$ and $\Phi$ to $D$. This only prescribes one
additional direction if the residual is nonzero. The form
$T(x,y)=\int z^{-k}g(Ux)(Uy)\,dm$ is a symmetric contraction
with the required square. As $z^{-k}gD=\bar D$ it satisfies
$T(\Phi,x)=\langle x,\Phi\rangle$. Continuity allows the same
construction at a slightly smaller $t$, proving $R_k(B)<t$.

\medskip\noindent\textbf{Excluding a flat threshold.}
Suppose $\Lambda_B(t)=2B-1$ with $0<t<k$. For a maximizing pair
$p,g$, the integral in the symbol formula must be strictly below
$\|p\|_2^2$. Otherwise $\mathcal J p=p$. The quadratic form
\[
 (2B-1)N_B(v)^2-\|v\|_2^2-\Re\int z^{-k}g v^2\,dm
\]
is nonnegative and vanishes at $p$. Polarizing there, using
$z^{-k}gp=\bar p$, gives
$(2B-1)p_j=2(B-j/k)p_j$ for every $j<M$. Thus only $j=k/2$
is possible. If that index is integral, $p$ is a monomial and
$g$ a unimodular constant of cost $k$, a contradiction.

For any $t'>t$ a sufficiently small convex mixture of $g$
with $z^k\bar p/p$ is feasible for the symbol formula at $t'$,
defining the latter function arbitrarily at zeros. It strictly
increases the objective. Consequently the nondecreasing function
$\Lambda_B$ takes the threshold value at most once in $(0,k)$.
Together with necessity and strict sufficiency this gives all
three signs. Finally $R_k(B)\le k W_k(k)$ by the genuine phase
factor and smooth approximation, proving the last assertion.
\end{proof}

For $B=2$ the simple choices $q=0$ and $q=p^2$ explain the two
difficult regimes. The first suffices if $\|p\|_2^2<3/2$.
The second is available only below degree $k$ and then requires
control of the fourth power. A successful uniform approximation
must also treat polynomials with small but nonzero high terms.

\section{The limiting square problem}\label{sec:hall-line-square}

Write $\Lambda_{B,k}$ for the maximum in
Appendix~\ref{sec:hall-square} at degree $k$. Rescaling the
circle to length $k$ fixes the two spectral cutoffs at $B$
and $2$. Use $e(x)=\exp(2\pi ix)$ and the Fourier convention
$\widehat f(\xi)=\int f(x)e(-x\xi)\,dx$. For fixed integer $B\ge2$
let $\mathcal H_B$ consist of functions of spectrum in $[0,B]$
with finite norm
\[
 H_B(f)^2=\int_0^B\frac{|\widehat f(\xi)|^2}{B-\xi}\,d\xi .
\]
Let $\mathcal Q$ consist of $L^1(\R)$ functions of spectrum in
$[0,2]$. They belong to $L^2$ by Plancherel. Put
\[
 a_t(f)=\inf_{q\in\mathcal Q}
       \big(\|f^2-q\|_1+\sqrt t\|q\|_2\big),\qquad
 L_B(t)=\sup_{H_B(f)=1}\big(\|f\|_2^2+a_t(f)\big).
\]

\begin{theorem}\label{thm:hall-line-square}
Locally uniformly for $0\le t<\infty$,
$\Lambda_{B,k}(t)\to L_B(t)$. The limit is continuous and
strictly increasing from $2B-2$. At every $t>0$ the supremum
is attained. For such $t$, maximizing sequences are precompact
in $\mathcal H_B$ modulo translations, and the same assertion
holds for the weighted frequency steps of the growing circles
defined below. In particular
\[
 \lim_{k\to\infty} R_k(B)=\rho_B,\qquad
 L_B(\rho_B)=2B-1,\qquad
 \frac{7680000000}{8219722374}\le\rho_B<C_{\rm H}.
\]
\end{theorem}

\begin{proof}
Two estimates give compactness modulo translations. A trial
with two narrow frequency bands beats the bound $2B-2$ when
all translates vanish locally. Two separating profiles would
save a positive amount in the $L^2$ penalty by combining their
approximants, once we show both approximants are nonzero.

\textbf{The two scalings.}
Use ordinary Lebesgue measure on $\R/k\mathbb Z$. Set
\[
 f_k(x)=k^{-1/2}\sum_{j<Bk}p_j e(jx/k),\qquad
 Q_k(x)=k^{-1}\sum_{s<2k}q_s e(sx/k)
\]
with indices starting at zero. Then the objective is exactly
$\|f_k\|_2^2+a_{k,t}(f_k)$, using the period norms and these
$Q_k$ as approximants. Embed the data isometrically by
\[
 b_k(\xi)=\sqrt k\,p_j/\sqrt{B-j/k}
       \qquad(j/k\le\xi<(j+1)/k).
\]
Thus $\|b_k\|_2=N_B(p)$. Translation by $y_k$ multiplies the
steps by $e(jy_k/k)$. After any such translations, weak convergence
$b_k\rightharpoonup b$ in $L^2(0,B)$ yields locally uniform
convergence of $f_k$ to $f$ given by $\widehat f=\sqrt{B-\xi}\,b$.
Indeed the testing kernels
$\sqrt{B-\lfloor k\xi\rfloor/k}\,e(x\lfloor k\xi\rfloor/k)$
converge strongly, uniformly on bounded $x$-sets.

Conversely the cell averages of $b$ converge strongly to $b$.
The resulting functions $u_k$ tend locally uniformly to $f$
and their period $L^2$ norms tend to $\|f\|_2$ by the same weight
approximation. Thus their restrictions to the centered period
extended by zero tend strongly to $f$ in $L^2(\R)$.

For an approximant $Q$ on either space,
$\|Q\|_\infty\le2\|Q\|_1$ and $\|Q\|_2\le\sqrt2\|Q\|_1$ by
the Fourier coefficient bound. Bounded $L^1$ norms also give
uniform derivative bounds. Hence we can take locally uniform
limits with spectrum in $[0,2]$ by distributional testing,
using the uniform bounds for the periodically extended functions.
Both norms are lower semicontinuous by restriction to compact
intervals. In minimizing we can use $\|Q\|_1\le 2\|f\|_2^2$
by comparison with zero, allowing a vanishing error for a
minimizing sequence. This proves attainment of the line infimum.
Every line approximant has a recovery by periodization
$\sum_n q(x+nk)$, which converges in $L^1$ of the period and
has coefficients $\widehat q(s/k)/k$. Continuity forces
$\widehat q(0)=\widehat q(2)=0$, so this is an allowed polynomial.
Its zero extension from the centered period tends strongly to
$q$ in $L^1$ by the tail bound and in $L^2$ by the sup bound.
Extracting minimizing approximants for the lower bound and
periodizing a minimizer for the upper gives
\[
 a_{k,t}(u_k)\to a_t(f),\qquad
 \liminf_k\Lambda_{B,k}(t)\ge L_B(t).
\]

\medskip\noindent\textbf{The sharp bound when all translates vanish.}
For $0<\delta<1$ put
$D(x)=(B-2+\delta+x)/(B-x)$ and $D_j=D(j/k)$.
Retain in $Q_k$ the fraction $(1-D_i D_j)_+$ of each product
in $f_k^2$. This uses only frequencies below $2-\delta$, since
$D_iD_j<1$ exactly when $(i+j)/k<2-\delta$. The remainder has
$L^1$ norm at most $\sum D_j |p_j|^2$. Indeed
\[
 \min(1,D_iD_j)=\sqrt{D_iD_j}
       \int_\R (D_iD_j)^{is/2}\frac{ds}{\pi(1+s^2)} .
\]
This follows from the Fourier transform of the Cauchy density.
Integrate squares of polynomials with coefficients
$\sqrt{D_j}D_j^{is/2}p_j$ in the scaling above and use Parseval.
Adding $\|f_k\|_2^2$ gives the bound
$(2B-2+\delta)N_B(p)^2$ at $t=0$.

For fixed $\delta$, choose a smooth compactly supported multiplier
$m$ agreeing with $D$ on $[0,2-\delta]$. Then $Q_k$ is the
orthogonal projection below $2-\delta$ of
$f_k^2-(m(\partial) f_k)^2$, where the multiplier acts by
$m(j/k)$. The periodized inverse transform of $m$ has uniformly
bounded $L^1$ norm. Hence
$\|Q_k\|_2\le C_\delta\|f_k\|_\infty\|f_k\|_2$.
If the weighted norms stay bounded and $\|f_k\|_\infty\to0$,
the same limiting bound therefore holds at every fixed $t$,
taking $k\to\infty$ before $\delta\downarrow0$. The line argument
is identical with integrals in place of sums. The integral of
squares exists in $L^1$ since $\int D|\widehat f|^2<\infty$.
On the circles the bound $2B-2$ is attained in this regime
by $p=\sqrt{B-1}\,z^k$, since the term at $2k$ cannot be
changed by an approximant.

\medskip\noindent\textbf{Beating that bound.}
Choose $0<\xi<1$, $a=B-\xi$, $b=B-2+\xi$, $d=2-2\xi$,
and a real Schwartz function $\psi$ of unit $L^2$ norm and
spectrum in $[-1,1]$. For small $\eta>0$ put
\[
 f=\sqrt\eta\,\psi(\eta x)\big(ae(\xi x)+be((2-\xi)x)\big).
\]
Then $H_B(f)^2=a+b+O(\eta)$ and $\|f\|_2^2=a^2+b^2$.
The test $h_0=e(-2x)$ annihilates all admissible $q$, and
$\int h_0 f^2=2ab$. Thus $L_B(0)\ge a+b=2B-2$ on letting
$\eta\downarrow0$, giving equality. For $t>0$ use
\[
 h=h_0\exp\big(i\epsilon\psi(\eta x)^2\sin(2\pi dx)\big),\qquad
 \epsilon=\sqrt{t\eta}/\|\psi^2\|_2 .
\]
Since $\|h-h_0\|_2\le\sqrt t$, we have $a_t(f)\ge\Re\int h f^2$.
Expansion to first order leaves
\[
 \Re\int h f^2=2ab+
 \tfrac{\epsilon}{2}(a^2-b^2)\|\psi^2\|_2^2+O(\epsilon^2).
\]
Indeed only the constant harmonic survives integration against
$\psi(\eta x)^2$ or $\psi(\eta x)^4$ once $4\eta<d$.
The gain of order $\sqrt\eta$ gives $L_B(t)>2B-2$.

\medskip\noindent\textbf{Extracting a maximizer.}
Fix $t>0$. Take a subsequence realizing $S=\limsup_k\Lambda_{B,k}(t)$
and asymptotically maximizing normalized data. Translate a point
of modulus bounded away from zero to the origin and extract
$b\ne0$ as above. Write $f_k=u_k+r_k$ with $u_k$ recovered
from $b$. Weak convergence and the strong step approximation
give residual squared weighted norm tending to $1-\|b\|_2^2$.
Also $\|u_k r_k\|_1\to0$ by tightness of $u_k$ and local
uniform vanishing of $r_k$. Thus the $L^2$ energies split.
Adding approximants for the two terms costs at most the sum of
their costs plus $2\|u_kr_k\|_1$. Consequently
\[
 S\le\|f\|_2^2+a_t(f)+S(1-\|b\|_2^2)
 \le L_B(t)\|b\|_2^2+S(1-\|b\|_2^2).
\]
Since $\|b\|_2>0$, this gives $S\le L_B(t)$, hence equality by
the recovery bound. Equality throughout shows that $f/\|b\|_2$
attains the line maximum. The same splitting applies to a maximizing
sequence on the line, subtracting its translated weak limit.

\medskip\noindent\textbf{Strict increase.}
By the quotient argument of Appendix~\ref{sec:hall-square} on $L^1\oplus L^2$,
\[
 a_t(f)=\max\left\{\Re\int h f^2:\ \|h\|_\infty\le1,\quad
          \left|\int hq\right|\le\sqrt t\|q\|_2\ (q\in\mathcal Q)\right\}
 \qquad(t>0).
\]
For a maximizing pair $f,h$ the integral is strictly below
$\|f\|_2^2$. Otherwise $hf=\bar f$ almost everywhere, and polarizing
the nonnegative form
$L_B(t)H_B(v)^2-\|v\|_2^2-\Re\int hv^2$ at $f$ forces
$(L_B(t)-2(B-\xi))\widehat f(\xi)=0$ a.e., impossible for a
nonzero $L^2$ function. Thus every minimizing $q$ at an extremizer
is nonzero. A compactly supported truncation of $\bar f/f$, set
to zero at zeros, gives a strictly larger real integral on a
sufficiently large interval. It has finite $L^2$ norm, so
mixing a small amount into $h$ gives strict increase at every
$t'>t$.

\medskip\noindent\textbf{Excluding splitting.}
If the residual has positive limiting weighted mass, its
normalization must also be maximizing, since all the preceding
inequalities were equalities in the limit. It cannot vanish.
Extract a second nonzero profile as before at centers escaping
the first modulo the period. Recovery of the second profile is
tight there and the new remainder vanishes locally at both centers.
All cross products tend to zero in $L^1$ by the same argument.
Choose line minimizers $q_1,q_2$ for the two profiles at their
actual masses. Both are nonzero. Adding their translated
periodizations in a joint approximant, with an optimal approximant
for the remainder, saves at least
\[
 \sqrt t\left(\|q_1\|_2+\|q_2\|_2-
   \sqrt{\|q_1\|_2^2+\|q_2\|_2^2}\right)+o(1)
\]
compared with the separate limiting costs. Indeed their inner
product tends to zero by separation and tightness. This contradicts
maximality. On the line one uses translations without periodization.
Hence the weak convergence of the normalized data is strong.

The norm bounds on minimizing approximants give a common Lipschitz
constant $2\sqrt2 B$ in $\sqrt t$, proving local uniform convergence.
Theorem~\ref{thm:hall-square} now identifies every subsequential
limit of $R_k(B)$ with the unique root, since Theorem~\ref{thm:hall-finite-lags} and Proposition~\ref{prop:hall-split}
keep those limits in a compact subinterval of $(0,\infty)$.
\end{proof}

\begin{corollary}\label{cor:hall-strict-squares}
The numbers $\rho_B$ increase strictly with $B$.
\end{corollary}
\begin{proof}
They are nondecreasing by inclusion. Suppose $A>B$ and
$t=\rho_A=\rho_B$. Take a maximizing pair $f,h$ for $L_A(t)$.
Write $\lambda=2A-1$ and $V=(f+\overline{hf})/2$. Polarization
of the extremal inequality gives
\[
  \widehat V(s)=\frac{\lambda}{2(A-s)}\widehat f(s)\quad(0<s<A),
  \qquad \|V\|_2^2\le\lambda/2 .
\]
The bound follows by expansion and $|h|\le1$. Cauchy--Schwarz
in the positive real form $\Re\int (p\bar q+hpq)$ with one input
$f$, maximizing over the other input of $H_B$ norm one, gives
\[
 2B-1\ge\frac4\lambda\int_0^B(B-s)|\widehat V(s)|^2\,ds
 \ge \lambda-\frac{4(A-B)}{\lambda}\|V\|_2^2\ge 2B-1 .
\]
Here the weighted integral over the full larger band with weight
$A-s$ equals $\lambda^2/4$. Thus $V$ has spectrum in $[0,B]$
and equality holds in its norm bound. In particular $|h|=1$
a.e., since the nonzero bandlimited input $f$ vanishes only on
a null set. Hence $hV=\bar V$. With
$\mathcal D=(2\pi i)^{-1}d/dx$ we have
$f=2(A-\mathcal D)V/\lambda$.
Taking the real part of $f/V$ in $2V=f+\overline{hf}$
gives $\Re(\mathcal D V/V)=1/2$ away from zeros.
On an interval without zeros this means that $e(-x/2)V(x)$
has constant phase. Real analyticity extends reality after that
rotation to the whole line. Consequently $h$ is a constant of
modulus one times $e(-x)$. It cannot be an admissible symbol at
finite $t$, since point evaluation at frequency $1$ is unbounded
in the $L^2$ norm on $\mathcal Q$ by smooth frequency bumps.
\end{proof}

\section{Narrowing the two-block threshold}\label{sec:hall-two-block}
A single input and symbol with quotient above three give an
upper bound on $\rho_2$. A lower bound requires a uniform
estimate over all inputs.

\begin{proposition}\label{prop:hall-line-trial}
We have $\rho_2<1.028$.
\end{proposition}
\begin{proof}
Use $K=512$, $N=32768$, $D=10^9$. The integer proposal in
\path{data/hall_line_trial.json} gives $p_i=v_i/D$
for $0\le i<2K-1$ and $c_j=(a_j+ib_j)/(D+1)$ for $0\le j<N$.
An FFT iteration proposed these integers. The verifier
\path{certificates/verify_hall_line_trial.py} checks the file
digest and uses only the stored integers for the inequalities.
Take $\widehat f=\sqrt K\,p_i$ on $[i/K,(i+1)/K)$ and zero
elsewhere. Let $S$ be the $K$-periodic step with values $c_j$
on the cells of width $K/N$ centered at $jK/N$.
Take $h(x)=\operatorname{sinc}^2(x/K)S(x)$, using
$\operatorname{sinc}(x)=\sin(\pi x)/(\pi x)$.
Integer comparison gives $|c_j|<1$. The transform $\widehat h(-s)$
is linear between successive knots $j/K$, with values $K H_j$ where
\[
 H_j=\frac{\operatorname{sinc}(j/N)}{N}
       \sum_{\ell=0}^{N-1} c_\ell e(j\ell/N).
\]
Indeed the transform of the squared sinc is $K(1-K|s|)_+$.
Use Fej\'er means of the step and dominated convergence.
The independent check at 100 bits with Arb gives
\[
 \begin{aligned}
 .99999<M&=H_2(f)^2=K\sum_i p_i^2\log\frac{2K-i}{2K-i-1}<1.00001,\\
 0<G&=\int_0^2|\widehat h(-s)|^2\,ds\\
 &=\frac K3\sum_{j=0}^{2K-1}
 (|H_j|^2+|H_{j+1}|^2+\Re H_j\overline{H_{j+1}})<1.028,\\
 \|f\|_2^2+\Re\int hf^2
 &=\sum_i p_i^2+\frac16\sum_{i,j}p_i p_j
 \Re(H_{i+j}+4H_{i+j+1}+H_{i+j+2})\\
 &>3.00005 M .
 \end{aligned}
\]
The three weights integrate the linear spline against the triangular
convolution of two cells. The dual formula of Appendix~\ref{sec:hall-line-square} yields $L_2(G)>3$.
\end{proof}

To compare $A_t(p)$ with the deficit $P$ below, split at $k$.
Two terms below this cutoff have product of degree below $2k$.

\begin{theorem}\label{thm:hall-split-tail}
For $x_i=i/k$ write $d_i=(1+x_i)/(2-x_i)$ and set
\[
 P=\sum_{i<2k}d_i|p_i|^2=3N_2(p)^2-\|p\|_2^2,\qquad
 T=P^{-1}\sum_{k\le i<2k}d_i|p_i|^2
\]
for $p\ne0$. At $t=1.001$, $k\ge2000000$,
\[
 A_t(p)/P\le
 \begin{cases}.99921&T\le .01,\\ .99996&T\ge .20.\end{cases}
\]
The same conclusion holds on the line for $a_t(f)$ with integrals
of $|\widehat f|^2$ and the split at frequency one.
\end{theorem}
\begin{proof}
Use a positive reflection-symmetric measure $\mu$ on $[0,2]$ and
a positive weight $u$. Put $b=2-a$ and
\[
 W(x)=\int_{a>x}d\mu,\quad
 A(x)=\int_{a>x}u(a)\,d\mu,\quad
 R(x)=\int_{a>x}\frac{u(a)}{u(b)}\,d\mu,\quad
 D=\int u(a)u(b)\,d\mu .
\]
Subscripts denote evaluation at $x_i$. Let
$B_{ij}=\mu\{a:x_i<a<2-x_j\}$, $v_i=\sqrt D\,p_i/A_i$ and put
\[
 q=\sum_{i,j} B_{ij}v_i v_j z^{i+j},\qquad
 F_a=\sqrt{\frac{u(a)}{u(b)}}\sum_{x_i<a}v_i z^i
       -\sqrt{\frac{u(a)u(b)}D}\,p.
\]
Then $\deg q<2k$ and direct expansion gives
\[
 \int F_aF_b\,d\mu=q-p^2,\qquad
 \|q-p^2\|_1\le\int\|F_a\|_2^2\,d\mu
 =\sum_i(DR_i/A_i^2-1)|p_i|^2
\]
by reflection. Take $g_i=\alpha$ for $i<k$, $\beta$ otherwise.
With $S_i=(1+g_i d_i)A_i^2/D-R_i>0$ and $|f_i|<1$,
weighted Cauchy--Schwarz on each diagonal gives
\[
 \|q\|_2^2\le\left(\sum_i S_i|v_i|^2\right)^2
 \max_{0\le s<2k}\sum_{i+j=s}\frac{B_{ij}^2}{S_i S_j(1-f_i f_j)} .
\]
Here one extends the nonnegative second factors of the Cauchy
bound over all pairs, then drops the square
$(\sum_i f_i S_i|v_i|^2)^2$. A maximum at most $k/t$ thus gives
$A_t(p)\le(\alpha(1-T)+\beta T)P$.

\medskip\noindent\textbf{Integer check.}
Use $N=1024$, $C=10^6$ and cells $I/N\le x<(I+1)/N$.
At the midpoint round the following $w,u,f$ down to multiples
of $1/C$. Take $\mu=w\,da+z\delta_1$ with $u(1)=1.71$ at the atom.
In both cases $f=-.99$ for $x\ge1$. With $y=|1-x|$ the first
choice is
\[
 \begin{aligned}
 (\alpha,\beta,z)&=(.979,3,2),&w&=1-1.08y+.45y^2,\\
 u&=1+.42x+.29x^2,& f|_{x<1}&=.92-3.61x+1.75x^2.
 \end{aligned}
\]
The second is
\[
 \begin{aligned}
 (\alpha,\beta,z)&=(1.0722,.711,0),&w&=1+1.168y-1.196y^2,\\
 u&=1+.155x+.584x^2,& f|_{x<1}&=.997-4.797x+3.668x^2 .
 \end{aligned}
\]
Let $l=2-I/N$, $r=l-1/N$. On the cell let $a_*$ be the smaller
endpoint ratio of $A(x)/(2-x)$ and $b^*$ the larger endpoint ratio
of $R(x)/(2-x)$ after rounding its integrand times $w$ upward
to multiples of $1/C$ in all continuous cells. Use one-sided
limits within the cell, with the density at the final endpoint.
These ratios are monotone since the numerators are affine. Then
\[
 M_I=\min_{y=l,r}(y+g_I(3-y))a_*^2/D-b^*,\qquad S(x)\ge M_I(2-x),
\]
where $g_I$ denotes the choice on the cell. Put
$e_I=\lfloor C M_I r\rfloor$, using $l$ instead of $r$ when
$r=0$. Let $V_I=NCW(I/N)$, $b_{IJ}=V_I+V_J-V_0$ and $F_I=Cf|_I$.
For $I+J<2N$ the diagonal summand is bounded by $K_{IJ}/C$, where
\[
 K_{IJ}=\left\lceil
 \frac{b_{IJ}^2 C^3}{N^2e_Ie_J(C^2-F_I F_J)}
 \right\rceil .
\]
Indeed the overlap is at most $b_{IJ}/(NC)$ by reflection with
strict endpoints. In the last cell the opposite index lies in
cell zero and $B_{ij}\le w_{\rm last}(2-x_i)$ for the last-cell
index $i$. Cancel one factor $2-x_i$ before bounding the other
by $l$, which justifies the exceptional convention.

For $Z_h=\sum_{I+J=h}K_{IJ}$ write $Ns/k=h+\rho$ with $0\le\rho<1$.
Within each first cell the two possible cell sums $h,h-1$ have
multiplicities at most $k\rho/N+1,k(1-\rho)/N+1$, respectively,
by splitting the fractional part of $Ni/k$ at $\rho$.
Thus the maximum divided by $k$ is bounded by
$(1+2N/k)\max Z/(NC)$. The replay
\path{certificates/verify_hall_split_tail.py} gives
\[
\begin{array}{c|rrr}
 &\min e_I&\max Z_h&h\text{ at maximum}\\\hline
 T\le .01&64&1021696228&1023\\
 T\ge .20&10&1021665798&627
\end{array}
\]
so the bound is below $1/t$ in both cases. Finally take the
cell-average recovery of Appendix~\ref{sec:hall-line-square}. In the isometric coordinate the
two weighted masses use the bounded weight $1+x$ and converge
separately. Pass the affine inequalities for all $T$ to the limit
before specializing to the stated ranges.
\end{proof}

\section{Extremizers of the two-block problem}\label{sec:hall-extremizers}
Only the uniqueness of the symbol below uses the mass restriction
in Appendix~\ref{sec:hall-two-block}. Use the conjugate of the symbol in
Appendix~\ref{sec:hall-line-square}. For $t>0$ put
$\lambda=L_2(t)$, $I=(0,2)$, $D(s)=2-s$, $u=\widehat f$.
For a maximizing pair write $h$ for this conjugated symbol,
$M=\widehat h|_I$ and $H v=\mathcal F(h\overline{\check v})$,
where the check denotes inverse Fourier transform. Use zero
extensions. The dual restriction is $\|M\|_{L^2(I)}\le\sqrt t$:
test first against smooth spectra compactly supported in $I$.
For the converse contract a test spectrum slightly into $I$
about its midpoint and mollify there. On the physical side
these operations converge in $L^1\cap L^2$ by dilation continuity
and dominated convergence.

\begin{theorem}\label{thm:hall-extremizers}
Each maximizing symbol has a simple top eigenvalue on the real
Hilbert space of Appendix~\ref{sec:hall-line-square}, with gap bounded below uniformly over
such symbols at fixed $t$. Every normalized maximizing input has
a unique minimizing approximant $Q$ and satisfies
\[
 u,\ u/D\in H^1(I),\qquad u(2)=0,\qquad |u(0)|^2>2.
\]
If $t\le1.001$ and $\lambda\ge3$, the symbol for each such input
is unique and equals $(f^2-Q)/|f^2-Q|$ almost everywhere.
\end{theorem}
\begin{proof}
\textbf{The quadratic form.}
On the full line $H$ is an antilinear contraction. Euler's equation
and equality in the two dual estimates give on $I$ and on the
physical line respectively
\[
 Hu=\alpha u,\qquad \alpha=\lambda/D-1,\qquad
 \widehat Q=cM,\quad c=\|Q\|_2/\sqrt t>0,\quad
 \bar h(f^2-Q)=|f^2-Q|.
\]
Here $\|M\|_2=\sqrt t$, since $Q\ne0$ by Appendix~\ref{sec:hall-line-square}.
For $a(s)=s/D(s)$ the residual decomposition of Appendix~\ref{sec:hall-line-square} at
$\delta=0$ bounds the residual bilinear form by
$\|\sqrt a\,u\|_2\|\sqrt a\,v\|_2$. The Cauchy integral works
directly since $a$ is positive a.e. In the coordinate $u/\sqrt D$
the remaining kernel is
\[
 \overline{M(s+y)}\sqrt{D(s)D(y)}(1-a(s)a(y))_+
\]
on $s+y<2$, zero elsewhere. To justify the formula, first use
smooth spectra supported inside $I$ and test the difference of
the squares and the integrated residual against $h$ by the dual
restriction. Then use density and the Hilbert--Schmidt bound.
The quadratic form including $\|f\|_2^2$ is thus at most $2I$
plus a compact form. Its top eigenvalue $\lambda>2$ is isolated.

If two real independent top vectors share $h$, so does every
normalized real combination $w$ in their plane. The constants
$c_w$ for their approximants have positive infimum by compactness
of the circle and exclusion of $Q=0$ (pass to the limit by Fatou).
Outside one null set, for a countable dense family of combinations,
\[
 \Re(\bar h w^2)\ge c_w\Re(\bar h\check M).
\]
At each point choose a combination making
$\Re(\sqrt{\bar h}\,w)=0$ and approximate it from the family.
Then $\Re(\bar h\check M)\le0$ a.e., contradicting the strictly
positive pairing with $Q=c\check M$. This proves simplicity.
For uniformity suppose there are pairs of orthogonal unit vectors
with objectives tending to $\lambda$ for common maximizing symbols.
Translate the first inputs and symbols together and use Appendix~\ref{sec:hall-line-square}
and weak-star compactness. The limit pair maximizes, so the weak
$L^2(I)$ convergence of the measured symbols is strong by saturation.
The compact kernels converge in Hilbert--Schmidt norm. The second
inputs therefore have a nonzero weak limit in these coordinates,
since otherwise their limiting objective is at most two. The
splitting and strict saving of Appendix~\ref{sec:hall-line-square} give strong convergence,
contradicting simplicity at the limit.

\medskip\noindent\textbf{Trace regularity.}
Put $b=1/\alpha$. From $u=bHu$ we have
$\|u\|_{L^2(2-d,2)}=O(d)$. On output $(0,d)$ the part of $H$
from $(0,2-d)$ has Hilbert--Schmidt norm at most $\sqrt{dt}$.
The remaining input is $O(d)$, so $\|u\|_{L^2(0,d)}=O(\sqrt d)$.
Set $\chi=1_{(d,2-d)}$ and $v=\chi(u(\cdot+d)-u(\cdot-d))$.
Reversal of shifts by $H$ and Lipschitz continuity of $b$ give
\[
 v+\chi bHv=O_{L^2}(d).
\]
Indeed the omitted high difference is $O(d)$. The omitted low
difference on $(-d,d)$ is $O(\sqrt d)$ and the operator to
$(d,2-d)$ has Hilbert--Schmidt norm at most $\sqrt{2dt}$.

If $\|v\|_2/d$ were unbounded, take a subsequence along which
$x=v/\|v\|_2$ tends weakly to zero by testing against smooth
compactly supported functions. Then $z=-\chi\sqrt b Hx$ is
bounded and weakly null, $x=\sqrt b z+o(1)$ and
$z=-\chi\sqrt b H\sqrt b z+o(1)$. The measured part is compact
and the residual norm is at most $\sup ab=2/\lambda<1$.
This contradicts normalization. The difference quotient bound
gives $u\in H^1(I)$, with trace $u(2)=0$. Differentiating the
zero extension now gives
$(Hu)'=-H(1_I u')-\overline{u(0)}M$ on $I$ by shift reversal.
Thus $u/D=Hu/(\lambda-D)\in H^1(I)$.

\medskip\noindent\textbf{A boundary variation.}
Put $U=\int_I|u|^2/D^2$. Contractivity gives $\lambda U\le2$
by squaring Euler's equation. Take $c_0=1+\delta$, $r=\delta/c_0$,
truncate to $(r,2-2r)$ and transport the spectrum unitarily by
$s\mapsto1+c_0(s-1)$ to obtain $v_\delta$. Transport $h$ to
$h_\delta(x)=e(-2\delta x)h(c_0x)$, admissible at $t/c_0$
by restriction and dilation. Write $J_h(u)=\|u\|_2^2+
\Re\int\bar h(\check u)^2$. Unitary transport preserves this
pairing after truncation. We have
\[
 \begin{aligned}
 J_{h_\delta}(v_\delta)&=\lambda-(\lambda-1)|u(0)|^2\delta+o(\delta),\\
 H_2(\check v_\delta)^2
 &=1+\delta\big(U-1-|u(0)|^2/2\big)+o(\delta).
 \end{aligned}
\]
Indeed Euler's equation gives the linear loss
$\lambda|u(0)|^2\delta$. The low self-norm restores $|u(0)|^2\delta$
and the low self-pair is $o(\delta)$ by the measured kernel bound.
The discarded high input is $O(\delta^{3/2})$ by boundedness of
$u/D$. In the norm calculation the transported denominator
$c_0D-\delta$ is comparable to $D$ on the retained interval,
so differentiation is dominated by a multiple of $|u|^2/D^2$.
The difference $a_t(\check v_\delta)-a_{t/c_0}(\check v_\delta)$
is at least $(\sqrt t-\sqrt{t/c_0})\|Q_\delta\|_2$ for a minimizer
at $t$. Its norm has positive lower limit $m$ by compactness
on bounded intervals and exclusion of zero at $u$.
Comparing with $\lambda H_2(\check v_\delta)^2$ gives
\[
 (\lambda/2-1)|u(0)|^2\ge\lambda(1-U)+\sqrt t\,m/2>\lambda-2 .
\]

\medskip\noindent\textbf{Uniqueness of the approximant.}
Distinct minimizers must be distinct positive multiples of $\check M$.
From both phase equations $\bar h\check M$ and $\bar h f^2$ are
real a.e., and $|h|=1$ since at least one entire residual is nonzero.
Thus $Q/f^2$ is meromorphic and real on the line away from poles.
Integration by parts gives
$f(z)=-(u(0)+o(1))/(2\pi iz)$ uniformly at infinity in the closed
upper half-plane, since the transform of $u'$ decays there by
smooth $L^1$ approximation. As $Q$ is bounded there, the quotient
has only finitely many poles there and grows at most quadratically.
Reflection gives the same below, hence it is rational.
Writing $f^2$ as $Q$ times a rational function gives growth of
$f$ at most polynomial times $\exp(2\pi|\Im z|)$ below. Shifting
the contour against a smooth spectral test supported above one
gives $\operatorname{supp}u\subset[0,1]$.

The rational function $Q/f^2$ has a finite limit at infinity,
since polynomial growth of degree at least one contradicts
$Q\in L^1$ and the asymptotic for $f$. Choose one of the two
multiples with limit different from one. The phase equation now
makes $h\bar f-\epsilon f$ compactly supported for a common sign
$\epsilon=\pm1$ on both tails. Its entire Fourier transform vanishes
on $(1,2)$ by Euler's equation. Thus $\alpha u=\epsilon u$,
impossible. Finally when $t\le1.001$ and $\lambda\ge3$, Theorem~\ref{thm:hall-split-tail}
and monotonicity exclude support in $[0,1]$. The same exponential
type argument excludes $Q=f^2$, proving uniqueness of the symbol.
\end{proof}

\section{A finite criterion for the strict threshold}\label{sec:hall-transfer}
We quantify the limit in Appendix~\ref{sec:hall-line-square},
then replace the bounded symbol by a finite matrix.
Keep $B=2$ and abbreviate $\Lambda_{2,n}$ to $\Lambda_n$.
For integers $1\le L<n$ put
\[
 h=(n+3/2)^{-1},\quad h'=(n-1/2)^{-1},\quad
 r=(L+1/2)h,\quad \epsilon=(L+5/2)h,\quad \rho=1-1/(4L^2).
\]
Write $m_t(r,b)$ for the larger eigenvalue of
\[
 \begin{pmatrix}
 2+2\sqrt{rt}&\sqrt{2r(2t+1)}\\
 \sqrt{2r(2t+1)}&b
 \end{pmatrix}.
\]
\begin{theorem}\label{thm:hall-transfer}
For $t>0$,
\[
 L_2(t)\le m_t\left(r,\frac{\Lambda_n(nht)+2\epsilon}{\rho}\right),
 \qquad
 \Lambda_n(t)\le m_t\left(\frac Ln,
          \frac{L_2(t)+2(L+1)h'}{\rho}\right).
\]
Thus $\Lambda_n(t)=L_2(t)+O_t(n^{-2/3})$.
\end{theorem}
\begin{proof}
Use the symbol convention of Appendix~\ref{sec:hall-line-square}. For fixed symbol $H$ the real
form $Q_H(f)=\|f\|_2^2+\Re\int Hf^2$ is positive semidefinite,
of norm at most two on unweighted $L^2$. With nonnegative bounded
spectral weight $w$ the maximum on inputs $\sqrt w\,v$ in frequency
coordinates, $\|v\|_2\le1$, equals
$\|Q_H^{1/2} w Q_H^{1/2}\|$ in operator notation. Thus increasing
the weight by at most $\epsilon$ costs at most $2\epsilon$,
including across a support boundary. The same holds on the circle.

First restrict $F=\widehat f$ to $[r,2]$. Use the unit taper
$c(x)=L^{-1/2}\cos(\pi x/(2L))1_{[-L,L]}(x)$. For independent
uniform $u,v$ on $[-1/2,1/2]$ and $X\in\R$ form the coefficients
\[
 P_{u,X,a}=\int F(\xi)c(\xi/h-a-1-u)e(\xi X)\,d\xi .
\]
Negative integer $a$ vanish by the cutoff. Compress the symbol to
\[
 G(y)=\sum_{\ell\in\mathbb Z}\operatorname{sinc}^2(y+\ell)
 H\left(X+\frac{y+\ell}{h}\right)e((2+u+v)(y+\ell)).
\]
This has modulus at most one by the partition of unity for squared
sinc, obtained by its triangular Fourier transform
$\eta(x)=(1-|x|)_+$. The coefficient $\widehat G(-s)$ pairs
$\widehat H(-\xi)$ with $\eta(s+2+u+v-\xi/h)$ times a unit
translation phase. For $0\le s<2n$ this test is supported in
$[0,2]$ and has integrable inverse transform. Cauchy--Schwarz
with weight $\eta$ and summation over translates give
$\sum_{s<2n,\ s\ge0}|\widehat G(-s)|^2\le ht$.

Use $w_a=(2-(a+1/2-L)h)_+$, which dominates $2-\xi$ under
the taper and is at most $(2-a/n)_++\epsilon$ for $a\ge0$.
Polarization and the weight estimate give
\[
 Q_G(P_{u,X},P_{v,X})
 \le\frac{\Lambda_n(nht)+2\epsilon}{2}
 \sum_{a:w_a>0}\frac{|P_{u,X,a}|^2+|P_{v,X,a}|^2}{w_a}.
\]
Integrate in $X,u,v$. By Plancherel and averaging the shifted
partition, the right side is at most
$(\Lambda_n(nht)+2\epsilon)H_2(f)^2$.
The inner product term on the left becomes
$\int\beta(\xi/h)|F(\xi)|^2\,d\xi$, where
\[
 \beta(y)=\sum_{a\in\mathbb Z}
 \left(\int_{-1/2}^{1/2}c(y-a-1-u)\,du\right)^2 .
\]
The interval Poincar\'e inequality gives
$1-\beta(y)\le\pi^{-2}\|c'\|_2^2=1/(4L^2)$.
The Hankel term becomes $\alpha\Re\int H f^2$, with
\[
 \alpha=\iint c(s)c(t')\eta(s+t')\,ds\,dt'
       =\int_0^1\beta(y)\,dy\ge\rho .
\]
Indeed unfold the sum in $G$ and replace $X$ by $X-(y+\ell)/h$.
The two taper arguments $s,t'$ now give the phase
$e(-(s+t')(y+\ell))$. Averaging the two independent shifts turns
the sums into the displayed integrals. The identity for $\beta$
uses evenness of $c$ and the convolution of the two unit boxes.
One can first take bounded compactly supported $H$ for this
identity, then truncate in reverse by dominated convergence,
using the $L^2$ bounds in $X$ and the integrable sinc weight.
Choose the phase of $f$ so that the Hankel term is nonnegative.
This proves the high block bound.

For the converse let $G$ be a discrete symbol and restrict $p$
to $L\le i<2n$. For uniform $u$ modulo one take
\[
 F_u(\xi)=(h')^{-1/2}\sum_{i\ge L}p_i e(iu)c(\xi/h'-i),
 \qquad H_u(x)=\operatorname{sinc}^2(h'x)G(h'x+u).
\]
The measured transform of $H_u$ uses the triangles
$(h')^{-1}\eta(\xi/h'-s)$ for $0\le s<2n$. Other indices meet
the interval at most at an endpoint with zero multiplier.
Its squared integral is at most $t/(nh')\le t$. Average over $u$.
The ordinary norm gives $\sum|p_i|^2$ and the norm with denominator
$2+(L+1)h'-\xi$ on the enlarged interval is at most $N_2(p)^2$,
since the denominator dominates $2-i/n$ on each taper.
In the pairing only the coefficient $\widehat G(-i-j)$ survives,
with factor $\int\operatorname{sinc}^2(x)\check c(x)^2\,dx=\alpha$.
Use the weight estimate and the same phase choice as before.

In either direction restore the low block of width $r$ (use
$r=L/n$ in the discrete case). For low and high weighted norms
$a,b$ the low pairing costs at most $2\sqrt{rt}\,a^2$ by the
measured Hilbert--Schmidt bound. The Hankel image of the low
input has norm at most $\sqrt2 a$ by contraction, and its
restriction to $[0,2-r)$ has squared norm at most $2rt a^2$
by the same measured kernel estimate. The high weight is at most
two and at most $r$ on the remaining strip. Weighted Cauchy--Schwarz
therefore bounds one cross pairing by $\sqrt{2r(2t+1)}ab$.
This gives the two matrices. For $L\asymp n^{1/3}$ both
$L/n$ and $1-\rho$ are $O(n^{-2/3})$. The diagonal entries
tend to $2$ and $L_2(t)>2$ by Appendix~\ref{sec:hall-line-square}.
Hence the eigenvalue correction is quadratic in the off-diagonal
entry, thus $O_t(n^{-2/3})$. Use $\Lambda_n(nht)\le\Lambda_n(t)$
in the first inequality.
\end{proof}

\begin{corollary}
For $N\ge4n-1$ maximize $\|p\|_2^2+\Re\sum c_{i+j}p_i p_j$
over $N_2(p)=1$, $\deg p<2n$, and complex $c_s$, $|s|<N$,
with $\|(c_{i-j})_{0\le i,j<N}\|\le1$ and
$n\sum_{s=0}^{2n-1}|c_s|^2\le t$. The maximum $U_{n,N}(t)$ satisfies
\[
 0\le U_{n,N}(t)-\Lambda_n(t)
 \le8(2n-1)^2(1-\cos(\pi/(N+1))).
\]
In particular $L_2(1)<3$ is equivalent to the first upper bound
in Theorem~\ref{thm:hall-transfer} being below three at $t=1$
with $\Lambda_n$ replaced by $U_{n,N}$ for some $L,n,N$.
\end{corollary}
\begin{proof}
Compressing symbol multiplication gives necessity. Conversely test
the contraction on the unit vector $(a_j z^j)$ with
$a_j=\sqrt{2/(N+1)}\sin(\pi(j+1)/(N+1))$. Its quadratic value
has modulus at most one and coefficients at $-s$ equal to $c_s$
times $\mathbb E e^{is\theta}$ for the even density
$|\sum a_j e^{ij\theta}|^2dm$. The first cosine moment is
$\cos(\pi/(N+1))$ by the sine recurrence. The Hankel matrix
$K_{ij}=c_{i+j}$ is a contraction by selecting rows $2n-1+i$
and columns $2n-1-j$. Its smoothed version is $\mathbb E D K D$
with $D_{jj}=e^{ij\theta}$. Expand $D=I+(D-I)$ and use
\[
 \|\mathbb E(D-I)\|\le(2n-1)^2\mathbb E(1-\cos\theta),\qquad
 \mathbb E\|D-I\|^2\le2(2n-1)^2\mathbb E(1-\cos\theta)
\]
and $\|p\|_2^2\le2$. Now take $N/n\to\infty$ in the transfer
bound with $L\asymp n^{1/3}$. This establishes the equivalence.
No such finite inequality below three has been verified here.
\end{proof}

\section*{Declarations}

\subsection*{Use of artificial intelligence}
The author used Fable (Claude Code), Astra (OpenAI Codex)
and Deep Review (Google) to explore the problem, develop and review
the analytical arguments, check calculations and revise the manuscript.
The author takes full responsibility for the arguments and the text.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The Zenodo DOI for this article and its verification files is
\href{https://doi.org/10.5281/zenodo.25841044}{\texttt{10.5281/zenodo.25841044}}.
The archive contains the window trials for Figure~\ref{fig:window-bounds}
and the checks for the Hall bounds, the stationary staircase and
the product constraints. From its root, check the stationary point with
{\footnotesize
\begin{verbatim}
uv run --frozen --project verification/hall python \
    certificates/verify_hall_stationary.py
\end{verbatim}
}
The archive's \path{README.md} gives all eight commands.
The uniform window law and strict increase are independent of these calculations.


\begin{thebibliography}{99}
\small
\raggedright
\setlength{\itemsep}{3pt plus 1pt minus 1pt}

\bibitem{andersonbarthbrannan1977}
J.~M.~Anderson, K.~F.~Barth and D.~A.~Brannan, \emph{Research problems in complex analysis}, Bull. London Math. Soc. \textbf{9} (1977), 129--162. doi:\href{https://doi.org/10.1112/blms/9.2.129}{10.1112/blms/9.2.129}.

\bibitem{caratheodory1911}
C.~Carath\'eodory, \emph{\"Uber den Variabilit\"atsbereich der Fourier'schen Konstanten von positiven harmonischen Funktionen}, Rend. Circ. Mat. Palermo \textbf{32} (1911), 193--217. doi:\href{https://doi.org/10.1007/BF03014795}{10.1007/BF03014795}.

\bibitem{caratheodoryfejer1911}
C.~Carath\'eodory and L.~Fej\'er, \emph{\"Uber den Zusammenhang der Extremen von harmonischen Funktionen mit ihren Koeffizienten und \"uber den Picard-Landau'schen Satz}, Rend. Circ. Mat. Palermo \textbf{32} (1911), 218--239. doi:\href{https://doi.org/10.1007/BF03014796}{10.1007/BF03014796}.

\bibitem{hall1982shapiro}
R.~R.~Hall, \emph{On a conjecture of Shapiro about trigonometric series}, J. London Math. Soc. (2) \textbf{25} (1982), 407--415. doi:\href{https://doi.org/10.1112/jlms/s2-25.3.407}{10.1112/jlms/s2-25.3.407}.

\bibitem{hall1986hurwitz}
R.~R.~Hall, \emph{On some theorems of Hurwitz and Sheil-Small}, Math. Proc. Cambridge Philos. Soc. \textbf{100} (1986), 365--370. doi:\href{https://doi.org/10.1017/S0305004100077379}{10.1017/S0305004100077379}.

\bibitem{haymanlingham2019}
W.~K.~Hayman and E.~F.~Lingham, \emph{Research problems in function theory}, fiftieth anniversary edition, Problem Books in Mathematics, Springer, Cham, 2019. doi:\href{https://doi.org/10.1007/978-3-030-25165-9}{10.1007/978-3-030-25165-9}.

\bibitem{iwanieckovalevonninen2011}
T.~Iwaniec, L.~V.~Kovalev and J.~Onninen, \emph{The harmonic mapping problem and affine capacity}, Proc. Roy. Soc. Edinburgh Sect.~A \textbf{141} (2011), 1017--1030. doi:\href{https://doi.org/10.1017/S0308210510000107}{10.1017/S0308210510000107}; arXiv:\href{https://arxiv.org/abs/1001.2124}{1001.2124}.

\bibitem{katmass}
K.~Kat, \emph{Asymptotics and rigidity for Shapiro's Fourier mass problem},
\href{https://zenodo.org/records/25841025}{Zenodo record 25841025}.

\bibitem{kovalevyang2019}
L.~V.~Kovalev and X.~Yang, \emph{Fourier series of circle embeddings}, Comput. Methods Funct. Theory \textbf{19} (2019), 323--340. doi:\href{https://doi.org/10.1007/s40315-019-00263-2}{10.1007/s40315-019-00263-2}. arXiv:\href{https://arxiv.org/abs/1808.04817}{1808.04817}.

\bibitem{sheilsmall1985}
T.~Sheil-Small, \emph{On the Fourier series of a finitely described convex curve and a conjecture of H.~S.~Shapiro}, Math. Proc. Cambridge Philos. Soc. \textbf{98} (1985), 513--527. doi:\href{https://doi.org/10.1017/S0305004100063714}{10.1017/S0305004100063714}.

\bibitem{sheilsmall1989}
T.~Sheil-Small, \emph{On the Fourier series of a step function}, Michigan Math. J. \textbf{36} (1989), 459--475. doi:\href{https://doi.org/10.1307/mmj/1029004012}{10.1307/mmj/1029004012}.

\bibitem{weitsman1998}
A.~Weitsman, \emph{On the Fourier coefficients of homeomorphisms of the circle}, Math. Res. Lett. \textbf{5} (1998), 383--390. doi:\href{https://doi.org/10.4310/MRL.1998.v5.n3.a10}{10.4310/MRL.1998.v5.n3.a10}.

\bibitem{yangxie2018}
Z.~Yang and L.~Xie, \emph{Frequency-selective Vandermonde decomposition of Toeplitz matrices with applications}, Signal Process. \textbf{142} (2018), 157--167. doi:\href{https://doi.org/10.1016/j.sigpro.2017.07.024}{10.1016/j.sigpro.2017.07.024}. arXiv:\href{https://arxiv.org/abs/1605.02431}{1605.02431}.

\end{thebibliography}
\end{document}